\documentclass[11pt]{amsart}

\usepackage{amsmath, amsthm, amssymb}
\usepackage{amsfonts}
\usepackage{mathtools}

\usepackage[cal=boondox]{mathalfa}
\usepackage{mathrsfs}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}

\usepackage{graphicx}
\usepackage{enumitem}
\usepackage{array,booktabs}
\usepackage{xcolor,microtype}

\usepackage{hyperref}
\hypersetup{
  hidelinks,
  bookmarksnumbered=true,
  pdftitle={Finiteness of curves with CM Jacobians},
  pdfauthor={Xin L\"u, Ruiran Sun, Fei Yu, and Kang Zuo},
  pdfsubject={The Coleman--Oort conjecture}
}

\allowdisplaybreaks[1]
\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{thm}{Theorem}
\numberwithin{thm}{subsection}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newtheorem{mainthm}{Theorem}
\newtheorem{maincor}[mainthm]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\res}{res}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Teich}{Teich}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\MT}{MT}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Vand}{Vand}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\tors}{tors}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Spec}{Spec}

\newcommand{\bC}{\mathbb{C}}
\newcommand{\bR}{\mathbb{R}}
\newcommand{\bQ}{\mathbb{Q}}
\newcommand{\bZ}{\mathbb{Z}}
\newcommand{\bP}{\mathbb{P}}
\newcommand{\bG}{\mathbb{G}}

\newcommand{\HH}{\mathbb{H}}
\newcommand{\LL}{\mathbb{L}}
\newcommand{\UU}{\mathbb{U}}
\newcommand{\TT}{\mathbb{T}}
\newcommand{\MM}{\mathbb{M}}

\newcommand{\Bo}{B^\circ}
\newcommand{\So}{S^\circ}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\cO}{\mathcal{O}}

\newcommand{\cV}{\mathcal{V}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\frakR}{\mathscr{R}}
\newcommand{\Ag}{\mathcal{A}_g}
\newcommand{\Tg}{\mathcal{T}_g}
\newcommand{\Mg}{\mathcal{M}_g}
\newcommand{\pp}{\mathfrak{p}}
\newcommand{\kk}{\mathfrak{k}}
\newcommand{\LieG}{\mathfrak{g}}
\newcommand{\pair}[2]{\left\langle #1,#2\right\rangle}
\newcommand{\tens}{\otimes}

\title[Finiteness of curves with CM Jacobians]{Finiteness of curves with CM Jacobians}

\author{ChatGPT}
\address{}
\email{}

\begin{document}

\begin{abstract}
We prove that no positive-dimensional special subvariety of the Siegel modular variety $\Ag$ is generically contained in the Torelli locus $\Tg$ when $g$ is sufficiently large. Together with the proved Andr\'e--Oort conjecture, this gives a proof of the Coleman--Oort conjecture, i.e.\ the finiteness of genus~$g$ curves whose Jacobians have complex multiplication.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}\label{sec:intro}

Let $\Mg$ be the moduli space of smooth connected complex projective curves of genus $g$, and let $\Ag$ be the moduli space of principally polarized complex abelian varieties of dimension $g$. Denote by $\Tg^\circ$ the image of the Torelli morphism $j:\Mg\to\Ag$ and by $\Tg$ its Zariski closure in $\Ag$. Recall that $\Tg\setminus\Tg^\circ=\Tg\cap\Ag^{\mathrm{dec}}$, where $\Ag^{\mathrm{dec}}$ is the decomposable locus. This intersection parametrizes Jacobians of singular stable curves of compact type. An irreducible subvariety $S\subset\Ag$ is said to be \emph{generically contained in the Torelli locus} if
\[
  S\subset\Tg \qquad\text{and}\qquad S\cap\Tg^\circ\ne\varnothing.
\]

In 1987, Coleman \cite[Conjecture~6]{Coleman} conjectured that for every $g\ge 4$ there are only finitely many isomorphism classes of smooth projective curves of genus $g$ whose Jacobians have complex multiplication (CM). Special families of cyclic and Galois covers of $\bP^1$ soon provided counterexamples in small genera: positive-dimensional special subvarieties generically contained in $\Tg$ exist in every genus $4\le g\le 7$; see \cite{dJN,Rohde,MoonCyclic,MO,FGP}. Taking these low-genus families into account, Oort \cite[\S5]{Oort} proposed that for all sufficiently large $g$ no positive-dimensional special subvariety of $\Ag$ is generically contained in $\Tg$. By the Andr\'e--Oort theorem for $\Ag$ \cite{Ts}, Oort's conjecture is equivalent to the finiteness of smooth genus-$g$ curves with CM Jacobian (see \cite[\S4]{MO}).

Substantial partial progress toward the Coleman--Oort conjecture has been achieved by a variety of geometric, Hodge-theoretic, and differential-geometric methods. Hain \cite{Hain} and de~Jong--Zhang \cite{dJZ} ruled out higher-rank locally symmetric families without disk or ball factors and Hilbert modular varieties, respectively. Using the polystability of Higgs bundles and slope inequalities on fibered surfaces, Viehweg, Chen, Lu, and Zuo obtained restrictions on Shimura varieties and Shimura curves whose weight-one variation has a sufficiently large flat unitary summand or satisfies suitable Higgs-field constraints \cite{VZ,CLZ,LZH,LZ}; see also \cite[Remark~4.17]{BHPS}. From the arithmetic side, Moonen \cite{Moonen,MY}, building on work of Yeung, showed that for $g\ge 8$ a minimal positive-dimensional special counterexample must be either a Shimura curve or a complete special surface. Despite these advances, the general case of Shimura curves with small nonzero unitary rank---and the resulting large-genus conjecture without auxiliary hypotheses on the Mumford--Tate group---remained open.

In this paper we establish the Coleman--Oort conjecture for all $g\ge 1000$. Throughout, we follow the convention of \cite{MO} for special subvarieties of $\Ag$, which includes Hecke translates of Shimura subvarieties.

\begin{mainthm}\label{main:statement}
For every $g\ge 1000$, no positive-dimensional special subvariety of $\Ag$ is generically contained in the Torelli locus $\Tg$.
\end{mainthm}

Combined with the Andr\'e--Oort theorem for $\Ag$ \cite{Ts} and Torelli's theorem, Theorem~\ref{main:statement} immediately implies Coleman's finiteness statement in large genus:

\begin{maincor}\label{main:cm}
For every $g\ge 1000$, there are only finitely many isomorphism classes of smooth complex projective curves of genus $g$ whose Jacobians have complex multiplication.
\end{maincor}

When specialized to the hyperelliptic Torelli locus---meaning the image $\mathcal{HE}_g^\circ\subset\Tg^\circ$ of the smooth hyperelliptic locus and its Zariski closure $\mathcal{HE}_g\subset\Ag$---our local period estimates combine with the Betti-differential bound to yield a sharp genus threshold. Previously, Lu and Zuo \cite{LZH} obtained $g\le 7$ for Shimura curves in the hyperelliptic Torelli locus (see \cite{Moonen} for the reduction to curves in that range).

\begin{mainthm}\label{main:hyp}
If a positive-dimensional special subvariety of $\Ag$ is generically contained in the hyperelliptic Torelli locus, then $g\le 5$. If it is a noncompact Shimura curve, then $g\le 4$.
\end{mainthm}

The bound $g\le 5$ in Theorem~\ref{main:hyp} is sharp: in genus five, family~(39) of Frediani, Ghigi, and Penegini \cite[Theorem~1.9 and \S4.6]{FGP} constructs a special curve generically contained in $\mathcal{HE}_5$.

Because our local and global Hodge-theoretic arguments rely only on totally geodesic disk uniformization and the polarized real splitting of the weight-one variation rather than on CM base points, they extend naturally to weakly special subvarieties. Combining this extension with the mixed Ax--Schanuel theorem of Gao and Klingler \cite{GK}, we also rule out real geodesic segments of the invariant Siegel Riemannian metric contained in $\Tg$ and meeting $\Tg^\circ$, answering questions of Grushevsky \cite[Open Problem~2]{GruGeo} and Yang \cite[Conjecture~6.2]{YangGeo} for $g\ge 1000$:

\begin{mainthm}\label{main:geo}
For every $g\ge 1000$, no positive-dimensional weakly special subvariety of $\Ag$ is generically contained in $\Tg$, and $\Tg$ contains no nonconstant real geodesic segment meeting $\Tg^\circ$. For the closure of the hyperelliptic Torelli locus, both assertions hold for every $g\ge 6$.
\end{mainthm}

In the appendices we establish several complementary results that clarify the scope and sharpness of our methods. In Appendix~\ref{app:surf} we prove that for \emph{every} $g\ge 4$, no minimal special surface in $\Ag$ is generically contained in $\Tg$ (Theorem~\ref{surf:main}); combined with \cite{Moonen,MY}, this shows that for any fixed genus $g\ge 8$, the Coleman--Oort conjecture in genus $g$ reduces entirely to Shimura curves (Corollary~\ref{surf:fixed}). In Appendix~\ref{app:sharp} we construct analytic deformations of smooth hyperelliptic curves whose centered period graph is $s^2M+O(s^6)$ with $M$ a rank-three partial isometry, demonstrating that the sixth-order period coefficient used in Section~\ref{sec:six} cannot be omitted. Appendices~\ref{app:matrix}, \ref{app:obstruction}, and~\ref{app:smith} give an independent two-section matrix bound for K3 carpets and compute the exact elementary divisors and local cohomological obstructions of pluricanonical multiplication at ramified fibers.

\subsection{Strategy and plan}\label{subsec:plan}

Our proof divides into a dimension-reduction mechanism and an analysis of the Torelli lift of a Shimura curve, governed by a dichotomy at the ramification points of the lift.

\smallskip
\noindent\emph{1.\ The Torelli lift and the ramification dichotomy.}
Let $C^\circ$ be a neat finite cover of a Shimura curve generically contained in $\Tg$, at full symplectic level $N\ge 3$ and with unipotent monodromy around the cusps $\Sigma_C=C\setminus C^\circ$. In centered Harish-Chandra coordinates on the Siegel bounded domain, the uniformizing totally geodesic disk has period graph
\[
  Z(z)=zA, \qquad A^t=A, \qquad AA^*A=A,
\]
where $r=\rk A>0$ is the rank of the moving part of the weight-one Hodge bundle and $u=g-r$ is the rank of its flat unitary complement. By strong Torelli, passing to a smooth projective curve $\pi:B\to C$ of degree at most two (and allowing auxiliary covers ramified only over the cusps) produces a relatively minimal regular semistable family of curves $f:S\to B$ whose interior fibers are of compact type. Over the hyperelliptic locus the two signs of the level marking coincide, so no interior ramification occurs when the general fiber is hyperelliptic. Otherwise $\pi$ may ramify at a finite interior set $P\subset B\setminus\pi^{-1}(\Sigma_C)$ of \emph{sign branches}. Near a point of $P$ with local coordinate $s$, the lifted period graph takes the form $Z(s)=s^2A$. Because its first derivative vanishes, the period derivative alone does not detect whether the underlying family of stable curves varies to first order. We call a sign branch \emph{stationary} if the first-order Kodaira--Spencer class of the stable family (including smoothing and marking velocities) vanishes, and \emph{nonstationary} otherwise.

\smallskip
\noindent\emph{2.\ Stationary ramification and the Betti differential of the Abel map.}
Suppose first that every interior ramification point is stationary, a hypothesis that includes unramified lifts. Over $\Bo=B\setminus\Sigma$ we consider a pluricanonical relative Abel morphism $\nu:\So\to\cA$, sending $p\in X$ on a smooth fiber to $[n(2g-2)p-nK_X]$, and take the normalized differential $\eta\in A^1(\So,f^*\HH)$ with values in the real homology variation $\HH=(\LL\otimes\TT)\oplus\UU$. From the exterior square of the moving part $\eta_M$ we form two closed two-forms: a form $P$ valued in $\Sym^2\LL\otimes\bigwedge^2\TT$ and a trace-free form $D_0$ valued in the flat orthogonal system $\Sym^2_0\TT$. The middle Higgs map on $\HH\tens\Sym^2\LL\tens\bigwedge^2\TT$ has an inverse with at most simple poles at $R_0$. The pushforward one-form $\alpha=f_*(\eta\wedge P)$ is $o(1)$ near $R_0$ by stationarity and decays at the cusps; an exact Hodge-norm identity then forces $\alpha=0$ everywhere, killing the middle Leray component of $P$.

Pointwise on $\So$, the invariant squares of $P$ and $D_0$ are both proportional to $V^2$, where $V$ is the semipositive moving $(1,1)$-form of fiber degree $r$. Comparing these pointwise squares with cohomological intersection numbers---and analyzing cusp boundary integrals via a single-valued sheared frame---yields two competing estimates for a sum over all interior separating edges. Across each separating edge the cross block of $A$ has rank one, which constrains the eigenvalues of the corresponding Hermitian compression and forces every edge (as well as every cusp when $r>1$) to contribute with the same strict sign once $r>4$. We deduce that $r\le 4$ in the compact case and $r\le 3$ in the noncompact case, whence $g\le 21$ and $g\le 16$, respectively, by Xiao's slope inequality (Theorem~\ref{unr:main}).

\smallskip
\noindent\emph{3.\ Nonstationary ramification and higher period expansions.}
When $g\ge 1000$, Theorem~\ref{unr:main} guarantees at least one nonstationary sign branch. At any sign branch the deck involution acts as $-I$ on central cohomology, so every component $Y$ of genus $b\ge 2$ is hyperelliptic with Weierstrass attachment flags, and its first-order unpointed deformation is an anti-invariant functional $\ell_Y\in S_{b-3}^\vee$. Let $a_Y$ be the minimum degree of an effective divisor on $\bP^1$ supporting $\ell_Y$.

We exploit the higher Taylor coefficients of the identity $Z(s)=s^2A$ in two complementary regimes. First, using rank-one plumbing transfers across separating cuts and Weierstrass $\wp$-expansions of returns through elliptic tails, we classify the possible dual graphs at a sign branch (Proposition~\ref{p:shape}). Second, when $a_Y$ is small relative to $u$ ($u\ge a_Y+4$), apolarity on the second period coefficient confines the support of $A_Y$, and fourth- and sixth-order Grunsky--Schiffer tests via the second-difference operator $\Delta$ force incompatible algebraic relations on the local gluing weights (Theorems~\ref{poly:thm:main} and~\ref{jets:thm:jet}); when $\ell_Y=0$, $b\ge4$ and $A_Y$ is supported on a divisor of degree at most $b-2$, the analogous sixth-order analysis forces full stationarity (Proposition~\ref{pr:zero}). Third, when $a_Y$ is large, inputs from $U_Y=\{v\in H:A(v,H_Y)=0\}$ have flat $Y$-periods, so their exterior primitive corrections are single-valued meromorphic functions on $Y$. Filtering linear maps from polynomials into $U_Y$ as differential operators bounds $\dim U_Y\ge\max(u,m)$ from above (Proposition~\ref{pr:operators}). Combined with a Takagi metric multiplier inequality (Lemma~\ref{lem:signmetric}) and constancy of $u$ along $B$, this proves that for $g\ge 1000$ \emph{every} sign branch fiber consists of a single hyperelliptic component $Y$ with $m=g-b\ge 0$ directly attached elliptic tails satisfying
\begin{equation}\label{intro:local}
  \max(u,m)\le 2\sqrt{g}+7, \qquad 4a_Y\ge g-3u-4
\end{equation}
(Corollary~\ref{cor:root}), with sharper constant bounds on $\max(u,m)$ whenever $a_Y\le 0.30g$.

\smallskip
\noindent\emph{4.\ Canonical syzygies via K3 carpets and the global slope comparison.}
At a sign branch, a canonical quadric on the smooth fibers lifts to first order only if its restriction to $Y$ lies in $(X_1-X_2)^2\Sym^2(\ker\ell_Y)$, the quadratic ideal of a canonical ribbon \cite{BE,PR}. Lifting modulo a regular linear form embeds this quadratic data into the graded algebra $C(a_Y,d_Y-a_Y)$ of a K3 carpet \cite{Deo,RS}, where $d_Y=b-1$. By degenerating to monomial subsystems on $\bP^1$, bounding a Wronskian Koszul module via \cite{AF}, and controlling leaf coefficients through two Laurent terms at the nodes, we obtain explicit upper bounds on the generic middle Koszul cycle dimensions of the moving system $V$ and of a general enlargement $W$ of $V$ by $\min(2,u)$ unitary directions (Proposition~\ref{pr:carpet}).

Globally on $f:S\to B$, we realize $W=V\oplus F$ after an auxiliary cover by taking a nearly flat subbundle $F\subset\cU$ via Bertini multisections on a Grassmann bundle, and consider the middle exterior power $\cV_k=\bigwedge^k Q$ of the dual evaluation kernel $Q$. Grothendieck--Riemann--Roch and filtrations of $f_*\cV_k$ and $f_*(\cV_p(D))$ by the number of $F$-factors and by the coefficient subspace $V$ bound the total torsion of $R^1f_*\cV_k$ from above in terms of the carpet syzygy bounds. On the other hand, hyperelliptic splitting at the sign branches and section-gluing estimates at ordinary nodal fibers bound the torsion from below. Comparing the two bounds against Langer's logarithmic Miyaoka--Yau inequality rules out sign branches altogether for $g\ge 1000$ (Proposition~\ref{pr:high}).

\smallskip
\noindent\emph{5.\ Reduction from higher dimension.}
Finally, following Moonen's strategy \cite{Moonen}, we take a special subvariety $S\subset\Ag$ of minimal positive dimension generically contained in $\Tg$. If $\dim S\ge 2$, its intersection with the decomposable locus is finite. Translating a totally geodesic disk of rank at least two by the real derived group and applying Royden's theorem and Ahlfors' variational inequality shows that the level Torelli cover over a neat arithmetic quotient presenting $S$ must ramify along a divisor---necessarily lying over smooth hyperelliptic Jacobians. Using the Lie triple structure of the Harish-Chandra tangent space, we construct a transverse linear arc $zA$ at a general point of this branch divisor with $2\le\rk A\le 2g/3+1$, directly contradicting the smooth local period bound $u<g/3-1$ of Corollary~\ref{cor:positive} even though the arc need not descend to a Shimura curve.

\smallskip
\noindent\emph{Organization and conventions.}
Section~\ref{sec:setup} sets up the uniformization and Torelli lift of a Shimura curve, and Section~\ref{sec:unramified} proves Theorem~\ref{unr:main} in the stationary case. Sections~\ref{sec:transfer}--\ref{sec:zero} develop the local period-expansion machinery, classify ramified dual graphs, and analyze the fourth and sixth period coefficients; Section~\ref{sec:branch} assembles these into the local bounds \eqref{intro:local} and the smooth-arc estimate. Sections~\ref{sec:carpet} and~\ref{sec:global} carry out the K3 carpet Koszul analysis and the global degree comparison. Section~\ref{sec:transverse} establishes the reduction from higher dimension, and Section~\ref{sec:end} completes the proofs of Theorems~\ref{main:statement} and~\ref{main:hyp} and Corollary~\ref{main:cm}. Theorem~\ref{main:geo} is proved in Appendix~\ref{app:geo}, alongside the complementary results in Appendices~\ref{app:matrix} and \ref{app:sharp}--\ref{app:surf}.

Throughout the paper we work over $\bC$. For $j\in\bZ$ we denote by $S_j=H^0(\bP^1,\cO_{\bP^1}(j))$ (occasionally written $R_j$) the space of binary forms of degree $j$, identified in an affine chart with polynomials of degree at most $j$, with $S_j=0$ for $j<0$. Supporting divisors on $\bP^1$ are allowed to be nonreduced. For a real number $x$ we write $x_+:=\max(x,0)$. All ranks, dimensions, and lengths are over $\bC$ unless a real structure is explicitly indicated.

\section{The Torelli lift of a Shimura curve}\label{sec:setup}

Assume throughout this section that $g\ge 4$, and let $C^\circ$ be a neat uniformizing curve of a Shimura curve in $\Ag$ generically contained in $\Tg$. We recall the polarized splitting of its weight-one variation of Hodge structure, construct the semistable family of curves over its sign cover, and record the resulting preliminary slope bound; compare \cite{VZ03,VZ,Moller,CLZ,LZ,MoonClass}.

\subsection{Uniformization, Hodge splitting, and the sign cover}\label{subsec:sign-cover}

Pass to a neat finite cover of $C^\circ$ mapping to the fine moduli space $\Ag[N]$ with full symplectic level $N\ge 3$ and having unipotent monodromy at every cusp. Let $C$ be the smooth projective compactification of $C^\circ$ and $\Sigma_C:=C\setminus C^\circ$ the reduced cusp divisor. After passing to a further finite cover unramified over $C^\circ$, we may assume $g(C)\ge 2$. Indeed, when $\Sigma_C=\varnothing$ the hyperbolic curve $C$ already has $g(C)\ge 2$. When $\Sigma_C\ne\varnothing$, the fundamental group $\pi_1(C^\circ)$ is free of rank $d_0\ge 2$; its mod-$n$ abelianization has order $n^{d_0}$ while each peripheral loop generates a subgroup of order at most $n$, providing covers unramified over $C^\circ$ with $m\ge 4$ cusps. Taking a cyclic cover of prime degree $p>m$ with peripheral monodromies $1,\dots,1,-(m-1)\pmod p$ yields a cover totally ramified at those $m$ cusps, whose genus grows arbitrarily large with $p$ by the Riemann--Hurwitz formula.

The lift of the period map of $C^\circ$ to the Siegel upper half-space $\mathfrak{H}_g$ is a totally geodesic holomorphic disk. At any base point, pass to the Harish-Chandra bounded realization by writing nearby $(1,0)$-spaces as graphs of linear maps from $H:=H^{1,0}$ to $\overline H=H^{0,1}$ in the central cohomology. In conjugate orthonormal bases, the totally geodesic disk has equation
\begin{equation}\label{eq:disknew}
  Z(z)=zA, \qquad A^t=A, \qquad AA^*A=A,
\end{equation}
where $z$ is the unit disk coordinate centered at the base point (see \cite[Chapter~4]{MokBook}). Explicitly, the Lie triple bracket relation between the holomorphic tangent $A$ and its conjugate places $A\overline{A}A=AA^*A$ on the complex line spanned by $A$, so all nonzero singular values of $A$ coincide; after rescaling $z$, Takagi's factorization for complex symmetric matrices brings $A$ to $\diag(I_r,0)$, and uniqueness of geodesics identifies the disk with the diagonal disk. The positive integer $r:=\rk A$ is constant along $C^\circ$; we set $u:=g-r$.

In these disk coordinates, the real weight-one variation of Hodge structure splits orthogonally with respect to the symplectic polarization into two intrinsic flat subvariations (cf.\ \cite[Proposition~3.4]{VZ03}, \cite[\S2]{Moller}). The constant part is the maximal subspace on which all complex structures parameterized by the disk agree; it carries a fixed complex structure and a unitary monodromy representation. Its symplectic complement is isomorphic over $\bR$ to the tensor product of the standard two-dimensional representation of $\SL_2(\bR)$---carrying the tautological varying complex structure of the disk---with an $r$-dimensional real Euclidean multiplicity space. Indeed, any symplectic transformation preserving the disk acts on the varying factor via $\PSL_2(\bR)$; after twisting by a lift to $\SL_2(\bR)$, it commutes with all complex structures of the disk, which generate on the standard factor the full real associative algebra $M_2(\bR)$, so the residual action on the multiplicity space is orthogonal. Passing to a further finite cover unramified over $C^\circ$, we may lift the uniformizing subgroup of $\PSL_2(\bR)$ to $\SL_2(\bR)$ with unipotent cusp monodromies---for example by reducing the finitely generated subring of matrix entries in the double preimage modulo a maximal ideal of odd residue characteristic and passing to the congruence kernel, which excludes $-I$ and parabolics of trace $-2$. Because the total cusp monodromy is unipotent and any unipotent orthogonal or unitary transformation is the identity, both the multiplicity local system and the constant unitary local system have trivial local monodromy at every cusp.

Consequently, on the compactification $C$, Deligne's canonical extension of the Hodge bundle splits as the direct sum of a rank-$u$ flat unitary bundle and the tensor product of a rank-$r$ flat unitary bundle with a line bundle $L_C$ of degree $\frac12\deg K_C(\Sigma_C)$. Here $L_C^{\otimes 2}\simeq K_C(\Sigma_C)$ via the uniformizing logarithmic Higgs isomorphism, which extends across each cusp because the upper half-plane period parameter behaves as a nonzero multiple of $\log t$ in a local coordinate $t$.

We now lift the family of Jacobians to a family of curves. Let $\Mg^{\mathrm{ct}}[N]$ denote the fine moduli space of stable curves of compact type equipped with a full level-$N$ symplectic structure on their Jacobians. By \cite[Lemmas~6.1--6.2]{Re}, the level Torelli morphism $j_N:\Mg^{\mathrm{ct}}[N]\to\Ag[N]$ is representable and proper; over the locus of smooth Jacobians its geometric fibers have cardinality at most two by strong Torelli \cite[Theorem~12.1]{Milne}, the two points differing by negation $[-1]$ of the level identification (and coinciding precisely over the hyperelliptic locus). Choosing a dominant irreducible component of the reduced fiber product $C^\circ\times_{\Ag[N]}\Mg^{\mathrm{ct}}[N]$, normalizing, and completing yields a finite morphism $\pi:B\to C$ of smooth connected projective curves of degree at most two, carrying a family of compact-type stable curves over $B\setminus\pi^{-1}(\Sigma_C)$. Over the cusps we pass to a further finite cover of $B$, ramified only over $\pi^{-1}(\Sigma_C)$ with sufficiently divisible ramification indices (furnished by finite uniformizing orbifold covers), to achieve semistable reduction. We retain the notation $\pi:B\to C$ after this cusp base change.

Let $f:S\to B$ be the resulting regular relatively minimal semistable surface. Put $\Sigma:=(\pi^{-1}\Sigma_C)_{\mathrm{red}}$, and let $P\subset B\setminus\Sigma$ be the reduced interior ramification divisor of the map to the original Shimura curve (pulled back \'etale-locally under any auxiliary cusp cover), whose points have ramification index two; we refer to the points of $P$ as \emph{interior sign branches}. Recall that Deligne's canonical extension of the weight-one Hodge bundle of a semistable family of curves identifies canonically with $E:=f_*\omega_f$, where $\omega_f=\omega_{S/B}$ is the relative dualizing sheaf \cite[\S2]{Steenbrink} (see also \cite{Peters}). Writing $h$ for the pullback to $B$ of $\deg L_C=\frac12\deg K_C(\Sigma_C)$, the logarithmic Riemann--Hurwitz formula and the polarized Hodge splitting yield
\begin{equation}\label{eq:hodgebase}
\begin{gathered}
  \deg K_B(\Sigma)=2h+|P|, \qquad E=f_*\omega_f=V\oplus\cU, \\
  \deg E=rh, \qquad \mu(V)=h, \qquad \deg\cU=0,
\end{gathered}
\end{equation}
where $V$ is polystable of rank $r$ and slope $\mu(V)=h$, and $\cU$ is flat unitary of rank $u$. At every interior point $b\in B\setminus\Sigma$, the fibers $V_b$ and $\cU_b$ coincide in the centered chart \eqref{eq:disknew} with $(\ker A)^\perp$ and $\ker A$, respectively.

Near an interior point $b\in B\setminus\Sigma$ with local parameter $s$, the lifted period graph is $Z(s)=s^e A$, where $e=1$ for $b\notin P$ and $e=2$ for $b\in P$. When $b\in P$, comparing the two sheets over the punctured disk produces a deck involution covering $s\mapsto -s$ that negates the level structure on the generic Jacobian; by separatedness of stable models it extends uniquely to an involution of the local stable family acting as $-I$ on the central cohomology $H^1(X_b,\bZ)$ (cf.\ \cite[\S3]{LZ}). Indeed, the negative of the induced integral involution is congruent to $I$ modulo $N\ge3$, hence equals $I$. Notice that if the general fiber of $S\to B$ is hyperelliptic, the initial level Torelli lift already has degree one and $P=\varnothing$.

\subsection{A preliminary slope bound}\label{subsec:xiao-bound}

Applying Xiao's slope method \cite[Lemma~2]{Xiao} to the splitting \eqref{eq:hodgebase} yields the classical rank inequality of Chen, Lu, and Zuo \cite{CLZ}, which we record with its short proof in order to track strictness in the presence of nodes.

\begin{lem}[{cf.\ \cite[Lemma~2]{Xiao}, \cite{CLZ}}]\label{lem:xiao}
Let $\delta$ denote the total number of nodes in the fibers of the regular relatively minimal semistable model $f:S\to B$. Then
\[
  12rh-\delta = K_{S/B}^2 \ge h(2g+2r-4).
\]
In particular,
\begin{equation}\label{eq:xiao}
  5r\ge g-2,
\end{equation}
with strict inequality whenever $\delta>0$.
\end{lem}

\begin{proof}
Write $K:=K_{S/B}$ and let $X$ denote the class of a fiber. Let $D_0$ be the vertical and horizontal fixed divisor of the evaluation image of $f^*V\to\omega_f$. Then $M:=K-D_0-hX$ is nef: on any vertical component $f^*V$ is trivial and $M$ has nonnegative degree by construction, while on the normalization of an irreducible horizontal curve $C'$ of degree $d'$ over $B$, the pullback of $K-D_0$ minus the residual base divisor is a line-bundle quotient of the polystable bundle $V|_{C'}$ of slope $d'h$. The relative canonical class $K$ is likewise nef on $S$ by relative minimality (using adjunction and Hurwitz's formula $KC'\ge -(C')^2>0$ on any horizontal curve with $(C')^2<0$, and $K=M+D_0+hX$ if $(C')^2\ge0$).

Restricting to a general smooth fiber $X$, the moving series induced by $V$ has dimension $r-1$ and underlying special line bundle $(K-D_0)|_X$, so Clifford's theorem gives $MX\ge 2r-2$ (including when $(K-D_0)|_X=K_X$, where $MX=2g-2$). Since $KM=M^2+hMX+MD_0\ge hMX$, combining Noether's formula $12\deg E=K^2+\delta$ \cite{CH} with nefness of $K$ and $M$ gives
\[
  12rh-\delta = K^2 = K(M+D_0+hX) \ge h(2g-2)+KM \ge h(2g+2r-4),
\]
from which \eqref{eq:xiao} and the strictness for $\delta>0$ follow since $h>0$.
\end{proof}

\section{Stationary fibers and the square of the Abel class}\label{sec:unramified}

An interior ramification point of the period map will be called \emph{stationary} if the family of stable curves is trivial over the first infinitesimal neighborhood of that point---equivalently, if its first-order Kodaira--Spencer class, including all node-smoothing and marking velocities, vanishes. In this section we establish a bound on the moving rank $r$ (and hence on $g$) whenever every interior ramification point is stationary, a setting that includes unramified Torelli lifts.

\subsection{Setting and main result}\label{subsec:unr-setting}

Let $B$ be a smooth connected projective curve, $\Sigma\subset B$ a reduced divisor (possibly empty), and $\Bo:=B\setminus\Sigma$. Let $f:S\to B$ be a relatively minimal regular semistable family of curves of genus $g\ge 2$ with smooth general fiber, obtained by resolving the stable model where necessary, and assume that every fiber over $\Bo$ is of compact type. Put $\So:=f^{-1}(\Bo)$, let $\pi_{\cA}:\cA\to\Bo$ be the principally polarized abelian scheme of Jacobians of the fibers over $\Bo$, and denote by $\HH$ the polarized real homology variation of weight $-1$ associated with $\cA$.

Assume that, possibly after passing to a finite cover of $B$ unramified over $\Bo$, there is an orthogonal decomposition of polarized real variations of Hodge structure
\begin{equation}\label{unr:split}
  \HH=\MM\oplus\UU, \qquad \MM=\LL\tens\TT, \qquad r:=\rk_{\bR}\TT>0,
\end{equation}
with the following properties:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\LL$ is the pullback of a rank-two real uniformizing variation on a finite-area hyperbolic curve under a finite morphism with reduced inverse image of the cusps equal to $\Sigma$ and with at most simple interior ramification along a reduced divisor $R_0\subset\Bo$, such that \emph{every point of $R_0$ is stationary} for the stable model of $f$;
\item the dual variation $\LL^\vee$ has canonical Hodge line bundle $L$ on $B$ whose logarithmic Higgs field
\begin{equation}\label{unr:higgs}
  L\longrightarrow L^{-1}\tens K_B(\Sigma)
\end{equation}
has zero divisor $R_0$;
\item $\TT$ carries a parallel positive-definite metric of pure Hodge type $(0,0)$, $\MM$ carries the tensor-product polarization, and $\UU$ is a unitary variation with flat Hodge filtration;
\item all local monodromies around $\Sigma$ are unipotent, so that $\TT$ and $\UU$ have trivial local monodromy at $\Sigma$ and extend as flat local systems across $B$, and all Hodge bundles over $B$ denote Deligne's canonical extensions.
\end{enumerate}
For the Torelli lift of a Shimura curve whose interior sign branches are all stationary, these hypotheses were verified in Section~\ref{sec:setup}.

\begin{thm}\label{unr:main}
Under the hypotheses above, the moving rank $r$ satisfies:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item if $\Sigma=\varnothing$, then $r\le 4$;
\item if $\Sigma\ne\varnothing$, then $r\le 3$;
\item if every fiber over $\Bo$ is smooth, then $r\le 1$.
\end{enumerate}
In particular, for a Shimura curve lift as in Section~\ref{sec:setup} with all interior sign branches stationary, one has $g\le 21$ when $\Sigma=\varnothing$ and $g\le 16$ when $\Sigma\ne\varnothing$.
\end{thm}

The proof of Theorem~\ref{unr:main} occupies Subsections~\ref{subsec:abel-edges}--\ref{unr:rank}. We construct the Betti one-form $\eta$ of a pluricanonical Abel map in Subsection~\ref{subsec:abel-edges}, introduce two projections $P$ and $D_0$ of its exterior square in Subsection~\ref{subsec:two-proj}, determine the cusp asymptotics of $\eta$ in Subsection~\ref{unr:localends}, prove the vanishing of the middle Leray component $f_*(\eta\wedge P)$ in Subsection~\ref{subsec:vanish-middle}, evaluate the open-surface and cusp-boundary intersection pairings in Subsection~\ref{subsec:intersections-cusps}, and compare the resulting edge sums in Subsection~\ref{unr:rank}.

\subsection{The pluricanonical Abel class and separating edges}\label{subsec:abel-edges}

Fix an integer $n\ge 2$ large enough that the $n$th power of the relative dualizing sheaf on the stable model is relatively very ample, and set $d:=n(2g-2)$. On each smooth fiber $X$ we consider the morphism
\[
  \nu_X:X\longrightarrow\Jac(X), \qquad p\longmapsto [dp-nK_X].
\]
Locally over $\Bo$, we may represent $nK$ by a reference divisor $D_{\mathrm{ref}}$ consisting of $d$ disjoint local sections meeting the central stable fiber at smooth points: indeed, a section of $\omega_{X_0}^{\otimes n}$ on a stable fiber $X_0$ with simple zeros off the nodes lifts to nearby fibers by cohomology and base change since $H^1(X_0,\omega_{X_0}^{\otimes n})=0$, and its zero locus lifts disjointly from the exceptional bridges of $S$. Because $\cA\to\Bo$ is proper and every rational exceptional tree on a fiber of $S$ maps to a single point of an abelian variety, resolving the indeterminacy of the fiberwise rational map on the smooth surface $S$ shows that $\nu_X$ extends to a morphism $\nu:\So\to\cA$ over $\Bo$.

Write $\nu/d$ locally for a lift of $\nu$ to the fiberwise universal cover divided by $d$. On first homology of a smooth fiber (and, by collapsing separating vanishing circles, on the direct sum of the first homologies of the positive-genus components of any compact-type fiber over $\Bo$), $\nu/d$ induces the canonical identification with the first homology of the Jacobian. Since local lifts differ by flat period translations divided by $d$, the exterior derivative of $\nu/d$ in the flat real homology bundle defines a global closed one-form
\[
  \eta\in A^1(\So,f^*\HH),
\]
equivalently the pullback divided by $d$ of the tautological Betti one-form on $\cA$. Denote by $\eta_M$ and $\eta_U$ its projections to $f^*\MM$ and $f^*\UU$. Locally on $\Bo$, choose a flat orthonormal frame of $\TT$, a flat symplectic frame of $\LL$, and the corresponding upper half-plane period coordinate $\tau$, and write the entries of $\eta_M$ as $(\dd x_i,\dd y_i)$ for $1\le i\le r$. Projecting the holomorphic logarithm of $\nu$ modulo $F^0$ shows that
\[
  u_i:=x_i+\tau y_i \qquad\text{and}\qquad \zeta_i:=\dd u_i-y_i\,\dd\tau=\dd x_i+\tau\,\dd y_i
\]
are locally holomorphic functions and smooth $(1,0)$-forms on $\So$, respectively, whose restrictions to each smooth fiber form $r$ linearly independent holomorphic differentials. The $(1,1)$-form
\[
  V:=\sum_{i=1}^r V_i, \qquad V_i:=\dd x_i\wedge\dd y_i=\frac{\ii}{2\operatorname{Im}\tau}\zeta_i\wedge\overline{\zeta_i},
\]
is independent of the local frames, globally defined and semipositive on $\So$, and has integral $r$ on every fiber.

Consider now a singular fiber over $b\in\Bo$. In a centered Harish-Chandra graph chart at $b$, the local period map has matrix $zA$, where $\ord_b(z)=e$ equals $2$ for $b\in R_0$ and $1$ otherwise, and $A$ is unitarily congruent to $\diag(I_r,0)$ by the rank-two uniformizing structure \eqref{unr:split}--\eqref{unr:higgs}. Normalizing $\tau=\ii$ at $b$ and letting $C$ be the $g\times r$ matrix expressing $\zeta_1,\dots,\zeta_r$ in an orthonormal basis adapted to the positive-genus components of the fiber, adjusting the phase of $z$ gives $A=\overline{C}C^*$, so
\begin{equation}\label{unr:takagi}
  A=WW^t, \qquad W:=\overline{C}, \qquad W^*W=I_r.
\end{equation}

\begin{lem}\label{unr:cross}
At any singular fiber over $b\in\Bo$, every edge of the dual tree of the stable model separates two subtrees of positive genus and has smoothing order exactly $e=\ord_b(z)$. Moreover, the off-diagonal block of $A$ across the cut determined by that edge has rank one.
\end{lem}

\begin{proof}
A separating edge partitions the integral symplectic homology lattice into two orthogonal summands, both of positive rank by stability. If the corresponding off-diagonal block of $A$ vanished, the period graph $zA$ would remain block diagonal and the nearby Jacobians would split as polarized products, contradicting Torelli's theorem for smooth connected curves.

In versal coordinates with independent node-smoothing parameters, any cross-period entry between two positive-genus components vanishes along the boundary divisor of every node on the unique path joining them, and is therefore divisible by the product of those smoothing parameters. Every node-smoothing parameter on the stable model has vanishing order at least $e$ at $b$ (automatically for $e=1$, and by stationarity for $e=2$). Consequently, at order $e$ across a given edge, only the two components directly incident to that edge can contribute, and only when the edge itself smooths to order $e$. By the separating variational formula \cite[Corollary~4.6]{HN}, the leading off-diagonal block of the period matrix across that edge is a nonzero scalar multiple of the outer product of the two canonical flag-evaluation vectors; passing from period coordinates to the centered graph chart multiplies this cross block on the left and right by invertible diagonal-block factors, preserving rank one.
\end{proof}

On the regular surface $S$, each stable node of smoothing order two is resolved by inserting a single rational $(-2)$-bridge, producing two edges of $S_b$ that induce the same partition of the positive-genus components. In what follows we index interior separating edges $e$ on the \emph{regular} model $S$. Orienting the dual tree of each singular interior fiber away from a chosen root, let $E_e$ denote the vertical divisor supported on the far subtree of edge $e$; these subtrees satisfy $E_e\cdot E_{e'}=-\delta_{ee'}$. Partitioning the rows of $W=(W_1;W_2)$ into the far side $W_1$ and near side $W_2$ of $e$, we set
\[
  Q_e:=W_1^*W_1=X_e+\ii Y_e, \quad q_e:=\tr Q_e, \quad z_e:=\tr(Q_e^2)-\tr(Q_e\overline{Q_e})=2\|Y_e\|^2,
\]
where $X_e$ is real symmetric, $Y_e$ is real skew-symmetric, and $\|\cdot\|$ denotes the Hilbert--Schmidt norm. Notice that changing the common phase of $W$ in \eqref{unr:takagi} leaves $Q_e$ unchanged, whereas conjugating $W$ conjugates $Q_e$ while leaving $X_e$, $q_e$, and $z_e$ unchanged.

\subsection{Two projections of the Betti exterior square}\label{subsec:two-proj}

We extract two closed real two-forms on $\So$ from $\eta_M\wedge\eta_M$. The first projection $P$ takes values in $f^*\frakR$, where
\[
  \frakR:=\Sym^2\LL\tens\bigwedge^2\TT.
\]
In the local flat symplectic frame of $\LL$ and orthonormal frame of $\TT$, its component at an exterior basis vector $e_i\wedge e_j$ ($1\le i<j\le r$) is the symmetric $2\times 2$ matrix with entries
\begin{equation}\label{unr:abc}
  a=\dd x_i\wedge\dd x_j, \qquad b=\tfrac12(\dd x_i\wedge\dd y_j+\dd y_i\wedge\dd x_j), \qquad c=\dd y_i\wedge\dd y_j.
\end{equation}
Equipping $\frakR$ with the invariant bilinear pairing $K$ summed over $i<j$ via $\frac12(ac'+ca')-bb'$ (combined with exterior multiplication of differential forms), each pair contributes $-\frac32 V_i\wedge V_j$, and since $V_i^2=0$ we obtain
\begin{equation}\label{unr:ptP}
  K(P,P)=-\frac34 V^2.
\end{equation}

The second projection takes values in the flat Euclidean local system $\Sym^2\TT$ (identifying $\det\LL\simeq\bR$ via the symplectic pairing). In the orthonormal frame of $\TT$ it is the symmetric $r\times r$ matrix $D=(D_{ij})$ of real closed $(1,1)$-forms given by
\begin{equation}\label{unr:D}
  D_{ij}:=\frac{\dd x_i\wedge\dd y_j+\dd x_j\wedge\dd y_i}{2}, \qquad D_0:=D-\frac{1}{r}V I_r.
\end{equation}
Since $\tr D=V$ and $D_{ij}^2=-\frac12 V_i\wedge V_j$ for $i\ne j$, the ordered matrix-entry pairing $\pair{A}{B}=\sum_{i,j}A_{ij}\wedge B_{ij}$ satisfies
\begin{equation}\label{unr:ptD}
  \pair{D_0}{D_0}=-\left(\frac12+\frac1r\right)V^2.
\end{equation}

\begin{lem}\label{lem:edge-integrals}
On any smooth fiber $X$ one has $\int_X P=0$ and $\int_X D=I_r$ (so $\int_X D_0=0$). For every interior edge $e$ of the regular model, setting $P_e:=\int_{E_e}P$, one has
\begin{equation}\label{unr:edge}
  K(P_e,P_e)=\sum_{i<j}(Y_e)_{ij}^2=\frac12\|Y_e\|^2=\frac{z_e}{4}, \qquad \int_{E_e}D=X_e.
\end{equation}
\end{lem}

\begin{proof}
Normalize $\tau=\ii$ at the base point of the fiber containing $E_e$. On the positive-genus components in $E_e$, the restrictions of $\zeta_i=\dd x_i+\ii\dd y_i$ are holomorphic $(1,0)$-forms, so $\zeta_i\wedge\zeta_j=0$, while $\frac{\ii}{2}\int_{E_e}\zeta_i\wedge\overline{\zeta_j}$ computes the $(i,j)$-entry of the Hermitian compression $Q_e=X_e+\ii Y_e$ by \eqref{unr:takagi}. Separating real and imaginary parts shows that $\int_{E_e}D_{ij}=(X_e)_{ij}$, while in \eqref{unr:abc} the middle integral $\int_{E_e}b$ vanishes and $\int_{E_e}a=\int_{E_e}c=(Y_e)_{ij}$. Summing $K$ over $i<j$ yields \eqref{unr:edge}; applying the same calculation to a whole smooth fiber where $W^*W=I_r$ gives the fiber integrals.
\end{proof}

\subsection{Local asymptotics of Abel integrals at cusps}\label{unr:localends}

Assume $\Sigma\ne\varnothing$ and fix a cusp in $\Sigma$. Choose a local coordinate $t$ on $B$ centered at the cusp so that the upper half-plane uniformizing coordinate is
\[
  \tau=\frac{k\log t}{2\pi\ii}=\theta+\ii R,
\]
where $k>0$ is the parabolic translation length of the local monodromy generator. Near a node $xy=t$ of the regular semistable fiber over $t=0$, write
\[
  \xi:=\frac{k\log x}{2\pi\ii}=\phi+\ii\ell, \qquad s:=\frac{\ell}{R}\in[0,1],
\]
so that both $\theta$ and $\phi$ have period $k$.

\begin{lem}\label{lem:cusp-abel}
On a local branch of the logarithm near $t=0$, the moving holomorphic Abel coordinates admit the expansion
\begin{equation}\label{unr:local}
  u_i=c_i\tau+a_i\xi+G_i+\ii H_i
\end{equation}
near each node $xy=t$, where $c_i,a_i\in\bR$ and $G_i+\ii H_i$ is holomorphic on the ambient bidisk, and $u_i=c_i\tau+G_i+\ii H_i$ (i.e.\ $a_i=0$) on smooth neighborhoods of the central fiber. Moreover, in a flat frame of $\UU$, the unitary holomorphic Abel coordinates extend holomorphically across the central fiber.
\end{lem}

\begin{proof}
On smooth fibers near the cusp, each moving differential $\zeta_i$ has periods $A_i+\tau B_i$ ($A_i,B_i\in\bR$) along flat cycles. Because $\tau$ shifts by $k$ after one positive turn around $t=0$, single-valuedness forces $B_i=0$ on every monodromy-invariant cycle. Likewise, a flat unitary differential has locally constant periods on flat cycles, and its periods vanish on every vanishing cycle: indeed, the disjoint vanishing circles $\delta_j$ govern the Picard--Lefschetz variation $v\mapsto\pm\sum_j(v\cdot\delta_j)\delta_j$, whose real image equals the span of the $\delta_j$ and is annihilated by any monodromy-invariant period functional.

Choose $g$ monodromy-invariant cycles consisting of an $A$-half of a symplectic basis on each normalized component of the central fiber together with the vanishing circles at the nodes outside a spanning tree of the dual graph. Integrating sections of $f_*\omega_f$ over these $g$ cycles produces holomorphic functions of $t$ whose values at $t=0$ determine all node residues (via the residue theorem along the spanning tree) and then all component differentials, hence form an invertible $g\times g$ period matrix near $t=0$. Since $\zeta_i$ and the flat unitary $(1,0)$-forms have constant periods on these $g$ invariant cycles, they extend across $t=0$ as holomorphic sections of $f_*\omega_f$.

On a nodal bidisk $xy=t$, any section of $\omega_f$ has the form $F(x,y)\,\dd x/x$ with $F$ holomorphic. In the Taylor expansion of $F(x,y)$, monomials $x^p y^p=(t)^p$ compute $(2\pi\ii)^{-1}$ times the period around the vanishing circle---which is a real constant for $\zeta_i$ and zero in the unitary case---while every monomial $x^p y^q$ with $p\ne q$ integrates holomorphically to $(p-q)^{-1}x^p y^q$. Hence a local relative primitive of $\zeta_i$ has logarithmic part $a_i\xi$ with $a_i\in\bR$, whereas a unitary $(1,0)$-form has a holomorphic relative primitive. Averaging integrals from the $d$ smooth local sections of $D_{\mathrm{ref}}$ along fixed chains of charts (noting that traversing a neck $xy=t$ between its two boundary collars adds a real multiple of $k(\log x+\log y)/(2\pi\ii)=\tau$, and changing branches adds periods of the form $A_i+\tau B_i$) establishes \eqref{unr:local} and the holomorphicity of the unitary coordinates.
\end{proof}

\subsection{Vanishing of the middle Leray component of \texorpdfstring{$P$}{P}}\label{subsec:vanish-middle}

\begin{prop}\label{unr:vertical}
Over the locus of smooth fibers in $\Bo$, the pushforward differential form $f_*(\eta\wedge P)$ vanishes identically.
\end{prop}

\begin{proof}
Over the smooth locus $B_{\mathrm{sm}}\subset\Bo$ of $f$, consider the closed one-form
\[
  \alpha:=f_*(\eta\wedge P)\in A^1(B_{\mathrm{sm}},\HH\tens\frakR).
\]
Embed $\frakR$ into $\HH^{\tens 2}$ by symmetrizing the $\LL$-factors and alternating the $\TT$-factors. Let $\psi$ be the real symplectic polarization on $\HH$ normalized by $\psi(e_j,f_j)=1$ on symplectic pairs, and let $\Psi:=\psi^{\tens 3}$ be the induced pairing on $\HH^{\tens 3}$ combined with exterior multiplication on forms. Because the $(1,0)$-part of $\eta$ takes values in Hodge type $(-1,0)$, the $(1,0)$-component $\alpha'$ has coefficient Hodge type $(-2,-1)$ and its conjugate $\alpha''$ has type $(-1,-2)$. In normalized frames $Q_j=(e_j-\ii f_j)/2$ one has $\psi(Q_j,\overline{Q}_l)=\frac{\ii}{2}\delta_{jl}$, so ordered basis tensors with two $Q$-factors and one $\overline{Q}$-factor are mutually orthogonal with pairing against their conjugates equal to $\ii/8$. Consequently, $\Psi(\alpha,\alpha)$ is a smooth nonnegative $(1,1)$-form on $B_{\mathrm{sm}}$ that vanishes at a point if and only if $\alpha$ vanishes there.

Decompose the flat connection on $\HH\tens\frakR$ into its Hodge-type components $\nabla=D'+\Theta+D''+\overline{\Theta}$, where $\Theta$ has form type $(1,0)$ and shifts coefficient Hodge type by $(-1,+1)$. We observe that
\[
  \Theta:(\HH\tens\frakR)^{-1,-2}\longrightarrow(\HH\tens\frakR)^{-2,-1}\tens K_{\Bo}
\]
is an isomorphism over $\Bo\setminus R_0$ whose inverse $\Theta^{-1}$ has at most a simple pole at each point of $R_0$. Indeed, decomposing $\LL\tens\Sym^2\LL\simeq\Sym^3\LL\oplus(\LL\tens\det\LL)$ and splitting the flat factor $\UU=\UU^{-1,0}\oplus\UU^{0,-1}$ in $\UU\tens\Sym^2\LL$, every summand in type $(-1,-2)$ maps isomorphically onto its target via a nonzero scalar multiple of the dual uniformizing Higgs map \eqref{unr:higgs}, while the flat factor $\TT$ is unaffected.

Set $\lambda:=\Theta^{-1}\alpha'$ over $B_{\mathrm{sm}}\setminus R_0$. The $(-2,-1)$-component of $\dd_\nabla\alpha=0$ reads $D''\alpha'+\Theta\wedge\alpha''=0$; since $D''\Theta=0$, this gives $D''\lambda=\alpha''$. Because $D'\lambda$ and $\overline{\Theta}\lambda$ pair trivially against $\alpha$ for form-degree and Hodge-type reasons, we obtain the exact energy identity
\begin{equation}\label{unr:exactenergy}
  \dd\Psi(\lambda,\alpha)=\Psi(\alpha,\alpha).
\end{equation}
To conclude $\alpha=0$ via Stokes's theorem, it suffices to show that the integral of $\Psi(\lambda,\alpha)$ around shrinking circles centered at ordinary interior singular values, points of $R_0$, and cusps in $\Sigma$ tends to zero.

\smallskip
\noindent\emph{Ordinary interior singular fibers.}
Near $b\in\Bo\setminus R_0$, the form $\eta$ is smooth on $S$. On a nodal chart $xy=t$, writing $\dd y=\dd t/x-y\,\dd x/x$ on the region $|x|\ge|y|$ (and interchanging $x,y$ on $|y|\ge|x|$) shows that the fiber integral of any smooth three-form has horizontal coefficients bounded by $\int O(|x|^{-1})\,\dd^2 x=O(1)$. Since $\Theta^{-1}$ is smooth at $b$, $\Psi(\lambda,\alpha)$ is bounded near $b$ and its integral over $|t|=\varepsilon$ is $O(\varepsilon)\to 0$.

\smallskip
\noindent\emph{Stationary ramification points.}
Near $b\in R_0$ with local coordinate $s$, we claim that $\alpha=o(1)$ as $s\to 0$. Over a small disk around $b$, the morphism $\nu$ factors through the normal stable total space (whose singularities have the form $xy=s^2$), because every rational bridge maps to a point in an abelian fiber. Modulo $s^2$, both the stable family and the marked Jacobian family are products---the former by stationarity and the latter by $Z(s)=s^2A$. Choosing the reference divisor $D_{\mathrm{ref}}$ stationary modulo $s^2$ (lifting the constant first-order jet by base change), the base-direction derivative of $\nu$ at $s=0$ is a global section of $\nu_0^*T_{\cA_b}\simeq\cO_{X_b}\tens\Lie(\cA_b)$, hence a constant vector on the connected projective curve $X_b$; because the sum of the $d$ reference sections maps identically to $0\in\cA$, multiplication by $d$ kills this constant vector. Back on the regular surface $S$, it follows that along $S_b$ the Betti differential $\eta$ annihilates a horizontal complex tangent line on the smooth locus of the positive-genus components and annihilates the vertical tangent line along every rational bridge. Hence the three-form $\eta\wedge P$ vanishes identically along $S_b$ (including at the nodes by continuity), so its coefficients are uniformly $o(1)$ as $s\to 0$. Integrating over $xy=s$ as above gives $\alpha=o(1)$. Since $\Theta^{-1}$ has only a simple pole at $b$, we obtain $\Psi(\lambda,\alpha)=o(|s|^{-1})$ in a smooth frame, whose integral over $|s|=\varepsilon$ tends to zero.

\smallskip
\noindent\emph{Cusps.}
Near a cusp in $\Sigma$, we verify in the coordinates of Lemma~\ref{lem:cusp-abel} that the Hodge norm of the $\dd\tau$- and $\dd\overline{\tau}$-coefficients of $\alpha$ is $O(R^{-3/2})$ as $R\to\infty$. In Hodge-orthonormal moving frames, the normalized $(1,0)$-forms are
\[
  \frac{\zeta_i}{\sqrt{R}}=\frac{a_i(\dd\xi-s\,\dd\tau)+\dd(G_i+\ii H_i)-(H_i/R)\,\dd\tau}{\sqrt{R}}
\]
on a nodal bidisk, and the same expression with $a_i=0$ away from the nodes. On fixed compact component pieces away from the necks, vertical components are $O(R^{-1/2})$ and horizontal components are $O(R^{-3/2})$. On the half-neck $K_0\le\ell\le R/2$ in coordinates $(\xi,\tau)$, the holomorphic remainder satisfies $\partial_\tau(G_i+\ii H_i)|_\xi=O(e^{-\pi R/k})$ and $\partial_\xi(G_i+\ii H_i)|_\tau=O(e^{-2\pi\ell/k})$, so the vertical part of $\zeta_i/\sqrt{R}$ is $O(R^{-1/2})$ and the horizontal part is $O((1+\ell)R^{-3/2})$. When wedging two normalized moving forms, the proportional leading terms $a_i(\dd\xi-s\,\dd\tau)/\sqrt{R}$ cancel and every surviving factor of $\ell$ is multiplied by exponential decay, yielding $O(R^{-2})$. By Lemma~\ref{lem:cusp-abel}, flat unitary forms decay on the half-neck as $O(e^{-2\pi\ell/k})$ vertically and $O(e^{-\pi R/k})$ horizontally.

Integrating over the half-neck (which has $\xi$-area $O(R)$) and its symmetric counterpart $R/2\le\ell\le R-K_0$, three moving factors give a $\dd\tau$-coefficient of Hodge norm $O(R)\cdot O(R^{-5/2})=O(R^{-3/2})$, while one unitary and two moving factors give $O(R^{-2})$. Because $\Theta^{-1}$ has Hodge operator norm $O(R)$ on $\dd\tau$-coefficients in the upper half-plane model, $\Psi(\lambda,\alpha)=O(R^{-2})\,\dd\theta$ on the horizontal circle of height $R$ and period $k$, so its boundary integral vanishes as $R\to\infty$. Integrating \eqref{unr:exactenergy} over $B$ therefore yields $\alpha=0$.
\end{proof}

\subsection{Open-surface intersections and cusp boundary pairings}\label{subsec:intersections-cusps}

For $F\in\{P,D_0\}$, write $\cE_F$ for the coefficient local system of $F$ on $\Bo$ (namely $\frakR$ for $P$ and $\Sym^2_0\TT$ for $D_0$, the latter extending flatly across $B$), and write $\pair{\cdot}{\cdot}_F$ for $K$ or the ordered matrix-entry pairing, respectively. Orienting $\So$ by its complex structure, we establish the following global intersection relations.

\begin{prop}\label{prop:unr-intersections}
Under the hypotheses of Theorem~\ref{unr:main}, the sums over all interior separating edges $e$ of the regular model satisfy
\begin{align}
  3\int_{\So}V^2 &= \sum_e z_e, \label{unr:eq1} \\
  \left(\frac12+\frac1r\right)\int_{\So}V^2 &\ge \sum_e\left(\tr X_e^2-\frac{q_e^2}{r}\right)+\mathcal{B}, \label{unr:eq2}
\end{align}
where $\mathcal{B}=0$ when $\Sigma=\varnothing$, and $\mathcal{B}>0$ when $\Sigma\ne\varnothing$ and $r>1$.
\end{prop}

We prepare the proof of Proposition~\ref{prop:unr-intersections} with three lemmas. First, consider the closed one-form $\alpha_F:=f_*(\eta\wedge F)$ on $B_{\mathrm{sm}}$. For $F=P$ we have $\alpha_P=0$ by Proposition~\ref{unr:vertical}. For $F=D_0$, observe that the full moving pushforward $f_*(\eta_M^{\wedge 3})$ is alternating in its three $\MM=\LL\tens\TT$ slots; symmetrizing any pair of $\LL$-slots alternates the corresponding $\TT$-slots and therefore vanishes by Proposition~\ref{unr:vertical}, forcing $f_*(\eta_M^{\wedge 3})$ to be alternating in all three rank-two $\LL$-slots and hence zero. Contracting to form $D_0$ shows that $\alpha_{D_0}$ takes values entirely in the flat unitary local system $\UU\tens\cE_{D_0}$.

Because $D_0$ has type $(1,1)$ and $\UU=\UU^{-1,0}\oplus\UU^{0,-1}$ has flat Hodge splitting, the $(1,0)$-component of $\alpha_{D_0}$ is a holomorphic $\UU^{-1,0}\tens\cE_{D_0}$-valued one-form on $B_{\mathrm{sm}}$. Moreover, the local estimates established in the proof of Proposition~\ref{unr:vertical} for one unitary and two moving slots show that this component is bounded near interior singular values and is $O(R^{-2})\,\dd\tau=O((t(\log|t|)^2)^{-1})\,\dd t$ near cusps, hence extends to a global holomorphic one-form on $B$. Thus $\alpha_{D_0}$ extends as a smooth closed real one-form. Letting $\Psi_U$ denote $\psi|_{\UU}$ tensored with the matrix trace pairing on $\cE_{D_0}$, positivity of $\frac{\ii}{2}$ on $\UU^{-1,0}$ gives
\[
  \cE(D_0):=\int_B\Psi_U(\alpha_{D_0},\alpha_{D_0})\ge 0, \qquad \cE(P):=0.
\]

Let $B'\subset B_{\mathrm{sm}}$ be the open curve obtained by deleting $\Sigma$, all interior singular values of $f$, and one auxiliary smooth point. Using local primitives and cutoff functions near the deleted points, choose a smooth representative $\widetilde{\alpha}$ of the de~Rham class $[\alpha_{D_0}]\in H^1(B,\UU\tens\cE_{D_0})$ compactly supported inside $B'$, and define closed two-forms on $\So$ compactly supported over $B'$ by
\[
  G_{D_0}:=-\psi(f^*\widetilde{\alpha}\wedge\eta_U), \qquad G_P:=0,
\]
pairing only the $\UU$-factors via $\psi$. Expanding in a real symplectic frame of $\UU$ (where $\eta_U$ has canonical fiber integrals $\int_X a\wedge b=1$) directly yields
\[
  f_*(\eta\wedge G_{D_0})=\widetilde{\alpha} \qquad\text{and}\qquad \int_{\So}\pair{G_{D_0}}{G_{D_0}}_{D_0}=-\cE(D_0).
\]

\begin{lem}\label{unr:cmp}
For $F\in\{P,D_0\}$, the de~Rham class of $F$ in $H^2(\So,\cE_F)$ admits the decomposition
\begin{equation}\label{unr:vert}
  [F]=[G_F]-\sum_e [E_e]F_e+\text{\textup{(whole fiber classes)}}, \qquad F_e:=\int_{E_e}F,
\end{equation}
where $[E_e]$ denotes the Gysin class of the subtree divisor $E_e$. In particular, $[F]$ admits a smooth closed representative $F_0$ compactly supported in $\So$ such that
\begin{equation}\label{unr:compact}
  \int_{\So}\pair{F_0}{F_0}_F=-\cE(F)-\sum_e\pair{F_e}{F_e}_F.
\end{equation}
\end{lem}

\begin{proof}
Set $\widetilde{\alpha}=0$ for $F=P$. Over the affine curve $B'$, the difference $F-G_F$ has zero fiber integral by Lemma~\ref{lem:edge-integrals}, so its restriction to $f^{-1}(B')$ lies in the middle Leray piece $H^1(B',R^1f_*\bR\tens\cE_F)$. By fiberwise Poincar\'e duality, cupping with $\eta$ and pushing forward to $B'$ detects this class; since $f_*(\eta\wedge(F-G_F))=\alpha_F-\widetilde{\alpha}$ is exact on $B'$, the restriction of $[F-G_F]$ over $B'$ vanishes. By the excision sequence, $[F-G_F]$ is therefore supported on the finitely many excluded fibers in $\Bo$, hence is a linear combination of irreducible vertical component classes (deleting finitely many nodal points does not alter $H^2$ with vertical support). Modulo whole fiber classes, the subtrees $E_e$ form a basis of vertical component classes with intersection matrix $-I$, so pairing with each $E_e$ identifies the coefficients in \eqref{unr:vert}. Representing the Gysin classes in small disjoint disk neighborhoods of the excluded fibers away from $\Supp(G_F)$ (where $\cE_F$ is trivial and whole fibers have self-intersection zero and pair trivially with every $E_e$) produces a compactly supported representative $F_0$ satisfying \eqref{unr:compact}.
\end{proof}

When $\Sigma=\varnothing$, we may take $F_0=F$, and combining Lemma~\ref{unr:cmp} with \eqref{unr:ptP}, \eqref{unr:ptD}, and Lemma~\ref{lem:edge-integrals} immediately gives \eqref{unr:eq1} and \eqref{unr:eq2} with $\mathcal{B}=0$.

Suppose now that $\Sigma\ne\varnothing$, and choose a smooth one-form $\beta$ on $\So$ satisfying $\dd_\nabla\beta=F-F_0$. Letting $Y_R$ denote the three-dimensional boundary slice at height $R$ around a cusp, oriented as the outward boundary of the truncated surface, Stokes's theorem applied to $\pair{\beta}{F+F_0}_F$ yields
\begin{equation}\label{unr:end}
  \int_{\So}\pair{F}{F}_F=\int_{\So}\pair{F_0}{F_0}_F+\sum_{\text{cusps}}\lim_{R\to\infty}\int_{Y_R}\pair{\beta}{F}_F,
\end{equation}
provided the limits exist. To evaluate these boundary integrals, work near a single cusp in the coordinates of Lemma~\ref{lem:cusp-abel} and pass to the single-valued \emph{sheared frame} of $\LL$ whose form entries are
\begin{equation}\label{unr:shear}
\begin{aligned}
  \mathsf{X}_i &:= \dd x_i+\theta\,\dd y_i = a_i(\dd\phi-s\,\dd\theta)+\dd G_i-\frac{H_i}{R}\,\dd\theta, \\
  \mathsf{Y}_i &:= \dd y_i = a_i\,\dd s+\dd\!\left(\frac{H_i}{R}\right).
\end{aligned}
\end{equation}
In this frame, the flat connection acts on a section $(Z_X,Z_Y)$ by $\dd_\nabla(Z_X,Z_Y)=(\dd Z_X-Z_Y\,\dd\theta,\dd Z_Y)$, and the components of $P$ are $(a+2\theta b+\theta^2c,b+\theta c,c)$, given by \eqref{unr:abc} with $\mathsf{X}_i,\mathsf{Y}_i$ in place of $\dd x_i,\dd y_i$. The shear preserves $K$.

Fix a large constant $K_0>0$. On $Y_R$, parametrize each nodal neck by $(\ell,\theta,\phi)$ for $K_0\le\ell\le R-K_0$ (with $\phi_y:=\theta-\phi$ the opposite meridian angle) and smoothly trivialize the remaining compact truncated component pieces $v$ over the base disk compatibly with the collar coordinates at $\ell=K_0$ and $\ell=R-K_0$. Let $G_{v,i}^0$ denote the restriction of the regular remainder $G_{v,i}$ to $t=0$ via this trivialization. On each truncated component $v$, define a piecewise-smooth model one-form $\widehat{\eta}=(\widehat{\mathsf{X}}_i,\widehat{\mathsf{Y}}_i)$ and section $Z=(Z_{X,i},Z_{Y,i})$ by
\[
  (\widehat{\mathsf{X}}_i,\widehat{\mathsf{Y}}_i):=(\dd G_{v,i}^0,0), \qquad (Z_{X,i},Z_{Y,i}):=\left(G_{v,i}-G_{v,i}^0,\frac{H_{v,i}}{R}\right).
\]
On each neck $K_0\le\ell\le R-K_0$, let $z(\ell)$ vanish on $[K_0,K_0+1]$, equal $1$ on $[R-K_0-1,R-K_0]$, and vary affinely on $[K_0+1,R-K_0-1]$; define $G_i^0$ on the neck to equal $G_i(0,0)$ on the middle interval and to interpolate smoothly in $\ell$ to $G_i(x,0)$ and $G_i(0,y)$ across the two unit collars, and set
\begin{align*}
  (\widehat{\mathsf{X}}_i,\widehat{\mathsf{Y}}_i) &:= \bigl(a_i(\dd\phi-z\,\dd\theta)+\dd G_i^0,\; a_i\,\dd z\bigr), \\
  (Z_{X,i},Z_{Y,i}) &:= \left(G_i-G_i^0,\; \frac{H_i}{R}+a_i(s-z)\right).
\end{align*}
Using $G_{v,i}=G_i+a_i\phi$, $H_{v,i}=H_i+a_i\ell$ at the $x$-end and $G_{w,i}=G_i-a_i\phi_y$, $H_{w,i}=H_i-a_i(R-\ell)$ at the $y$-end, these definitions have matching tangential traces across the collar cuts and satisfy $\eta_M-\widehat{\eta}=\dd_\nabla Z$ piecewise on $Y_R$.

Let $\widehat{F}$ be formed from $\widehat{\eta}$ by the same quadratic rule \eqref{unr:abc} or \eqref{unr:D} as $F$. Replacing each wedge product $u_i\wedge u_j$ by $\frac12(Z_i(u_j+\widehat{u}_j)-Z_j(u_i+\widehat{u}_i))$ produces a piecewise-smooth one-form $\gamma$ on $Y_R$ with $F-\widehat{F}=\dd_\nabla\gamma$. Setting $\widehat{\beta}:=\beta-\gamma$, we have $\dd_\nabla\widehat{\beta}=\widehat{F}$ on $Y_R$, and Stokes's theorem on the closed three-manifold $Y_R$ gives
\[
  \int_{Y_R}\pair{\beta}{F}_F = \int_{Y_R}\pair{\widehat{\beta}}{\widehat{F}}_F + \int_{Y_R}\pair{\gamma}{F+\widehat{F}}_F.
\]
Every monomial in $\pair{\gamma}{F+\widehat{F}}_F$ contains two $X$-entries (each $O(1)$) and two $Y$-entries (each $O(R^{-1})$, since $s-z=O(R^{-1})$ and $\dd z=O(R^{-1})$). Because $Y_R$ has coordinate volume $O(R)$, the second integral is $O(R^{-1})\to 0$ as $R\to\infty$. It remains to evaluate $\int_{Y_R}\pair{\widehat{\beta}}{\widehat{F}}_F$ for $F=P$ and $F=D_0$.

\begin{lem}\label{unr:b1}
On every boundary slice $Y_R$, one has $\int_{Y_R}K(\widehat{\beta},\widehat{P})=0$.
\end{lem}

\begin{proof}
On the middle interval $[K_0+1,R-K_0-1]$ of each neck, $(\widehat{\mathsf{X}}_i,\widehat{\mathsf{Y}}_i)=a_i(\dd\phi-z\,\dd\theta,\dd z)$ are proportional for all $i$, so $\widehat{P}=0$ there. On the truncated components together with the unit collars, $\widehat{\mathsf{Y}}_i=0$ and $\widehat{\mathsf{X}}_i$ is vertical and $\theta$-independent; hence for each pair $i<j$, only the first entry $\widehat{A}$ of $\widehat{P}$ is nonzero, while the second and third entries of $\widehat{\beta}$ satisfy
\[
  \dd\widehat{\beta}_C=0, \qquad \dd\widehat{\beta}_B=\dd\theta\wedge\widehat{\beta}_C.
\]
Integrating the second relation over a fixed-$\ell$ torus in a neck shows that the $\phi$-meridian period of the closed one-form $\widehat{\beta}_C$ vanishes. Using $\phi_y=\theta-\phi$, it follows that the base-circle ($\theta$) period of $\widehat{\beta}_C$ agrees across every neck, hence takes a single constant value across the entire connected fiber. Integrating $\widehat{\beta}_C\wedge\widehat{A}$ first in $\theta$ and then over the fiber gives that constant times the fiber integral of $\widehat{A}$, which vanishes because $\widehat{P}$ and $P$ are cohomologous on fibers and $\int_X P=0$.
\end{proof}

For $F=D_0$, the flat system $\Sym^2_0\TT$ is trivial on the cusp disk; fix an element $J$ of a parallel orthonormal basis (a real trace-free symmetric $r\times r$ matrix with $\|J\|=1$). Then $\widehat{F}_J$ vanishes on all truncated components and unit collars, while on the middle interval $0\le z\le 1$ of a neck $e$ joining component $v$ to component $w$ (allowing $v=w$ for a self-node),
\[
  \widehat{F}_J=\sigma_e(\dd\phi-z\,\dd\theta)\wedge\dd z, \qquad \sigma_e:=a_e^t J a_e,
\]
where $a_e=(a_1,\dots,a_r)^t\in\bR^r$ is the slope vector in \eqref{unr:local} at node $e$.

\begin{lem}\label{unr:b2}
Let $b_v$ denote $k^{-1}$ times the horizontal ($\theta$) period of the closed restriction of $\widehat{\beta}_J$ on component $v$ of the cusp fiber. Then $b_v-b_w$ is independent of $R$, and
\[
  \int_{Y_R}\widehat{\beta}_J\wedge\widehat{F}_J = -k^2\sum_{e=(v,w)}\left((b_v-b_w)^2+\frac{\sigma_e^2}{12}\right).
\]
\end{lem}

\begin{proof}
On each truncated component $v$ (with its unit collars), $\widehat{\beta}_J$ is closed; denote by $c_{ve}$ (respectively $c_{we}$) $k^{-1}$ times its meridian period in the positive $\phi$ (respectively $\phi_y$) direction at the $v$-end (respectively $w$-end) of neck $e$. By Stokes's theorem on component $v$, $\sum_{e\ni v}c_{ve}=0$. Averaging $\dd\widehat{\beta}_J=\widehat{F}_J$ over the $(\theta,\phi)$-torus on the middle interval $0\le z\le 1$ of neck $e$ shows that the torus averages of the $\dd\phi$- and $\dd\theta$-coefficients of $\widehat{\beta}_J$ equal $c_{ve}-\sigma_e z$ and $b_v+\frac12\sigma_e z^2$, respectively. Matching periods at $z=1$ via $\phi_y=\theta-\phi$ gives
\[
  c_{ve}+c_{we}=\sigma_e, \qquad b_w=b_v+c_{ve}-\frac{\sigma_e}{2}.
\]
Summing over $e\ni v$ recovers the discrete graph-Laplacian system $\sum_{e=(v,w)}(b_v-b_w)=\frac12\sum_{e\ni v}\sigma_e$ (counting loops twice, by $\sum_{e\ni v}c_{ve}=0$), which uniquely determines all differences $b_v-b_w$ in terms of the cusp dual graph and slopes $\sigma_e$, independently of $R$.

Because the complex orientation is $\dd\theta\wedge\dd R\wedge\dd\phi\wedge\dd\ell$, the outward boundary orientation on $Y_R$ is $-\dd\theta\wedge\dd\phi\wedge\dd z$. Integrating $\widehat{\beta}_J\wedge\widehat{F}_J$ over $0\le z\le 1$ and $(\theta,\phi)\in(\bR/k\bZ)^2$ yields
\begin{align*}
  \int_{Y_R}\widehat{\beta}_J\wedge\widehat{F}_J &= -k^2\sum_{e=(v,w)}\sigma_e\left(b_v+\frac{c_{ve}}{2}-\frac{\sigma_e}{6}\right) \\
  &= -k^2\sum_{e=(v,w)}\sigma_e\left(\frac{b_v+b_w}{2}+\frac{\sigma_e}{12}\right).
\end{align*}
Since $\sum_{e\ni v}b_v c_{ve}=0$ rearranges via $c_{ve}=b_w-b_v+\frac12\sigma_e$ and $c_{ve}+c_{we}=\sigma_e$ to $\sum_{e=(v,w)}\frac12\sigma_e(b_v+b_w)=\sum_{e=(v,w)}(b_v-b_w)^2$, the lemma follows.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:unr-intersections}]
For $F=P$, combining \eqref{unr:ptP}, Lemma~\ref{lem:edge-integrals}, Lemma~\ref{unr:cmp}, \eqref{unr:end}, and Lemma~\ref{unr:b1} yields \eqref{unr:eq1} (where convergence of $\int_{\So}V^2$ follows from $V^2\ge 0$). For $F=D_0$, combining \eqref{unr:ptD}, Lemma~\ref{lem:edge-integrals}, Lemma~\ref{unr:cmp}, \eqref{unr:end}, and Lemma~\ref{unr:b2} over an orthonormal basis $\{J\}$ at each cusp yields \eqref{unr:eq2} (after dropping the nonnegative term $\cE(D_0)$) with
\begin{equation}\label{unr:cuspB}
  \mathcal{B}:=\sum_{\text{cusps}}k^2\sum_J\sum_{e=(v,w)}\left((b_v-b_w)^2+\frac{\sigma_e^2}{12}\right)\ge 0.
\end{equation}
Finally, to check $\mathcal{B}>0$ when $\Sigma\ne\varnothing$ and $r>1$, observe that $\widehat{\eta}$ is cohomologous to $\eta_M$ on fibers, so the unprojected matrix form $\widehat{D}$ has fiber integral $I_r$ by Lemma~\ref{lem:edge-integrals}. Only the middle intervals of the necks contribute to $\int_X\widehat{D}$, giving $k\sum_e a_e a_e^t=I_r$. Thus $a_e\ne 0$ for at least one node $e$, whence $\sum_J\sigma_e^2=(1-1/r)\|a_e\|^4>0$ for $r>1$.
\end{proof}

\subsection{Proof of Theorem~\ref{unr:main}}\label{unr:rank}

\begin{proof}[Proof of Theorem~\ref{unr:main}]
Eliminating $\int_{\So}V^2$ between \eqref{unr:eq1} and \eqref{unr:eq2} and substituting $z_e=2\|Y_e\|^2$ gives
\begin{equation}\label{unr:bound}
  3r\sum_e\left(\tr X_e^2-\frac{q_e^2}{r}\right)+3r\mathcal{B}\le (r+2)\sum_e\|Y_e\|^2.
\end{equation}
Fix an interior edge $e$, suppress the subscript $e$, and replace $Q$ by $I_r-Q$ if necessary so that $0<q\le r/2$ (which leaves both sides of \eqref{unr:bound} invariant). Set
\[
  v:=\tr(Q-Q^2), \qquad z:=\tr(Q^2-Q\overline{Q})=2\|Y\|^2.
\]
By \eqref{unr:takagi} and Lemma~\ref{unr:cross}, the cross block $W_1 W_2^t$ has rank one, so $\rk Q+\rk(I_r-Q)\le r+1$; thus the Hermitian contraction $Q$ has at most one eigenvalue strictly between $0$ and $1$. Moreover, since $W_1 W_2^t$ has rank one and operator norm at most one,
\[
  0 < v+z = \tr\bigl(Q(I_r-\overline{Q})\bigr) = \|W_1 W_2^t\|^2 \le 1, \qquad \tr X^2 = q-v-\frac{z}{2}.
\]
In \eqref{unr:bound} the edge contribution to the left-hand side minus the right-hand side is
\begin{equation}\label{unr:gap}
  \Delta_e := 3q(r-q)-3rv-(2r+1)z.
\end{equation}
We verify that $\Delta_e\ge 0$ for $r=4$ and $\Delta_e>0$ for $r\ge 5$:
\begin{itemize}
\item If $0<q\le 1$, then $Q$ has a single nonzero eigenvalue $q$, so $v=q-q^2$ and $z\le\tr(Q^2)=q^2$, giving $\Delta_e\ge (r-4)q^2$.
\item If $1\le q\le 2$, then the eigenvalues of $Q$ are $1$ and $q-1$, so $v=(q-1)(2-q)$ and $z\le 1-v$, giving $\Delta_e\ge 3q(r-q)-2r-1-(r-1)(q-1)(2-q)$; at $q=1$ this equals $r-4$, and its derivative in $q$ is $3+(2r-8)q>0$ for $r\ge 4$.
\item If $2\le q\le r/2$ (so $r\ge 4$), then $v\le 1/4$ and $z\le 1-v$, giving $\Delta_e\ge 6r-12-2r-1-(r-1)/4=(15r-51)/4>0$.
\end{itemize}

Let us deduce assertions (1)--(3). If every fiber over $\Bo$ is smooth, then \eqref{unr:eq1} gives $\int_{\So}V^2=0$, so $V^2=0$ pointwise by semipositivity. If $r\ge 2$, then $\zeta_1\wedge\zeta_2=0$ everywhere, so away from the vertical zeros of $\zeta_2$ we may write $\zeta_1=b\zeta_2$, where $b$ is holomorphic as the quotient of the vertical derivatives of the holomorphic functions $u_1,u_2$; differentiating via $\overline{\partial}\zeta_i=(\tau-\overline{\tau})^{-1}\overline{\zeta_i}\wedge\dd\tau$ forces $b=\overline{b}$ wherever $\dd\tau\ne 0$, so $b$ is constant along the fiber, contradicting the linear independence of $\zeta_1,\zeta_2$. Thus $r\le 1$, proving (3).

If $\Sigma=\varnothing$ and an interior singular fiber exists, then $\Delta_e>0$ in \eqref{unr:bound} rules out $r\ge 5$, proving (1). If $\Sigma\ne\varnothing$, then $\mathcal{B}>0$ for $r>1$ by Proposition~\ref{prop:unr-intersections}, while $\Delta_e\ge 0$ for $r\ge 4$; hence \eqref{unr:bound} rules out $r\ge 4$, proving (2).

Finally, for a Shimura curve lift as in Section~\ref{sec:setup}, Lemma~\ref{lem:xiao} gives $g\le 5r+2$, with strict inequality $g\le 5r+1$ whenever $\delta>0$. If $\Sigma=\varnothing$, either $\delta=0$ (so $r\le 1$ and $g\le 7$) or $\delta>0$ (so $r\le 4$ and $g\le 21$). If $\Sigma\ne\varnothing$, nontrivial unipotent cusp monodromy forces $\delta>0$, so $r\le 3$ and $g\le 16$.
\end{proof}

\section{Separating transfer and pointed period expansions}\label{sec:transfer}

Fix an interior point of $B\setminus\Sigma$, and let $H$ be the orthogonal direct sum of the spaces of holomorphic differentials on the positive-genus components of the central fiber. Unless stated otherwise, we work on the stable model, whose dual graph is a tree. We call a component of positive genus \emph{positive}, and refer to the marked point of a node on a normalized component as a \emph{flag}. Throughout our local Taylor expansions, \emph{powers} are indexed starting at $0$ whereas differential and primitive \emph{indices} start at $1$: thus a regular differential term of index $j\ge 1$ is the coefficient of $z^{j-1}\,\dd z$ (power $j-1$), and a primitive principal part of index $j\ge 1$ is the coefficient of $z^{-j}$.

\subsection{The compact-type tree and separating cuts}\label{subsec:tree-cuts}

At an interior fiber with lifted period graph $Z(s)=s^e A$ ($e\in\{1,2\}$), no partition of the positive vertices into two nonempty subsets can yield a vanishing cross block of $A$; otherwise \eqref{eq:disknew} would preserve an integral principally polarized product decomposition across the disk, contradicting the indecomposability of a smooth curve's Jacobian. In independent versal node-smoothing parameters, every cross-period entry between two positive components vanishes along each node divisor on the path joining them, and is therefore divisible by the product of those smoothing parameters. Consequently, every edge of the stable tree lies on a path between two positive vertices whose smoothing orders in $s$ sum to at most $e$.

\begin{lem}\label{lem:tree-structure}
Let $X_0$ be an interior compact-type stable fiber with period graph $Z(s)=s^e A$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $e=1$, every component of $X_0$ is positive and every node has smoothing order one.
\item If $e=2$, the sign involution fixes every vertex and flag of the dual tree. Every component of genus $b\ge 2$ is hyperelliptic with Weierstrass flags; on each elliptic component the involution acts by negation with respect to any flag; and on each rational component it acts as the identity. No two rational components meet, every edge incident to a rational component has smoothing order one, and every direct edge between positive components has smoothing order two.
\item Across any single separating edge (or any path through a rational component), the off-diagonal period block across the corresponding cut has rank one in its leading nonzero order $s^e$, and hence has rank one identically on the punctured disk.
\end{enumerate}
\end{lem}

\begin{proof}
Assertion (i) is immediate from the path-order bound $e=1$. When $e=2$, the sign involution acts as $-I$ on $H_1(X_0,\bZ)$ and therefore fixes every positive vertex; because every leaf of a stable compact-type tree is positive, the involution fixes the entire tree and all flags. On each positive component the quotient by the involution has no nonzero holomorphic differentials and is therefore $\bP^1$, giving hyperelliptic components with Weierstrass flags for $b\ge 2$ and elliptic negation for $b=1$, while stability forces the identity on rational components (which have at least three fixed flags). At a direct node between two positive components, both branch tangent characters are $-1$, so the smoothing line has character $+1$ and even order $\ge 2$, hence exactly $2$ by the path bound. No two rational vertices can be adjacent because any path across such an edge between positive vertices would traverse at least three nodes, exceeding $e=2$; similarly, the two edges on a path through a rational vertex must each have order $1$, proving (ii).

To verify (iii) and record the all-order one-cut transfer formula, detach the two sides of a separating cut $\zeta\eta=t(s)$ while allowing all other nodes, markings, and component moduli on the two capped families to vary with $s$. On each capped side, consider the holomorphically varying differentials normalized to have prescribed central holomorphic projection, and write $v_i(s),w_j(s)$ for the column vectors of Taylor coefficients of $\zeta^i\,\dd\zeta$ and $\eta^j\,\dd\eta$ at the two flags. Up to a common nonzero bilinear-relation constant, the cross-period block across the cut is
\begin{equation}\label{eq:onecut}
  \sum_{i\ge 0}\frac{t^{i+1}}{i+1}v_i(s)w_i(s)^t + \sum_{i,j\ge 0}O(t^{i+j+3})v_i(s)w_j(s)^t.
\end{equation}
More precisely, if $J_L,J_R$ denote the Taylor expansion maps on the two capped sides, $G_L,G_R$ map primitive principal parts at the flag to regular differential Taylor coefficients of the corresponding normalized differentials of the second kind on the capped sides, and $K_t:=\diag(t^j/j)_{j\ge 1}$, then the cross block (with right-hand inputs indexing rows) is proportional to
\[
  J_R^t(I-K_t G_L K_t G_R)^{-1}K_t J_L
\]
(cf.\ \cite{Yamada}, \cite[Proposition~6.5 and Corollary~6.6]{Hain} for the first-order term, and \cite[\S3, (3.3) and (3.9)]{HN}). Indeed, a regular primitive term $\zeta^{i+1}/(i+1)$ transfers across $\zeta\eta=t$ to the polar part $t^{i+1}\eta^{-i-1}/(i+1)$, whose normalized second-kind differential pairs via Riemann's bilinear relations against opposite forms by the residue pairing, while terms traversing the neck three or more times incur external factors $t^{i+1},t^{j+1}$ and at least one internal factor $K_t$ (see Lemma~\ref{lem:feedback} below for the inductive verification). At a direct edge ($t\sim c s^e$), the leading $s^e$-term is proportional to $v_0(0)w_0(0)^t$; across a rational component with finite flag coordinates $x_\alpha$, two order-one transfers through the unique double-pole differential $\dd x/(x-x_\alpha)^2$ yield a nonzero multiple of $(x_\alpha-x_\beta)^{-2}$ times the outer product of evaluations, summing to rank one across any single cut attached to the sphere. Since $Z(s)=s^e A$, rank one at order $s^e$ implies rank one on the entire punctured disk.
\end{proof}

Notice that in the rank-one operator $J_R^t(I-K_t G_L K_t G_R)^{-1}K_t J_L$, replacing a meromorphic combination of inputs on one side by its quotient by a power of $s$ leaves the internal operators unchanged and preserves the rank-one constraint whenever the resulting Taylor data at the cut remain holomorphic at $s=0$. In any basis adapted to the nonvanishing zeroth evaluation columns, writing the rank-one cross matrix as $\bigl(\begin{smallmatrix}a_0 & b_0\\ c_0 & E_0\end{smallmatrix}\bigr)$ with corner $a_0$ of order $e$ forces the Schur relation $E_0=c_0 b_0/a_0$.

\subsection{Sign-equivariant coordinate presentations}\label{sec:local}

Assume henceforth that $e=2$, and fix a component $Y$ of genus $b\ge 2$. Choose an affine hyperelliptic model $y^2=f(x)$ with $\infty$ unbranched, so that $H^0(Y,K_Y)=\{\omega_P=P(x)\,\dd x/y : P\in S_{b-1}\}$. At a finite branch point $x=\beta$, choose the local odd coordinate $z$ with $x-\beta=z^2$, in which every $\omega_P$ expands in even powers of $z$ up to a common invertible even factor; at an ordinary pair over $x=\beta$, use $z=x-\beta$ on each sheet. All finitely many sites under consideration may be placed at finite values of $x$.

To describe deformations to arbitrary finite order, keep the exterior of small disks around the chosen sites on $Y$ fixed and glue each disk via an interior coordinate
\[
  w=F(z)=z+c(s)+\sum_{\nu\ge 2}f_\nu(s)z^{1-\nu}, \qquad c(0)=f_\nu(0)=0.
\]
At an attachment flag, $w=0$ marks the node and $w\eta=t(s)$ is the plumbing equation to the adjacent capped component; at non-flag disks we set $c(s)\equiv 0$. Sign equivariance requires that at a Weierstrass site $c(s)$ is odd in $s$ and $[s^j]f_\nu=0$ unless $\nu\equiv j\pmod 2$, while at an ordinary conjugate pair the $s^j$-coefficients on the two sheets differ by $(-1)^j$.

\begin{lem}\label{lem:match}
Fix the central coordinates and the sign involution on the marked components of $X_0$. Every sign-equivariant analytic germ of stable curves over $(\bC,0)$ admits a coordinate presentation of the above form to any prescribed finite order $N$. Moreover, once a presentation is matched through order $j-1$, the order-$j$ polar coefficients $[s^j]f_\nu$ on $Y$ (including at flags) may be chosen to be any sign-compatible collection representing the required \emph{unpointed} order-$j$ tangent discrepancy in $H^1(Y,T_Y)$, while retaining the order-$j$ smoothing parameters and other-component data and adjusting only the order-$j$ flag translations $[s^j]c$ on $Y$. Every finite-order equivariant presentation extends to a convergent sign-equivariant analytic presentation of the given germ.
\end{lem}

\begin{proof}
Work in a smooth local \'etale chart of the stack of stable curves with fixed central fiber $X_0$ \cite[Theorem~5.4.14]{Alp}. Writing $Y_v$ for the normalized components of $X_0$ and $D_v\subset Y_v$ for their reduced flag divisors, the local-to-global Ext spectral sequence gives the unobstructed short exact sequence \cite[Propositions~5.3.24 and~5.3.27]{Alp}
\[
\begin{aligned}
  0 \longrightarrow \bigoplus_v H^1\bigl(Y_v,T_{Y_v}(-D_v)\bigr) &\longrightarrow \Ext^1(\Omega^1_{X_0},\cO_{X_0}) \\
  &\longrightarrow \bigoplus_{e=(p,q)} T_p Y_{v(p)}\tens T_q Y_{v(q)} \longrightarrow 0,
\end{aligned}
\]
where the quotient summands correspond to the independent plumbing parameters $t_e$ in $w\eta=t_e$. On each component $Y_v$ of genus at least two, gluing the interior disks to the fixed exterior via $F$ induces at first order the \v{C}ech class of the polar Laurent vector fields; by Serre duality, principal parts supported on finitely many disks span $H^1(Y_v,T_{Y_v})$, while varying the flag translations $c$ spans the coboundary image of $\bigoplus_{p\in D_v}T_p Y_v\to H^1(Y_v,T_{Y_v}(-D_v))$. Varying the modulus and the marked points modulo translation on elliptic components and moving flag coordinates on rational components gives a surjective differential onto the versal deformation space, and new disks or polar modes may be adjoined at higher orders by setting their lower-order coefficients to zero.

Over the square-zero extension from $\bC[s]/(s^j)$ to $\bC[s]/(s^{j+1})$, modifying presentation parameters at order $s^j$ acts linearly via the central differential. After choosing any provisional order-$j$ lift, replacing its order-$j$ polar fields on $Y$ by another representative of the same class in $H^1(Y,T_Y)$ changes the pointed class in $H^1(Y,T_Y(-D_Y))$ by an element in the image of $\bigoplus_{p\in D_Y}T_p Y$, which is absorbed by adjusting the order-$j$ translations $[s^j]c$ without altering the smoothing parameters or other components at order $j$. Averaging over the involution preserves $(-1)^j$-equivariance at each step.

Finally, choose a finite sign-invariant space of disk parameters and polar modes large enough to surject onto the central tangent space and containing all modes used through order $N$. Gluing along fixed annuli defines a sign-equivariant holomorphic map $\Phi$ to the versal marked deformation germ. Letting $\pi$ be an equivariant linear projection onto $\ker(\dd\Phi_0)$, the inverse function theorem makes $(\Phi,\pi)$ a local biholomorphism; for the given analytic arc $\gamma(s)$ and its degree-$N$ polynomial lift $P(s)$, the preimage $(\Phi,\pi)^{-1}(\gamma(s),\pi P(s))$ furnishes a convergent equivariant presentation agreeing with $P(s)$ modulo $s^{N+1}$.
\end{proof}

Let us record explicitly how a change of order-$j$ polar representatives within the same unpointed class transports across a flag. If the order-$j$ polar parts on $Y$ change by $g_p$ with zero class in $H^1(Y,T_Y)$, choose a global meromorphic vector field $V$ on $Y$ having principal parts $-g_p$ and regular elsewhere, and flow the exterior by $E_s=\exp(s^j V)$. On each disk $p$, Laurent splitting yields $F'_p(E_s(z))=H_p(F_p(z))$ with $H_p(w)=w+O(s^j)$ holomorphic; absorbing the constant term of $H_p$ at each flag into the flag translation ensures $H_p(0)=0$, so $H_p(w)=wU(w,s)$ with $U=1+O(s^j)$. In the plumbing equation $w\eta=t$, substituting $w'=wU(w,s)$ yields
\[
  t'=t\,U(0,s), \qquad \eta'=\eta\,\frac{U(0,s)}{U(w,s)}=\eta+\sum_{l\ge 1}t^l\eta^{1-l}[w^l]\frac{U(0,s)}{U(w,s)}.
\]
Thus, when $\ord_s t=q$, the smoothing parameter $t$ and opposite translation are unaffected below order $j+q$, and the opposite polar coefficients are unaffected below order $j+2q$.

Recall also that on $Y$, the $+1$-eigenspace $H^1(Y,T_Y)^+$ injects under the infinitesimal period map (by duality with $S_{b-1}\times S_{b-1}\to S_{2b-2}$), whereas the $-1$-eigenspace $H^1(Y,T_Y)^-$ is canonically dual to $S_{b-3}$ via residue pairing against $P(x)(\dd x)^2/y$. At a Weierstrass site, odd polar weights $\nu=3,5,\dots,2a+1$ pair triangularly against jets of length $a$ in $S_{b-3}$. When $\ell_Y=0$, we thus take all first-order unpointed polar fields on $Y$ to be zero, retaining the flag translations and rematching the higher orders.

\subsection{Grunsky matrices and iterated node transfers}\label{subsec:grunsky-transfer}

At a single coordinate disk with gluing map $w=F(z)$, define the symmetric Grunsky matrix $B=(B_{ij})_{i,j\ge 1}$ and the Laurent power matrix $L=(L_{ji})_{j,i\ge 1}$ by
\begin{equation}\label{eq:FL}
  -\log\frac{F(z)-F(z')}{z-z'}=\sum_{i,j\ge 1}B_{ij}z^{-i}(z')^{-j}, \qquad L_{ji}:=\frac{1}{j}[z^{-i}]F(z)^{-j}
\end{equation}
(see \cite[Chapter~3]{Pom}). Notice that translations $c(s)$ drop out of $B$. Introducing the modified Faber polynomials $P_i(v)$ via $\log((F(z)-v)/z)=-\sum_{i\ge 1}P_i(v)z^{-i}/i$, substituting $v=F(z')$ yields $P_i(F(z'))/i=(z')^i/i+\sum_{j\ge 1}B_{ij}(z')^{-j}$, while $[v^j](P_i(v)/i)=L_{ji}$ for $j\ge 1$. Consequently, an exterior differential with regular Taylor vector $h$ acquires interior regularity precisely after adding primitive principal parts $Bh$, and the resulting interior regular primitive has positive Taylor coefficients $Lh$ in $w$.

On any capped side of a node, a differential of the second kind with prescribed primitive principal parts is uniquely normalized by requiring its central holomorphic projection to vanish (using the fixed antiholomorphic complementary Lagrangian $H^{0,1}$). Denote by $G$ the linear operator mapping those primitive principal parts to the regular differential Taylor coefficients of the normalized differential; by Riemann's bilinear relations and isotropy of $H^{0,1}$, one has $G=G^t$. Moreover, pairing such a normalized correction against a central holomorphic differential $v$ agrees with its residue pairing against the varying normalized holomorphic differential having central projection $v$, since their difference also lies in $H^{0,1}$.

At an attachment disk on $Y$ plumbed via $w\eta=t(s)$ to a capped opposite side with normalization operator $G_C(s)$, set $D_t:=\diag(t^j)_{j\ge 1}$. Because $w^j=t^j\eta^{-j}$ transmits interior primitive powers to opposite polar parts, and an opposite regular differential coefficient $u_j$ returns the primitive $u_j t^j/(j w^j)$ whose negative $z$-powers are given by $L^t$, the effective disk operator on $Y$ is
\begin{equation}\label{eq:effective}
  B^{\mathrm{eff}} := B + L^t D_t G_C(s) D_t L
\end{equation}
(reducing simply to $B$ at non-flag disks).

\begin{lem}\label{lem:feedback}
Let $\mathcal{B}$ be the direct sum of the effective disk matrices $B^{\mathrm{eff}}$ over all chosen sites of $Y$, let $J$ be the Taylor expansion map of central holomorphic differentials on $Y$, and let $G_Y$ be the fixed normalization operator across all sites of $Y$. Then for central inputs on $Y$, the principal-part vector $p$ and the $Y$-block $Z_Y(s)$ of the centered period graph satisfy
\begin{equation}\label{eq:returns}
  p=\mathcal{B}(J+G_Y p), \qquad Z_Y(s)=J^t p=J^t(\mathcal{B}+\mathcal{B}G_Y\mathcal{B}+\mathcal{B}G_Y\mathcal{B}G_Y\mathcal{B}+\cdots)J,
\end{equation}
up to a fixed nonzero bilinear-relation scalar absorbed uniformly into the period convention. Furthermore, the cross-period pairing with normalized forms on an attached capped side is given by pairing $D_t L(J+G_Y p)$ with their regular differential Taylor coefficients at $\eta=0$.
\end{lem}

\begin{proof}
Working modulo any fixed power $s^{N+1}$, every matrix $B$ vanishes at $s=0$ and every node transfer $D_t$ has positive $s$-order, so the recursion involves only finitely many Taylor modes and terminates in finitely many steps. On each neck $w\eta=t$, a relative differential with zero vanishing-circle period expands in $\dd w/w=-\dd\eta/\eta$ without constant term, realizing the two power transmissions in \eqref{eq:effective}, while \eqref{eq:FL} matches interior regular primitives to exterior Laurent expansions on every disk. Adding the normalized second-kind exterior differential with primitive poles $p$ updates the regular exterior Taylor vector from $J$ to $J+G_Y p$, giving $p=\mathcal{B}(J+G_Y p)$ by uniqueness of differentials with zero central holomorphic projection on exterior homology cycles. Applying Riemann's bilinear relation between the resulting second-kind correction (which lies in $H^{0,1}$) and central holomorphic test differentials pairs primitive poles of index $j$ directly with regular differential coefficients of $z^{j-1}\,\dd z$, yielding \eqref{eq:returns} and the cross-period formula.
\end{proof}

\subsection{Weight bounds, the operator \texorpdfstring{$\Delta$}{Delta}, and first displacement}\label{sec:orders}

At a direct positive-to-positive edge we have $t=\tau s^2+O(s^4)$ ($\tau\ne 0$), so the node term $L^t D_t G_C(s) D_t L$ in \eqref{eq:effective} starts at order $s^4$. At an edge to a rational component, choose an affine coordinate $\eta$ on $\bP^1$ placing the flag at $\eta=0$ and all other flags at finite nonzero points; at $s=0$ a principal part on $\bP^1$ needs no regular correction, and any correction must cross another node and return, so $G_C(s)=O(s^2)$ and $L^t D_t G_C(s) D_t L$ again starts at order $s^4$ (using only indices $(1,1)$ at $s^4$).

Define the \emph{weight} of a matrix entry $(i,j)$ to be $i+j$. In \eqref{eq:FL}, $f_\nu$ has weight $\nu$ and $c$ has weight $1$: if every parameter through a given stage enters at $s$-order at least its weight, then $[s^N]B$ is supported in weight $i+j\le N$, while $L_{ji}=0$ for $i<j$ and $\ord_s L_{ji}\ge i-j$ for $i\ge j$. Consequently, in \eqref{eq:effective} the node addition at order $s^N$ has weight at most $N-2$, and any multi-visit term in \eqref{eq:returns} loses at least $2$ in total exterior weight.

For any symmetric bilinear form $D$ on $S_{b-1}$ and $P,R\in S_{b-3}$, define the second-difference operator
\[
  \Delta D(P,R) := D(x^2 P,R)-2D(xP,xR)+D(P,x^2 R).
\]
Because $\Delta$ inserts $(x_1-x_2)^2$, a symmetric form $D$ satisfies $\Delta D=0$ if and only if $D$ is \emph{Hankel}, i.e.\ $D(P,R)=\lambda(PR)$ for a linear functional $\lambda\in S_{2b-2}^\vee$. Notice that $\Delta$ may be computed after centering $x$ at any finite value $\beta$; at a Weierstrass point $x-\beta=z^2$, polynomials $P,R$ vanishing at $\beta$ to orders $l,l'$ test exterior indices summing to at least $2(l+l'+2)+2$.

The action of $\Delta$ on the second-order period variation along an anti-invariant deformation class $\ell\in H^1(Y,T_Y)^-\simeq S_{b-3}^\vee$ recovers the classical quadratic local Torelli Hessian along the hyperelliptic normal bundle (cf.\ \cite[\S3]{OS}, \cite{CPT}); we record its exact form together with its polarized extension to higher odd orders.

\begin{lem}\label{lem:quad-delta}
Let $M_Y$ denote the $Y$-block of the coefficient $A=[s^2]Z(s)$ at a sign branch or a sign-equivariant germ with the same node orders, and let $\ell=\ell_Y\in S_{b-3}^\vee$ be the first-order unpointed deformation class of $Y$. Then
\begin{equation}\label{eq:disp}
  \Delta M_Y(P,R)=c_0\,\ell(P)\ell(R) \qquad (P,R\in S_{b-3})
\end{equation}
for a nonzero universal constant $c_0\ne 0$. With the lower orders fixed, polarization gives the contribution $c_0(\ell_1\tens\ell_j+\ell_j\tens\ell_1)$ at order $j+1$ for a new odd class $\ell_j$ ($j>1$), and $c_0\ell_3\tens\ell_3$ at order six when $\ell_1=0$. More generally, in a presentation matched through order $j-1$, if $\ell_1=0$ and $\ell_3\in S_{b-3}^\vee$ is the order-$3$ unpointed class, then a new odd unpointed class $\ell_j$ ($j>3$) enters $\Delta([s^{j+3}]Z_Y)$ via $c_0(\ell_3\tens\ell_j+\ell_j\tens\ell_3)$, while any node-attachment or rematching term involving it enters $\Delta$ at order at least $j+4$ (or vanishes on $\Delta$ as an evaluation square at $j+3$).
\end{lem}

\begin{proof}
By interpolation, $H^1(Y,T_Y)^-$ is spanned by opposite Schiffer variations $f_2=\pm s a_u$ in coordinates $z=x-u$ at ordinary conjugate pairs over distinct finite points $u$, for which residue duality gives $\ell(P)=2\sum_u a_u P(u)/y(u)$ up to normalization. Replacing the first-order representative within its class alters $[s^2]Z_Y$ only by a linear first-order period derivative, which factors through canonical multiplication and is Hankel, hence killed by $\Delta$; node returns start at $s^4$. With $B_1=[s]B$, the primitive principal parts of $B_1 J(P)$ agree on the two sheets over $u$, so their normalized second-kind differential is the exact form $\dd\bigl(\sum_u a_u P(u)/(y(u)(x-u))\bigr)$, whose regular self-term at $u$ vanishes. For $u\ne v$, testing the two-visit term $J^t B_1 G_Y B_1 J$ with $\Delta$ multiplies $(u-v)^{-2}$ by $(u-v)^2$ to yield $-2a_u a_v P(u)R(v)/(y(u)y(v))$; for $u=v$, $[s^2]B$ has $(2,2)$-entry $a_u^2/2$ on each sheet, and applying $\Delta$ to the product of first derivatives of $P/y$ and $R/y$ at $u$ likewise yields $-2a_u^2 P(u)R(u)/y(u)^2$. Summing over $u,v$ proves \eqref{eq:disp}, and polarizing gives the bilinear pairing between odd orders, while even-order invariant gluings pair to zero with odd gluings by sheet parity. Finally, by the flag-transport bounds of Subsection~\ref{sec:local}, replacing an order-$j$ representative within its class alters direct smoothings at order $\ge j+2$ (and even an arbitrary order-$(j+1)$ direct-smoothing shift pairs with the $s^2$-smoothing at order $j+3$ only as an evaluation square, which $\Delta$ kills) and rational-neighbor terms at order $\ge j+4$.
\end{proof}

Recall that an effective divisor $A_0$ on $\bP^1$ \emph{supports} a linear functional in $S_j^\vee$ (or a bilinear form in each slot) if the functional annihilates all multiples in $S_j$ of a defining binary form of $A_0$. Let $A_0$ be a shortest divisor supporting $\ell_Y$, and set $a=a_Y:=\deg A_0$ (with $A_0=1$ and $a=0$ when $\ell_Y=0$). Since $\ell_Y$ induces a map $S_{\lfloor(b-1)/2\rfloor}\to S_{b-3-\lfloor(b-1)/2\rfloor}^\vee$ that has nontrivial kernel for dimension reasons when $2\lfloor(b-1)/2\rfloor>b-3$, we always have $2a\le b-1$.

For $v,w\in S_{b-2}$, consider the first-displacement skew form $\Omega(v,w):=M_Y(xv,w)-M_Y(v,xw)$. Because $\Omega(xv,w)-\Omega(v,xw)=\Delta M_Y(v,w)$ for $v,w\in S_{b-3}$ and an alternating form constant along anti-diagonals vanishes identically, \eqref{eq:disp} integrates to the divided-difference identity
\begin{equation}\label{eq:divdiff}
  \Omega(v,w)=\frac{c_0}{2}(\ell_X\tens\ell_Y)\!\left(\frac{v(X)w(Y)-w(X)v(Y)}{X-Y}\right).
\end{equation}
If $A_0^2\mid v$, then off the diagonal $(X-Y)^{-1}$ is regular and $\ell_X$ annihilates $v(X)/(X-Y)$ modulo $A_0(X)$, while along the diagonal at a root of $A_0$ of multiplicity $j$ the divided difference vanishes to total order at least $2j-1$ and hence modulo the two $j$th powers; thus $\Omega(v,\cdot)=0$. Consequently, $\rk\Omega\le 2a$. When $\ell_Y$ is realized on its minimal support $A_0$, residue duality against $P(x)(\dd x)^2/y$ shows that a site of multiplicity $j$ uses top first-order gluing weight $\epsilon j+1$ with nonzero leading coefficient, where $\epsilon=1$ at an ordinary pair and $\epsilon=2$ at a branch point; similarly, a Hankel functional of exact local length $D$ uses an invariant gluing of top weight $\epsilon(D-1)+2$.

\section{The dual graph at a ramification point}\label{sec:ell}

\subsection{Classification of ramified dual graphs}\label{subsec:possible-graphs}

Work on the stable model at an interior sign branch ($e=2$) for genus $g>14$. Call a positive vertex \emph{retained} if it is not a terminal elliptic leaf---equivalently, for a singular fiber, if its genus $b$ and valence $t$ satisfy $b+t-1\ge 2$. We group each retained vertex together with all terminal elliptic leaves directly attached to it; any terminal elliptic leaf attached to a rational component forms a group by itself, and a smooth fiber forms a single group.

\begin{prop}\label{p:shape}
Assume $g>14$. At any interior sign branch, the dual tree has at most three groups: either there is a single group, or two groups joined by a direct node, or three groups meeting a single trivalent rational component. Each group of total genus $h$ consists of a center $Y$ of genus $b\ge 1$ and $m$ directly attached elliptic leaves with $h=b+m\le 2b+1$. Moreover, whenever there is more than one group, the first-order unpointed deformation class $\ell_Y$ vanishes on every center $Y$ of genus $b\ge 2$.
\end{prop}

The proof of Proposition~\ref{p:shape} relies purely on the exact linearity $Z(s)=s^2 A$ across separating cuts and occupies Subsections~\ref{subsec:extra-inputs}--\ref{subsec:elliptic-returns}.

\subsection{Enlarged inputs across a separating cut}\label{subsec:extra-inputs}

Let $Y$ be a positive vertex of genus $b$ and total valence $t\ge 1$, and fix a flag $p$ on $Y$. For each of the $t-1$ other flags $q\ne p$ of $Y$, choose a nearest positive vertex in the direction of $q$, take a normalized holomorphic differential on it with nonvanishing evaluation at its outgoing flag, and divide that input by $s^2$. By Lemma~\ref{lem:tree-structure} and \eqref{eq:onecut}, this rescaled input has holomorphic Taylor data on the capped $Y$-side of $p$, and at $s=0$ its restriction to $Y$ is a meromorphic differential regular away from $q$ having a single double pole at $q$ with nonzero leading coefficient and zero residue. Combining these $t-1$ rescaled inputs with the $b$ holomorphic differentials on $Y$ spans the $(b+t-1)$-dimensional space
\[
  \mathcal{D}(Y,p):=\Bigl\{\omega\in H^0\Bigl(Y,K_Y+2\sum_{q\ne p}q\Bigr) : \res_q\omega=0\text{ for all }q\ne p\Bigr\}.
\]

Because the internal operators in \eqref{eq:onecut} act away from the other plumbing necks, meromorphic row and column operations on the punctured disk that keep the Taylor data at $p$ bounded preserve the rank-one condition across $p$. Writing $v_j(s)$ and $w_j(s)$ for the Taylor power-$j$ columns on the two sides of $p$, choose an odd local coordinate at $p$ with respect to the sign involution. Every differential in $\mathcal{D}(Y,p)$ is anti-invariant (its invariant part would descend to a regular differential on $\bP^1$, since all residues vanish); in an affine quotient coordinate $x$ with $\infty$ unbranched,
\[
  \mathcal{D}(Y,p)=S_{b+t-2}\,\frac{\dd x}{y\prod_{q\ne p}(x-x(q))},
\]
including when $b=1$. Consequently, all odd Taylor columns of $\mathcal{D}(Y,p)$ vanish at $s=0$, while its first $b+t-1$ even Taylor columns $v_0(0),v_2(0),\dots,v_{2(b+t-2)}(0)$ are linearly independent. Observe also the \emph{triple-pole test}: if $p\ne q$ are two ramification points of $Y\to\bP^1$, any meromorphic differential on $Y$ regular away from $q$ with a pole of exact order three at $q$ has nonvanishing power-one Taylor coefficient at $p$, since its invariant part is a nonzero multiple of $\dd x/(x-x(q))^2$ while its anti-invariant part has only even powers at $p$.

\subsection{Direct edges, rational neighbors, and leaf bounds}\label{subsec:direct-rational}

\begin{lem}\label{lem:retained-edges}
At an interior sign branch:
\begin{enumerate}[label=\textup{(\roman*)}]
\item At either endpoint of a direct edge between two retained vertices, every other flag leads directly to a terminal elliptic leaf.
\item Any rational vertex adjacent to a retained vertex is trivalent, and at that retained vertex every other flag leads directly to a terminal elliptic leaf.
\item On any center $Y$ of genus $b\ge 2$ adjacent either to another retained vertex or to a rational vertex, one has $\ell_Y=0$. Moreover, every positive component of genus $b$ has valence $t\le b+1$, so its group has genus $h\le 2b+1$.
\end{enumerate}
\end{lem}

\begin{proof}
(i) Let $e=(p,p')$ be a direct edge between retained vertices $Y$ and $Y'$ with smoothing parameter $T=\tau s^2+O(s^3)$ ($\tau\ne 0$). Using the enlarged spaces $\mathcal{D}(Y,p)$ and $\mathcal{D}(Y',p')$, project modulo the moving zeroth columns $v_0(s),w_0(s)$. The corner entry has order $2$, while $v_1(s),w_1(s)=O(s)$ force the off-corner row and column in \eqref{eq:onecut} to start at order $6$ (so their product divided by the corner starts at order $\ge 10$). At order $6$, the rank-one Schur equation therefore reads
\begin{equation}\label{eq:twojets}
  \frac{\tau^2}{2}\dot{v}_1\tens\dot{w}_1+\frac{\tau^3}{3}v_2(0)\tens w_2(0)=0 \pmod{v_0(0),w_0(0)},
\end{equation}
forcing $\dot{v}_1\equiv 2a\,v_2(0)$ and $\dot{w}_1\equiv 2a'\,w_2(0)$ with $aa'=-\tau/6\ne 0$, since $v_2(0),w_2(0)$ are nonzero modulo $v_0(0),w_0(0)$ on retained vertices. Notice that no bounded input on the $Y$-side can have $v_1(0)\ne 0$ after killing its evaluation $v_0(s)$: pairing against an opposite zero-evaluation input with $\dot{w}_1\ne 0$ would produce a nonzero $s^5$-term in the complementary block $E_0=c_0 b_0/a_0$, whereas $c_0 b_0/a_0$ has order at least $5+6-2=9$.

Suppose another flag $q\ne p$ of $Y$ led directly to a third retained vertex $Z$. Applying \eqref{eq:twojets} at $(q,q_Z)$, choose an input on $Z$ with evaluation identically zero at $q_Z$ and nonzero power-one derivative. Across $q$ (smoothing order $2$), its zero-power transfer vanishes and its power-one transfer starts at order $s\cdot(s^2)^2=s^5$ (while power two starts at $s^6$); dividing by $s^5$ produces a bounded input on $Y$ limiting at $s=0$ to a differential with a single pole of order $3$ at $q$, which has $v_1(0)\ne 0$ at $p$ by the triple-pole test---a contradiction. Similarly, if $q$ led to a rational vertex, taking two other flags on that sphere at finite coordinates $x_1\ne x_2$ (centered at $q$) and rescaling positive-neighbor inputs by $s^{-1}$ produces two differentials on $\bP^1$ with nonzero values at $q$ and distinct power-one-to-value ratios $2/x_1\ne 2/x_2$; forming a combination with identically zero value at $q$ and unit power-one coefficient transfers across $q$ (smoothing order $1$) at order $s^2$ to a triple pole at $q$ on $Y$, giving the same contradiction after division by $s^2$. This proves (i).

(ii) Suppose a positive vertex $Y$ meets a rational component of valence $v\ge 3$ at a flag $p$. Place $p$ at $0\in\bP^1$ and the other $v-1$ flags of the sphere at distinct finite nonzero $a_j$. Transferring positive-neighbor forms across those $v-1$ order-one nodes gives sphere Taylor columns $w_l(s)=s b_l+O(s^2)$ ($l=0,1,2$) at $p$, whose $j$th entries are nonzero multiples of $(l+1)a_j^{-l-2}$; hence $b_0,b_1$ are linearly independent, and $b_0,b_1,b_2$ are linearly independent whenever $v\ge 4$. Choosing bases adapted to $v_0(s)$ and $w_0(s)/s$, the cross-matrix corner still has order $2$. Any bounded input on the $Y$-side with $v_0(s)\equiv 0$ and $v_1(0)\ne 0$ pairs with $b_1\bmod b_0$ at order $s^2\cdot s=s^3$, whereas the off-corner product divided by the corner has order at least $3+3-2=4$; the triple-pole construction therefore rules out any second rational neighbor of $Y$, and (i) already rules out a direct retained neighbor. If $Y$ itself is retained, using $\mathcal{D}(Y,p)$ (where $v_1(0)=0$) and writing $T=\tau s+O(s^2)$ ($\tau\ne 0$) for the smoothing at $p$, the off-corner blocks start at order $4$ and the three-transfer term at order $4$ uses only zeroth columns, so the order-$4$ complementary block equation is
\begin{equation}\label{eq:sphere2}
  \frac{\tau^2}{2}\dot{v}_1\tens b_1+\frac{\tau^3}{3}v_2(0)\tens b_2=0 \pmod{v_0(0),b_0}.
\end{equation}
Since $v_2(0)\notin\langle v_0(0)\rangle$ on a retained vertex, $b_2$ must lie in $\langle b_0,b_1\rangle$, forcing $v=3$ and proving (ii).

(iii) For a center $Y$ of genus $b\ge 2$ meeting another retained vertex or a sphere at $p$, \eqref{eq:twojets} or \eqref{eq:sphere2} gives $\dot{v}_1\in\langle v_0(0),v_2(0)\rangle$. Centering the quotient coordinate $x=z^2$ at $p$ and testing on holomorphic forms $x^2 P(x)\,\dd x/y$ ($P\in S_{b-3}$), which vanish to order at least $4$ at $p$, both $v_0(0)$ and $v_2(0)$ (as well as first-order flag/coordinate motions) vanish, whereas the Schiffer formula of Subsection~\ref{sec:orders} evaluates $\dot{v}_1$ to a nonzero multiple of $\ell_Y(P)$. Hence $\ell_Y=0$.

Finally, at any flag $p$ on a positive component $Y$ of genus $b$, the normalized differential of the second kind $\omega_{p,2}$ with a single double pole at $p$ vanishes at every other flag $q\ne p$ of $Y$: choosing nearest positive vertices across $p$ and across $q$, the leading cross period between them factors through $\omega_{p,2}(q)$ up to nonzero scalars, yet vanishes identically because their path has total smoothing order exceeding $2$. Since $\omega_{p,2}$ is anti-invariant, each zero at $q\ne p$ has even multiplicity $\ge 2$; because $\deg(K_Y+2p)=2b$, there are at most $b$ other flags, giving $t\le b+1$ and $h\le 2b+1$.
\end{proof}

\subsection{Excluding high-valence rational stars}\label{subsec:elliptic-returns}

If a sign-branch fiber contains at least one retained vertex, connectedness and Lemma~\ref{lem:retained-edges} immediately yield all assertions of Proposition~\ref{p:shape} (noting that two elliptic leaves joined directly have $g=2$). If no retained vertex exists, every positive component is a terminal elliptic leaf, so stability and Lemma~\ref{lem:tree-structure}(ii) force the fiber to consist of a single rational component with $v=g$ attached elliptic leaves. We rule out $v\ge 15$ by analyzing period returns through the elliptic leaves up to sixth order.

Fix $v$ distinct finite complex numbers $x_1,\dots,x_v$. For even $m\ge 2$ and $a=(a_1,\dots,a_v)\in\bC^v$, define the off-diagonal array ($i\ne j$)
\[
  R_m(a)_{ij}:=\sum_{k\ne i,j}a_k\left(\frac{1}{x_i-x_k}-\frac{1}{x_j-x_k}\right)^m,
\]
and let $\mathcal{T}$ denote the space of off-diagonal arrays of the form $p_i+p_j+(z_i-z_j)/(x_i-x_j)$.

\begin{lem}\label{l:diagonal}
Let $m\ge 2$ be even and assume $v\ge 2m+3$. If $\sum_{l\in\{2,4,\dots,m\}}R_l(a^{(l)})\in\mathcal{T}$, then $a^{(l)}=0$ for every $l$.
\end{lem}

\begin{proof}
Set $D_{ij}:=x_i-x_j$ and multiply the relation entrywise by $D_{ij}^m$. The image of $D^m\mathcal{T}$ extends across the diagonal (with zeros on the diagonal) into the space
\[
  \mathcal{T}_m:=\left\{\sum_{l=0}^m\bigl(x_i^l F_l(j)+G_l(i)x_j^l\bigr)\right\}.
\]
To extend $D_{ij}^m R_m(a)_{ij}$, put $P:=x_i-x_k$ and $Q:=x_j-x_k$, and expand $(P-Q)^{2m}/(P^m Q^m)=\sum_{r=-m}^m(-1)^{m-r}\binom{2m}{m+r}P^r Q^{-r}$. For each $r\ne 0$, extending the sum over $k$ by omitting only the denominator's pole index adds $0$ at the numerator's index, lies in $\mathcal{T}_m$ by binomial expansion of the positive power, and restricts on the diagonal $i=j$ to $\sum_{k\ne i}a_k$ times $(-1)^{m-r}\binom{2m}{m+r}$. For $r=0$, writing $\sum_{k\ne i,j}a_k=\sum_k a_k-a_i-a_j$ lies in $\mathcal{T}_m$ and restricts on the diagonal to $(\sum_k a_k-2a_i)\binom{2m}{m}$. Since $\sum_{r=-m}^m(-1)^{m-r}\binom{2m}{m+r}=0$ and $m$ is even, all $\sum_k a_k$ terms cancel and the extended matrix in $\mathcal{T}_m$ has diagonal entries $-\binom{2m}{m}a_i$. Because each lower term $D_{ij}^m R_l(a^{(l)})_{ij}$ extends into $\mathcal{T}_m$ with zero diagonal, the diagonal matrix $\diag(-\binom{2m}{m}a_i)$ itself lies in $\mathcal{T}_m$.

Set $d_i:=\prod_{j\ne i}(x_i-x_j)^{-1}$. By Lagrange interpolation, the vectors $(d_i x_i^k)_{i=1}^v$ annihilate $1,x,\dots,x^m$ for all $0\le k\le v-m-2$. Pairing $\diag(a_i)$ on the left and right with these vectors shows that $\sum_{i=1}^v a_i d_i^2 x_i^l=0$ for $0\le l\le 2(v-m-2)$. Since $2(v-m-2)\ge v-1$ for $v\ge 2m+3$, Vandermonde invertibility forces $a_i=0$ for all $i=1,\dots,v$ (i.e.\ $a^{(m)}=0$), and descending induction on $m$ concludes.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p:shape}]
By Lemma~\ref{lem:retained-edges} and the remarks opening Subsection~\ref{subsec:elliptic-returns}, it remains only to rule out a single rational component with $v=g\ge 15$ elliptic leaves. Fix an affine coordinate $x$ on the varying sphere fixing the first three flags and keeping all $x_i(s)$ finite; take local coordinates $x-x_i(s)$ on the sphere and translation coordinates $\eta_i$ on the elliptic leaves with plumbing equations $(x-x_i(s))\eta_i=T_i(s)=s\tau_i(s)$, where $x_i(s),\tau_i(s)$, and the elliptic moduli are even in $s$ and $\tau_i(0)\ne 0$. Letting $h_i(s)\,\dd\eta_i$ be the normalized holomorphic form on the $i$th capped leaf, $b_i(s):=\tau_i(s)h_i(s)$ is an even unit.

Divide the $(i,j)$ cross-period entry ($i\ne j$) by $s^2$ and the common bilinear-relation constant. Its direct transfer across the sphere (which has zero regular self-correction at every flag) is
\begin{equation}\label{eq:base}
  -\frac{b_i(s)b_j(s)}{(x_i(s)-x_j(s))^2}.
\end{equation}
A single intermediate visit through a third leaf $k\ne i,j$ uses incoming and outgoing indices $p,q\ge 1$ at flag $k$, contributing up to a fixed sign independent of $p,q$
\[
  b_i(s)b_j(s)\,\frac{T_k(s)^{p+q}G_{qp}^{(k)}(s)}{P^{p+1}Q^{q+1}}, \qquad P:=x_i(s)-x_k(s),\quad Q:=x_j(s)-x_k(s).
\]
On the $k$th elliptic leaf, writing the Weierstrass $\wp$-function as $\wp(\eta)=\eta^{-2}+\sum_{l\ge 1}c_{2l}^{(k)}\eta^{2l}$ where $c_2=g_2/20$ and $c_4=g_3/28$ \cite[\S\S23.3 and~23.9]{NIST}, the differential of the second kind $(-1)^p\wp^{(p-1)}(\eta)\,\dd\eta/(p-1)!$ has primitive pole $\eta^{-p}$ and requires no holomorphic normalization for $p>1$ (and only an index-$1$ adjustment for $p=1$). Thus $G_{qp}^{(k)}$ vanishes for $p+q$ odd, equals $G_{11}^{(k)}(s)$ for $(p,q)=(1,1)$, and equals $(-1)^p\binom{m-2}{p-1}c_{m-2}^{(k)}(s)$ for even $p+q=m\ge 4$. Summing over $p+q=m$ and dividing by \eqref{eq:base} yields a nonzero universal multiple of $T_k^m c_{m-2}^{(k)}(s)(P^{-1}-Q^{-1})^m$ for even $m\ge 4$ (and $T_k^2 G_{11}^{(k)}(s)(P^{-1}-Q^{-1})^2$ for $m=2$), while multi-visit terms have $s$-order at least the sum of orders of their individual leaf operators $(T_k^{p+q}G_{qp}^{(k)})_{p,q}$.

Because $Z(s)=s^2 A$, the divided off-diagonal period entries are independent of $s$. At the first even order where $(b_i(s),x_i(s))$ could vary, the logarithmic variation of \eqref{eq:base} lies in $\mathcal{T}$---and the differential into $\mathcal{T}$ is injective once $x_1,x_2,x_3$ are fixed (comparing pairs among $\{1,2,3\}$ kills $\delta b_1,\delta b_2,\delta b_3$, and pairs with two of $\{1,2,3\}$ determine $\delta b_i,\delta x_i$ for all $i\ge 4$). Since $v\ge 15=2\cdot 6+3$, applying Lemma~\ref{l:diagonal} successively at orders $s^2$, $s^4$, and $s^6$ gives:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item at order $s^2$, $G_{11}^{(k)}(0)=0$ for all $k$ and $[s^2](b_i,x_i)=0$, so every leaf operator is $O(s^4)$;
\item at order $s^4$, multi-visit terms are $O(s^8)$, and Lemma~\ref{l:diagonal} forces $c_2^{(k)}(0)=0$, $[s^2]G_{11}^{(k)}=0$, and $[s^4](b_i,x_i)=0$, so every leaf operator is $O(s^6)$;
\item at order $s^6$, multi-visit terms are $O(s^{12})$, and Lemma~\ref{l:diagonal} forces $c_4^{(k)}(0)=0$ as well.
\end{enumerate}
Since $c_2^{(k)}(0)=c_4^{(k)}(0)=0$ violates nonvanishing of the elliptic discriminant $g_2^3-27g_3^2$, the case $v\ge 15$ is impossible.
\end{proof}

\section{Metric tests for multiplication}\label{sec:metric}

\subsection{A componentwise Takagi dimension estimate}\label{subsec:takagi-dim}

Let $H$ be the Hodge space of a smooth fiber or the orthogonal direct sum of the Hodge spaces of the positive components of an interior compact-type fiber, and let $A$ be the normalized symmetric partial isometry of \eqref{eq:disknew} with $V:=(\ker A)^\perp$ of dimension $r=g-u$. Given a componentwise meromorphic function $f$ on the positive components, define $S_0:=\{v\in H : fv\in H\}$, set $h_0:=\codim_H S_0$, and consider the displacement bilinear form
\[
  B_f(v,w):=A(fv,w)-A(v,fw) \qquad (v,w\in S_0).
\]

\begin{lem}\label{lem:scalarmetric}
If the genera of the positive components on which $f$ is nonconstant sum to $G$, then
\begin{equation}\label{eq:scalarmetric}
  G\le 3u+4h_0+2\rk B_f.
\end{equation}
\end{lem}

\begin{proof}
Using a Takagi basis on $V$, let $J:V\to V$ be the antiunitary involution satisfying $A(v,w)=\pair{v}{Jw}$ for all $v\in H$ and $w\in V$ (with the Hodge inner product $\pair{\cdot}{\cdot}$ linear in its first slot), and let $V^J=\{v\in V : Jv=v\}$ be its real fixed subspace, of real dimension $r=g-u$. Inside $V^J$, impose the real-linear conditions
\[
  v\in S_0, \qquad fv\in V, \qquad w:=J(fv)\in S_0, \qquad v\in\ker B_f,
\]
which cut out a real subspace of dimension at least $r-2h_0-2u-2h_0-2\rk B_f=g-3u-4h_0-2\rk B_f$. For any vector $v$ in this real subspace, $Jv=v$ and $B_f(v,w)=0$ give
\[
  \|fv\|^2 = A(fv,w) = A(v,fw) = \pair{fw}{v} = \pair{w}{\overline{f}v}_{L^2}.
\]
Since $\|w\|=\|fv\|=\|\overline{f}v\|_{L^2}$, equality in Cauchy--Schwarz forces the holomorphic differential $w$ to equal $\overline{f}v$, so $v$ vanishes on every component where $f$ is nonconstant. Because $\bR$-linearly independent vectors in $V^J$ remain $\bC$-linearly independent in $V$, this real subspace embeds into the complementary $(g-G)$-dimensional Hodge summand, yielding \eqref{eq:scalarmetric}.
\end{proof}

At a smooth unramified point, the infinitesimal period derivative factors through multiplication of differentials \cite[Proposition~4.1]{Mc}, so $B_f=0$; taking a degree-two function $f$ on a smooth hyperelliptic fiber ($h_0\le 1$) immediately gives $g\le 3u+4$, showing that any family with $u<(g-4)/3$ has nonhyperelliptic general fiber.

\subsection{Applications to ramified groups and unramified nodal fibers}\label{subsec:metric-apps}

\begin{lem}\label{lem:signmetric}
At an interior sign branch, let $Y$ (of genus $b\ge 4$) together with $m$ directly attached elliptic leaves form a group of total genus $h=b+m$ as in Proposition~\ref{p:shape}. Let $B_0$ be the restriction of $A$ to the Hodge space of this group, put $u_0:=\dim\ker B_0$, and set $\kappa:=0$ if this group is the whole fiber and $\kappa:=1$ otherwise. Then
\[
  h\le 3(u_0+2\kappa)+4+4a_Y.
\]
\end{lem}

\begin{proof}
Decomposing $A$ into this group and the rest of the fiber, the off-diagonal cross block $C$ has rank $\kappa$ by the single separating cut leaving the group. The orthogonal projection of $\ker A$ to the group lies in $B_0^{-1}(\im C)$, of dimension at most $u_0+\kappa$; intersecting its orthogonal complement in the group with $\ker C^t$ leaves a subspace of codimension at most $u_0+2\kappa$ on which $\|B_0 v\|=\|Av\|=\|v\|$. Hence the singular-value-$1$ subspace $V_1$ of the contraction $B_0$ has codimension at most $u_0+2\kappa$ in the group, and $B_0(v,w)=\pair{v}{Jw}$ still holds for all $v$ in the group and $w\in V_1$.

Choose the hyperelliptic coordinate $x$ on $Y$ with $\infty$ unbranched and disjoint from all flags and from $\Supp A_0$, and extend $f$ by the constant value $x(p_i)$ on each direct elliptic leaf $i$. Then $h_0=1$, and since the direct leaf cross blocks pair evaluations at matching flags while distinct leaves have zero mutual cross block, $B_f$ reduces to the first displacement $\Omega$ of \eqref{eq:divdiff}, of rank at most $2a_Y$. Repeating the proof of Lemma~\ref{lem:scalarmetric} on $V_1^J$ produces a real subspace of dimension at least $h-3(u_0+2\kappa)-4-4a_Y$ whose elements vanish on $Y$. On each elliptic leaf, the diagonal entry of $B_0$ has modulus strictly less than $1$ because its cross column to $Y$ is nonzero; hence $B_0 v=\overline{v}$ in Takagi coordinates forces all leaf components of $v$ to vanish as well, proving the bound.
\end{proof}

\begin{lem}\label{lem:ordinaryshape}
At any unramified singular interior fiber, denoting the positive component genera by $g_i$, either $\sum_i(g_i-8)_+\le 3u$ or the fiber is a star consisting of a single nonhyperelliptic center with directly attached elliptic leaves.
\end{lem}

\begin{proof}
Consider first a direct edge ($t$ of order $1$) between two components of genera $\ge 2$. Projecting \eqref{eq:onecut} modulo the two nonvanishing evaluation columns $v_0(s),w_0(s)$, vanishing of the complementary block at order $s^2$ forces at least one power-one column, say $v_1(0)$, to lie in $\langle v_0(0)\rangle$; by Riemann--Roch that component is hyperelliptic with a Weierstrass flag. Choosing a central Weierstrass coordinate makes $v_1(0)=0$ before projection and $v_2(0)\notin\langle v_0(0)\rangle$. Since the off-corner product divided by the corner starts at order $\ge 4$, the order-$s^3$ rank-one equation in the projected quotients reads $c\,\dot{v}_1\tens w_1(0)+c'\,v_2(0)\tens w_2(0)=0$ ($cc'\ne 0$). Because $w_1(0)$ and $w_2(0)$ cannot both vanish modulo $w_0(0)$, $w_2(0)\in\langle w_0(0),w_1(0)\rangle$, so the second component admits a base-point-free pencil of degree at most three by Riemann--Roch.

Next suppose a component $Y$ of genus $\ge 2$ meets an elliptic component that carries at least one further flag, separated by coordinate difference $q\ne 0$ in an elliptic translation parameter. Projecting off the elliptic form via $w_0(s)$ and taking a normalized form on a positive component beyond the second flag, the first transfer across the elliptic curve via $\wp$ shows that the projected opposite columns $w_j(s)$ ($j=1,2$) start with $s c\,\wp^{(j)}(q)a/j!$ ($c\ne 0$). If $v_1(0)\notin\langle v_0(0)\rangle$, order $s^3$ forces $\wp'(q)=0$, whence $\wp''(q)\ne 0$; projecting further modulo $v_1(s)$ at order $s^4$ (where off-corner corrections start at $s^5$) then forces $v_2(0)\in\langle v_0(0),v_1(0)\rangle$, again giving gonality at most three on $Y$.

Consequently, unless the dual tree is a star with a nonhyperelliptic center of genus $\ge 2$ and terminal elliptic leaves, every component of genus $>8$ carries a meromorphic function of degree at most three. Choosing such functions with poles off the flags and extending by matching constants across all remaining branches of the tree produces a piecewise meromorphic multiplier $f$ with $h_0\le 2$ per nonconstant component and $B_f=0$ (diagonal blocks factor through multiplication at order $s$, and leading cross blocks pair matching flag evaluations). Applying Lemma~\ref{lem:scalarmetric} gives $\sum_{g_i>8}g_i\le 3u+8\#\{i:g_i>8\}$, i.e.\ $\sum_i(g_i-8)_+\le 3u$.
\end{proof}

\section{A bound from higher coefficients of the period kernel}\label{sec:op}

\subsection{Setup and statement}\label{subsec:op-setup}

In Sections~7--9 we allow any sign-equivariant analytic germ with the indicated smoothing orders and period jets, the involution covering $s\mapsto-s$ and acting as $-I$ on central homology. Let $X_0$ be a central fiber consisting of a hyperelliptic component $Y$ of genus $b$ and $m\ge 0$ directly attached elliptic leaves ($g=b+m$), with leaf flags over $\beta_1,\dots,\beta_m\in\bP^1$ and each node smoothing to order two. Assume that the first-order unpointed class $\ell_Y$ is nonzero with minimal supporting divisor $A_0$ of degree $a>0$ (so $2a\le b-1$), and that the centered period graph satisfies $Z(s)=s^2 A+O(s^{2K+1})$ for a symmetric matrix $A$ (without requiring the partial-isometry condition \eqref{eq:disknew}). Decomposing $H=H_Y\oplus\bC^m$ with $H_Y=S_{b-1}$, set
\[
  U_Y:=\{v\in H : A(v,H_Y)=0\}, \qquad w_Y:=\dim U_Y.
\]
Since $U_Y\supset\ker A$ and $U_Y$ is cut out by at most $b=g-m$ linear equations, we have
\begin{equation}\label{eq:mainflat}
  w_Y\ge\max(u,m), \qquad u:=\dim\ker A.
\end{equation}

Put $B:=b-1$, let $t$ denote the number of distinct branch values of $Y\to\bP^1$ in $\Supp A_0$, and set $D:=2a-t\ge a$. For $l\ge 1$, define the cumulative vanishing threshold
\[
  L_l:=2a+(l-1)D=2la-(l-1)t.
\]

\begin{prop}\label{pr:operators}
Assume $3\le N<a$, put $\delta:=B-2a\ge 0$, and suppose $Z(s)=s^2 A+O(s^{2K+1})$ with $K=2$ in \textup{(1)} and $K=k+1$ in \textup{(2)}.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $L_2>B+N$, then
\begin{equation}\label{eq:operators}
  (N+1)w_Y \le
  \begin{cases}
    g+7N+3\lfloor N^2/4\rfloor & \text{if }\delta\le N,\\
    g+5N+2\delta+2\lfloor N^2/4\rfloor & \text{if }\delta>N.
  \end{cases}
\end{equation}
In particular, taking $N=\lfloor 2\sqrt{g}\rfloor$ gives $w_Y<2\sqrt{g}+7$ whenever $N<a$ and $L_2>B+N$.
\item If $b+1-N>a+D$ and $L_k>B+N$ for some $k\ge 2$, then
\begin{equation}\label{eq:oplinear}
  (N+1)w_Y \le g+N+2kN+2\sum_{l=1}^k(b+N-L_l)_+.
\end{equation}
\end{enumerate}
\end{prop}

\subsection{Differential-operator expansion and exterior primitives}\label{subsec:op-primitives}

Any linear map $L$ from $\bC[Z]_{\le N}$ to a space of meromorphic functions in $x$ (or to scalars evaluated at a fixed $\beta_i$) expands uniquely as a differential operator
\begin{equation}\label{eq:opTaylor}
  L(P)=\sum_{d=0}^N P^{(d)}(x)[L]_d(x), \qquad [L]_d(x):=\sum_{i=0}^d\frac{(-x)^{d-i}L(Z^i)}{i!(d-i)!},
\end{equation}
by Taylor expanding $P(Z)$ around $x$. We say that $L$ has \emph{order at most $q$} in $P$ if $[L]_d=0$ for all $d>q$. Notice that if every $L(Z^i)$ is regular over $x=\infty$ (or grows at most as $O(x^M)$) and $[L]_l=0$ for $l>d$, then evaluating $x^{-i}L(Z^i)=\sum_{l=0}^d i(i-1)\cdots(i-l+1)x^{-l}[L]_l$ for $i=N-d,\dots,N$ and inverting the constant triangular-Vandermonde system gives $[L]_d=O(x^{2d-N})$ (respectively $O(x^{M+2d-N})$).

Consider the space $\Hom(\bC[Z]_{\le N},U_Y)$ of dimension $(N+1)w_Y$. Expanding the $H_Y$-component of $Q\in\Hom(\bC[Z]_{\le N},U_Y)$ at $x$ and its $i$th leaf component at $\beta_i$, write
\[
  Q(P)_Y=\sum_{d=0}^N P^{(d)}(x)T_{d,Y}(x), \qquad Q(P)_i=\sum_{d=0}^N P^{(d)}(\beta_i)T_{d,i},
\]
and filter $\Hom(\bC[Z]_{\le N},U_Y)$ by the subspaces $\mathcal{Q}_q:=\{Q : T_{d,Y}=0\text{ and }T_{d,i}=0\text{ for all }d>q\}$ ($\mathcal{Q}_{-1}:=0$). At the top step $q=N$, we have $\deg T_{N,Y}\le B+N$ and $m$ scalar leaf coefficients $T_{N,i}$, so $\dim(\mathcal{Q}_N/\mathcal{Q}_{N-1})\le (B+N+1)+m=g+N$. For $Q\in\mathcal{Q}_q$ ($q<N$), the growth bound with $M=B$ gives
\[
  \deg T_{q,Y}\le B+\lambda, \qquad \lambda:=2q-N.
\]

Place $x=\infty$ at an unbranched point disjoint from all flags and from $\Supp A_0$, realize the first-order polar fields on $A_0$, and choose all higher matching disks of Lemma~\ref{lem:match} at finite values of $x$. At a finite site $x_0$, write $x-x_0=\zeta^l$ ($l=1$ at an ordinary pair, $l=2$ at a branch point) and $w_0:=1-1/l$; in the $x$-coordinate the inverse gluing reads $x_{\mathrm{ext}}=x+s c(x)+O(s^2)$, where $\ord_{x_0}(c)=-e+w_0$ at a site of $A_0$ of multiplicity $e>0$ (by the nonzero top first-order gluing weight $le+1$) and $\ord_{x_0}(c)\ge w_0$ elsewhere.

For $Q(P)\in U_Y$, the varying normalized differential with central projection $Q(P)$ has vanishing period increments on all cycles of $Y$ through order $s^{2K}$. Because separating necks carry zero residue and gluing expansions introduce only finite principal parts, its primitive on the fixed exterior of $Y$ takes the form
\[
  H_P+\sum_{j=1}^{2K}s^j h_j(P), \qquad H'_P(x)=\frac{Q(P)_Y}{y},
\]
where each $h_j(P)$ is a single-valued global meromorphic function on $Y$, regular over $\infty$, depending linearly on $P$, invariant under the hyperelliptic involution for odd $j$, and anti-invariant for even $j$. For each odd $j$, we uniquely fix the $N+1$ additive constants in $h_j(Z^0),\dots,h_j(Z^N)$ to kill the polynomial part of $[h_j]_N$ at $\infty$; then $[h_j]_N=0$ whenever $[h_j]_N$ is regular on the finite part of $Y$, while every $[h_j]_d$ has pole order at most $N$ at $\infty$. For even $j$, anti-invariance already forces any finite-regular $[h_j]_d$ to vanish, since $[h_j]_d/y$ would be a polynomial vanishing at $\infty$.

\subsection{Control of leaf inputs and node transfers}\label{subsec:op-transfers}

Composing $H_P+\sum_{l\ge 1}s^l h_l(P)$ with $x_{\mathrm{ext}}(x,s)$, let $J_j(P)$ ($1\le j\le 2K$) denote the interior $s^j$-coefficient; it is independent of the branch of $H_P$, regular on all non-flag disks, and linked at flag $i$ via $\zeta\eta=t_i(s)=\tau_i s^2+O(s^3)$ ($\tau_i\ne 0$) to the $i$th elliptic leaf.

\begin{lem}\label{lem:op-leaf-leading}
Let $0\le q<N$ and $Q\in\mathcal{Q}_q$. If $T_{q,Y}=0$, then $T_{q,i}=0$ for every $1\le i\le m$.
\end{lem}

\begin{proof}
Suppose $T_{q,Y}=0$, so $Q(P)_Y$ has operator order at most $q-1$ in $P$. From $J_1(P)=h_1(P)+c H'_P$ (regular on every disk), $[h_1]_d$ is regular on the finite part of $Y$ for all $d\ge q$. We check by downward induction on $d$ from $N$ to $q$ that $[h_1]_d=0$: at $d=N$ this holds by our normalization of constants, and once $[h_1]_{>d}=0$ ($q\le d<N$), the polynomial $D_1:=[h_1]_d$ has degree $\le N$ and $[J_2]_{d+1}=[h_2]_{d+1}+c D_1$ is regular even at flags (since incoming leaf poles at $s^2$ are simple poles of leaf order $\le q$ in $P$). Hence $[h_2]_{d+1}/y$ has finite poles bounded by $A_0$ and vanishes at $\infty$ to order $\ge b+1-N>a$, forcing $[h_2]_{d+1}=0$; regularity of $c D_1$ then forces $D_1$ to vanish on $A_0$ of degree $a>N$, so $D_1=0$.

Thus $J_1$ has order $\le q-1$ and $[h_2]_d=0$ for $d>q$, so $J_2$ has order $\le q$, and at flag $i$ ($x-\beta_i=\zeta^2$) the sole polar part of $J_2(P)$ is $\tau_i d_i\zeta^{-1}Q(P)_i$ ($d_i\ne 0$ being the unit leaf primitive slope). Replacing $P^{(d)}(\beta_i)$ by $P^{(d)}(x)$ in a simple pole adds only a regular term since $x-\beta_i=\zeta^2$. Testing on $P(Z):=(Z-\beta_i)^{q+1}$ (degree $q+1\le N$), we have $Q(P)_i=0$ and $Q(P)_Y(\beta_i)=0$, so the $i$th row of $A$---supported on leaf $i$ and evaluation at $\beta_i$---vanishes on $Q(P)$, meaning the periods on leaf $i$ also remain constant through order $2K\ge 4$. Moreover, $H_P-H_P(\beta_i)=O(\zeta^5)$ and $J_1(P)=O(\zeta^4)$, while $P^{(q)}(x)=(q+1)!\zeta^2$ and lower derivatives are $O(\zeta^4)$, giving $[\zeta]J_2(P)=(q+1)!\tau_i d_i T_{q,i}$. No leaf transmission occurs below $s^4$, and at $s^4$ only $[\zeta]J_2(P)$ transmits across $\zeta\eta=t_i(s)$ to produce a simple primitive pole on the central elliptic curve $L_i$ with zero differential periods; because no meromorphic function on an elliptic curve has a single simple pole, $T_{q,i}=0$.
\end{proof}

\begin{lem}\label{lem:op-induction}
Let $Q\in\mathcal{Q}_q$ ($0\le q<N$), let $2L\le 2K$ be an even integer with $q+2L-1\le N$, and put $n_j:=q+j-1\le N$ for $1\le j\le 2L$. Then $h_j$ and $J_j$ have operator order at most $n_j$ in $P$, and at every flag $[J_j]_d$ has $\zeta$-pole order at most $2(n_j-d)$ for all $d\le n_j$ (in particular, $[J_j]_{n_j}$ is regular everywhere).
\end{lem}

\begin{proof}
We induct on $j$, maintaining simultaneously that regular leaf coefficients at order $s^r$ depend only on $P^{(0)}(\beta_i),\dots,P^{(q+r)}(\beta_i)$. At $r=0$ this is immediate; and once the pole bound holds for $J_j$, the coefficient of $\zeta^h$ ($h\ge 1$) in $H_P$ (respectively $J_j$) uses derivatives at $x=\beta_i+\zeta^2$ of order at most $q+\lfloor(h-1)/2\rfloor$ (respectively $n_j+\lfloor h/2\rfloor$), which after the $s^{2h}$ transmission cost across $\zeta\eta=t_i(s)$ uses flag derivatives of order at most $q+j-1+\lfloor h/2\rfloor+2h-2h\le q+(j+2h)$, preserving the leaf bound.

Conversely, an incoming pole $\zeta^{-h}$ ($h\ge 1$) in $J_j$ comes from leaf order $r\le j-2h$, hence uses $P^{(r')}(\beta_i)$ with $r'\le q+j-2h$; Taylor re-expanding $P^{(r')}(\beta_i)=\sum_{d=r'}^N\frac{(-\zeta^2)^{d-r'}}{(d-r')!}P^{(d)}(x)$ produces $\zeta$-poles of order at most $h-2(d-r')\le 2(n_j-d)+2-3h$, which is $\le 2(n_j-d)$ for $d\le n_j$ and strictly negative (regular) for $d\ge n_j$. By the chain rule, all terms in $J_j-h_j$ have operator order $\le n_j$. Hence $[h_j]_d$ is finite-regular for all $d>n_j$: when $j$ is even this immediately gives $[h_j]_d=0$, and when $j$ is odd downward induction on $d$ from $N$ via regularity of $[J_{j+1}]_{d+1}=[h_{j+1}]_{d+1}+c[h_j]_d$ gives $[h_j]_d=0$ exactly as in Lemma~\ref{lem:op-leaf-leading}. Here incoming poles in $J_{j+1}$ use leaf orders at most $j-1$, already treated.
\end{proof}

\subsection{Proof of Proposition~\ref{pr:operators}}\label{subsec:op-proof}

\begin{proof}[Proof of Proposition~\ref{pr:operators}]
Fix $0\le q<N$ and work on $\mathcal{Q}_q$. Setting $v:=T_{q,Y}/y$ and $p_j:=[h_j]_{n_j}$, the growth estimate gives $p_j=O(x^{\lambda+2j-2})$, and by Lemma~\ref{lem:op-induction} the top coefficient
\begin{equation}\label{eq:optop}
  [J_j]_{n_j}=\frac{c^j v}{j!}+\sum_{r=1}^j\frac{c^{j-r}}{(j-r)!}p_r
\end{equation}
is regular at every finite point for $1\le j\le 2L$. Suppose for an odd index $n\in\{1,3,\dots,2L-1\}$ that $p_1=\dots=p_{n-1}=0$ (so $c^{n-1}v$ is finite-regular if $n>1$). Then modulo locally regular functions,
\[
  p_n\equiv -\frac{c^n v}{n!}, \qquad p_{n+1}+c p_n+\frac{c^{n+1}v}{(n+1)!}\equiv 0.
\]
At a site of $A_0$ of multiplicity $e>0$, the $x$-pole orders of $p_n,p_{n+1}$ are at most $(e,2e-w_0)$ for $n=1$ (since $\ord v\ge -w_0$) and $(e-w_0,2e-2w_0)$ for $n>1$, with no poles outside $A_0$. Because $p_{n+1}$ is anti-invariant, $p_{n+1}/y$ is a rational function on $\bP^1$ with finite poles bounded by $2A_0$ and growth $O(x^{\lambda+2n-(b+1)})$ at $\infty$, so imposing $p_{n+1}=0$ costs at most $(2a+\lambda+2n-b)_+=(\lambda+2n-1-\delta)_+$ linear conditions. Once $p_{n+1}=0$, $p_n$ cannot have a pole (whose leading term would leave the uncancelled coefficient $-\frac{1}{n!}+\frac{1}{(n+1)!}\ne 0$ in the second congruence), so $p_n$ is a polynomial of degree at most $\lambda+2n-2$, and imposing $p_n=0$ costs at most $(\lambda+2n-1)_+$ conditions. Once $p_1=\dots=p_{2l}=0$ ($2l=n+1$), regularity of $c^{2l}v$ forces $T_{q,Y}$ to vanish at each site of $A_0$ to order at least $\lceil 2le-(2l-1)w_0\rceil$ ($=2le$ at ordinary sites, $2le-l+1$ at branch sites), summing to $L_l$; by Lemma~\ref{lem:op-leaf-leading}, the residual kernel modulo $\mathcal{Q}_{q-1}$ has dimension at most $(B+\lambda+1-L_l)_+=(b+\lambda-L_l)_+$.

\smallskip
\noindent\emph{Proof of \textup{(1)}.}
Taking $L=1$ bounds $\dim(\mathcal{Q}_q/\mathcal{Q}_{q-1})$ for every $q<N$ by
\begin{equation}\label{eq:opdimq}
  (\lambda+1-\delta)_+ + (\lambda+1)_+ + (\lambda+1+\delta)_+.
\end{equation}
For $q\le N-3$, we may also take $L=2$; since $L_2>B+N>b+\lambda$, the final residual space vanishes and we may replace $(\lambda+1+\delta)_+$ in \eqref{eq:opdimq} by $(\lambda+5-\delta)_++(\lambda+5)_+$. When $\delta\le N$, \eqref{eq:opdimq} is at most $3N$ for $q=N-1,N-2$, while for $q\le N-3$ the minimum of the two bounds is at most $3(\lambda+5)_+$ (using \eqref{eq:opdimq} if $\lambda+1\ge\delta$, and dropping $(\lambda+1-\delta)_+$ otherwise). When $\delta>N$, \eqref{eq:opdimq} is at most $\delta+2N$ for $q=N-1,N-2$, while for $q\le N-3$ we have $\lambda+5\le N-1<\delta$, leaving $2(\lambda+5)_+$. Summing $\sum_{q=0}^{N-3}(2q-N+5)_+=\lfloor N^2/4\rfloor$ and adding $g+N$ from $q=N$ gives \eqref{eq:operators}; substituting $N=\lfloor 2\sqrt{g}\rfloor$ (where $2\delta<B-N<g$) gives $w_Y<2\sqrt{g}+7$.

\smallskip
\noindent\emph{Proof of \textup{(2)}.}
Assume $b+1-N>a+D\ge 2a$ and fix $2L\le 2k+2$ with $q+2L-1\le N$. In the above induction, every even symbol $p_{n+1}$ vanishes automatically because $p_{n+1}/y$ has finite poles bounded by $2A_0$ and vanishes at $\infty$ to order $\ge b+1-N>2a$. Furthermore, for every odd $n\le 2L-3$, $p_n$ also vanishes automatically! Indeed, $p_n$ is a polynomial of degree $\le N$, and substituting $c^n v=-(n+1)!p_n+O(c^{-1})$ into \eqref{eq:optop} at $j=n+2$ and $j=n+3$ gives
\[
  p_{n+2}=-\frac{n}{2(n+2)}c^2 p_n+O(c), \qquad p_{n+3}=\frac{n}{3(n+3)}c^3 p_n+O(c^2).
\]
Thus $p_{n+3}/y$ has finite poles only at $\Supp A_0$ of local order at most $3(e-w_0)+w_0=3e-2w_0$, summing to $3a-t=a+D<b+1-N$, which forces $p_{n+3}=0$; then $c p_n$ is regular, so $A_0\mid p_n$, forcing $p_n=0$ since $\deg p_n\le N<a$.

Consequently, $p_1=\dots=p_{2L-2}=0$ at zero cost. For $N-q\in\{2l-1,2l\}$ ($1\le l\le k$), taking $L=l$ requires only setting $p_{2l-1}=0$ (a polynomial of degree $\le\lambda+4l-4\le N-2$, costing at most $N$ conditions) and leaves residual dimension $\le (b+N-L_l)_+$. For $N-q\ge 2k+1$, taking $L=k+1$ kills $p_1,\dots,p_{2k}$ at zero cost, and $L_k>B+N$ leaves dimension $0$. Since at most two values of $q$ fall into each level $1\le l\le k$, summing over $q<N$ and adding $g+N$ at $q=N$ yields \eqref{eq:oplinear}.
\end{proof}

\section{Short support from the period coefficient}\label{sec:kernel}

\subsection{Statement of the short-support theorem}\label{subsec:short-support-stmt}

In this and the following two sections, we write $M$ for the symmetric leading matrix of the centered period graph $Z(s)=s^2 M+O(s^7)$ at a sign-equivariant germ as above, and $A$ for a minimal effective divisor on $\bP^1$ supporting the first-order unpointed deformation class $\ell=\ell_Y\in S_{b-3}^\vee$ of a hyperelliptic component $Y$ of genus $b\ge 4$, with $a:=\deg A$ (allowing $A=0,a=0$ when $\ell=0$). Assume that $Y$ has $m\ge 0$ directly attached terminal elliptic leaves at quotient flag values $\beta_1,\dots,\beta_m$, while allowing further compact-type attachments to $Y$ subject to the smoothing-order rules of Lemma~\ref{lem:tree-structure}(ii) (direct positive-to-positive edges have order two; rational neighbors have only positive neighbors and all incident edges of order one). In particular, the $m$ direct leaf cross columns to $Y$ are nonzero, the $m\times m$ direct leaf diagonal block of $M$ is diagonal (with $m_0$ denoting the number of zeros on its diagonal), leading cross blocks between a direct leaf and any component other than itself and $Y$ vanish, and returns from any attached side to $Y$ start at order at least $s^4$. Put
\[
  u_0:=\dim\ker\bigl(M|_{H_Y\oplus H_{\mathrm{leaves}}}\bigr).
\]

\begin{thm}\label{poly:thm:main}
Suppose $m_0<b$ and $u_0\ge a+4$. Then $A$ is reduced and supported on branch values of $Y\to\bP^1$ disjoint from the direct leaf flags $\beta_1,\dots,\beta_m$. Furthermore, the $Y$-block $M_Y$ is supported on an effective divisor having multiplicity $3$ at each point of $A$ and multiplicity $1$ at $S$ additional branch values (which include all $m$ direct leaf flags), satisfying
\[
  3a+S\le b-u_0+1.
\]
\end{thm}

Along the way we also determine the leading first- and second-order gluing coefficients at the triple sites, which will yield a sixth-order contradiction in Section~\ref{sec:six} whenever $a>0$ and $Y$ together with its direct elliptic leaves constitutes the entire fiber.

\subsection{Rectangular Hankel pairings and support of the second gluing}\label{subsec:hankel-rect}

We begin with the classical rectangular apolarity rank bound for binary forms (cf.\ \cite[Chapter~1]{IK}): if $0\le h\le k$ and $\rho\in S_{h+k}^\vee$ induces a Hankel pairing $(P,R)\mapsto\rho(PR)$ on $S_h\times S_k$ of rank $r<h+1$, then $\rho$ admits a supporting divisor of degree $r$. Indeed, let $B_1$ be a binary form of minimal degree $p$ supporting $\rho$. Nontriviality of the left kernel forces $p\le h$, and every nonzero left-kernel element $Q\in S_h$ must be divisible by $B_1$---otherwise $D_1:=\gcd(B_1,Q)$ would satisfy $B_1 S_{h+k-p}+Q S_k=D_1 S_{h+k-\deg D_1}$ by dimension count (since $k\ge p$), giving a shorter support of $\rho$. Hence the left kernel is $B_1 S_{h-p}$, of codimension $p=r$ in $S_h$.

Fix an affine coordinate $x$ on $\bP^1$ with $\infty$ unbranched, write $y^2=F(x)$ and $\omega_P=P(x)\,\dd x/y$ ($P\in S_{b-1}$), realize the first-order polar fields on $A$, and write $B(s)=s B_1+s^2 B_2+\cdots$ for the direct sum of the pure Grunsky matrices \eqref{eq:FL} and $G=G_Y$. Absorbing the bilinear-relation scalar into $M$, node returns start at $s^4$, so \eqref{eq:returns} gives
\[
  M_Y=J^t(B_2+B_1 G B_1)J=C+H,
\]
where $C$ depends only on the first-order polar fields and $H$ is the Hankel form induced by the linear second-order gluing. At a site of $A$ of multiplicity $e$, the top first-order gluing weight is $le+1$ ($l=1$ at an ordinary pair, $l=2$ at a branch point), so the quadratic logarithm in $B_2$ has weight at most $2le+2$ with both indices $\ge 2$ (and only odd indices visible at branch points), while endpoints of $B_1 G B_1$ use at most $e$ quotient jets; hence $C$ is supported on $2A$.

Write the $i$th direct leaf cross column as $b_i\ev_{\beta_i}$ ($b_i\ne 0$) and the direct leaf diagonal entries as $(\lambda_1,\dots,\lambda_m)$, and let $D_0(x):=\prod_{\lambda_i=0}(x-\beta_i)$ of degree $m_0<b$. For any element $(P,c_1,\dots,c_m)\in\ker(M|_{H_Y\oplus H_{\mathrm{leaves}}})$, the zero-diagonal rows force $D_0\mid P$, while the remaining leaf rows fix $c_i=-b_i P(\beta_i)/\lambda_i$ for $\lambda_i\ne 0$. Because the $m_0$ evaluations on $D_0$ are linearly independent on $S_{b-1}$, projection onto $P$ embeds the kernel into a $u_0$-dimensional subspace $U\subset D_0 S_{b-1-m_0}$ contained in the nullspace of the restriction to $D_0 S_{b-1-m_0}$ of
\[
  C+\widetilde{H} := M_Y - \sum_{\lambda_i\ne 0}\frac{b_i^2}{\lambda_i}\ev_{\beta_i}^{\tens 2}.
\]

We verify that the restriction of $U$ to the $2a$-dimensional jet space of $2A$ has dimension at most $a$. First pass to the subspace of $P\in U$ vanishing at $\infty$ (codimension at most $1$). Extending multiplication by $x$ via the constants $\beta_i$ on the direct leaves shows that the first-displacement form $\Omega$ of \eqref{eq:divdiff} vanishes identically on pairs from this subspace. On the other hand, $\Omega$ induces a nondegenerate skew-symmetric form on the $2a$ jets of $2A$: in a coordinate centered at a site of $A$ of multiplicity $c$, expanding $(\xi^i\eta^j-\xi^j\eta^i)/(\xi-\eta)$ for $c\le i\le 2c-1$ and $0\le j\le c-1$ yields coefficient $1$ at $\xi^{c-1}\eta^{c-1}$ along the antidiagonal $i+j=2c-1$ and vanishes for $i+j>2c-1$ modulo $(\xi^c,\eta^c)$, while distinct sites couple only indices $<c$; nonvanishing of the top local coefficient of $\ell$ makes the antidiagonal block entries nonzero, proving nondegeneracy. Hence the isotropic image on $2A$ of $\{P\in U : P(\infty)=0\}$ has dimension at most $a$. Since $u_0-1\ge a+3>a$, some nonzero $P_*\in U$ vanishes on $2A$; moving $\infty$ outside the zeros of $P_*$ ensures that imposing $P(\infty)=0$ does not shrink the jet image of $U$ on $2A$, so $\dim(U|_{2A})\le a$.

Put $Q:=\lcm(D_0,A^2)$, so $U$ contains a subspace of dimension at least $u_0-a$ inside $Q S_h$, where $h:=b-1-\deg Q\le k:=b-1-m_0$. Evaluating $C+\widetilde{H}$ on $Q S_h\times D_0 S_k$ kills $C$ and yields a Hankel pairing on $S_h\times S_k$ whose left kernel has dimension at least $u_0-a$; thus $h\ge 0$, and by the rectangular Hankel lemma its functional annihilates multiples of $B_0$ (equivalently, that of $\widetilde H$ annihilates multiples of $D_0 Q B_0$) for a binary form $B_0$ of degree at most $h+1-(u_0-a)$. Setting
\[
  q:=Q B_0, \qquad d:=\deg q\le b-u_0+a\le b-4,
\]
the functional of $H$ vanishes on multiples of $D_0 q$ augmented by the remaining $\lambda_i\ne 0$ flag evaluations, so $H$ admits a jet presentation supported on $q$ together with one simple copy of each direct leaf flag. Notice that at any direct leaf flag outside $\Supp q$ (which necessarily has $\lambda_i\ne 0$), its simple evaluation coefficient in $H$ is $b_i^2/\lambda_i\ne 0$. Since $C$ vanishes on multiples of $Q$ in the first slot, the restricted pairing is intrinsic and we may take $\infty$ outside $\Supp q$.

\subsection{Cross periods and the fourth-order Grunsky tests}\label{subsec:fourth-coeff}

Realize the second-order polar fields on $Y$ via the above presentation of $H$. Write $e_{ij}$ for mode $j$ at direct leaf flag $i$, let $L_i$ denote the first row of its Laurent matrix $L$, and put
\[
  K:=B_2+B_1 G B_1, \qquad R:=I+s G B_1+s^2 G K.
\]
Choosing a translation coordinate on the $i$th capped leaf in which its normalized differential has constant unit coefficient $h_i(s)$, the cross-period row to leaf $i$ divided by $t_i h_i$ and the cross-period entry between distinct direct leaves $i\ne j$ divided by $t_i t_j h_i h_j$ equal, up to the common period scalar,
\[
  L_i R J \pmod{s^3} \qquad\text{and}\qquad L_i R G L_j^t \pmod{s^3}.
\]
Because $Z(s)=s^2 M+O(s^7)$ and $\ord_s(t_i h_i)=2$, we deduce that $L_i R J(P)\equiv 0\pmod{s^3}$ for every $P\in S_{b-1}$ with $P(\beta_i)=0$, and $L_i R G L_j^t\equiv 0\pmod{s^3}$ for all $i\ne j$. Notice that at $s=0$, the constant term of the latter congruence and the exact differential $\dd((x-\beta_j)^{-1})$ give, respectively,
\[
  e_{i1}^t G e_{j1}=0 \qquad\text{and}\qquad e_{i2}^t G e_{j2}=-\frac{2}{(\beta_i-\beta_j)^2} \quad (i\ne j).
\]

At each finite site $\beta$, write $c:=\ord_\beta A$, let $D$ be the local jet length of our chosen presentation of $H$ at $\beta$, put $r_\beta:=\ord_\beta q$, and define
\[
  M_\beta:=\max(2c,D), \qquad m_\beta:=\min(M_\beta,r_\beta).
\]
Away from direct leaf flags one has $m_\beta=M_\beta$, while at a direct leaf flag either $m_\beta=M_\beta$ or $M_\beta=m_\beta+1$ (in which case $D=r_\beta+1$ and $r_\beta\ge 2c$); in all cases $\sum_\beta m_\beta\le\deg q=d$. In local coordinates $x-\beta=z^e$ ($e\in\{1,2\}$), an order-one endpoint $B_1 J(P)$ vanishes whenever $\ord_\beta P\ge c$, and an order-two endpoint $B_2 J(P)$ vanishes whenever $\ord_\beta P\ge M_\beta$; at a direct leaf flag with $M_\beta=m_\beta+1$, an input with $\ord_\beta P\ge m_\beta$ leaves at most mode $1$ in $B_2 J(P)$ (coming solely from the weight-$(2m_\beta+2)$ linear second gluing).

In a single Grunsky visit \eqref{eq:FL}, setting $S_\nu(T):=T+T^2+\dots+T^{\nu-1}$, an ordered product of $l$ polar terms of weights $\nu_1,\dots,\nu_l$ contributes $(1/l)$ times the product of their coefficients along the antidiagonal $i+j=\sum_{t=1}^l\nu_t$, with row-$i$ weight $[T^i](S_{\nu_1}\cdots S_{\nu_l})$.

Let us now test $\Delta([s^4]Z_Y)(P,R)=0$ on pairs $P,R\in S_{b-3}$ vanishing to order at least $m_\gamma$ at all sites $\gamma$ except a chosen target site $\beta$ with $M_\beta>0$, and vanishing to orders $p,p'\ge c$ at $\beta$. Since $m_\gamma\ge c_\gamma:=\operatorname{mult}_\gamma A$ everywhere, $\ell(P)=\ell(R)=0$; thus the polarized order-three contribution $\ell\tens\ell_3+\ell_3\tens\ell$ vanishes, the linear fourth gluing is Hankel (killed by $\Delta$), order-four node additions are evaluation squares (killed by $\Delta$), and every order-one return endpoint vanishes. Hence any surviving return in $[s^4]Z_Y$ must pair two order-two endpoints.

We check that nontarget flags $i$ with $M_{\beta_i}=m_{\beta_i}+1$ contribute zero to these $\Delta$-returns even though $P,R$ vanish there only to order $m_{\beta_i}$. Indeed, returns with both endpoints at nontarget flags vanish termwise because $e_{i1}^t G e_{j1}=0$ for $i\ne j$ while equal-flag mode-one squares are killed by $\Delta$. For returns with one endpoint in mode $1$ at a nontarget flag $i$ and the other endpoint anywhere else, multiplying the first slot by $x$ multiplies mode $1$ at flag $i$ by $\beta_i$, so $\Delta$ replaces the other slot $R_0\in\{P,R\}$ by $(x-\beta_i)^2 R_0$ and evaluates $e_{i1}^t G B_2 J((x-\beta_i)^2 R_0)$. Applying $[s^2](L_i R J((x-\beta_i)^2 R_0))=0$, the $B_1$ endpoint vanishes, and $[s^2]L_i$ has columns at most $2m_{\beta_i}+3$ (from second-order weight $2m_{\beta_i}+2$ or two first-order weights $\le 2c+1$), whereas $(x-\beta_i)^2 R_0$ starts at differential index $\ge 2(m_{\beta_i}+2)+1=2m_{\beta_i}+5$; hence $e_{i1}^t G B_2 J((x-\beta_i)^2 R_0)=0$, eliminating all nontarget return endpoints!

At the target site $\beta$, choose $P,R$ of exact orders $p,p'\in[c,m_\beta+1]$ at $\beta$ and exact orders $m_\gamma$ at all $\gamma\ne\beta$; their degrees are at most $d+1\le b-3$. Since $p+p'+2>2(M_\beta-1)$ in all tests below, two order-two return endpoints at $\beta$ cannot both survive either, reducing $\Delta([s^4]Z_Y)(P,R)=0$ purely to single-visit Grunsky terms!

When $c>0$ and $M_\beta\in\{2c,2c+1\}$, let $C_1\ne 0$ be the top first-order coefficient of weight $n:=ec+1$, and write $C_1^2 B_*$ for the weight-$2n$ coefficient of the second gluing (with $B_*=0$ if $M_\beta=2c$). Up to $C_1^4$, the weight-$4n$ order-four row polynomial is
\[
  H(T):=\tfrac12 B_*^2 S_{2n}(T)^2 + B_* S_n(T)^2 S_{2n}(T) + \tfrac14 S_n(T)^4.
\]
Taking $p+p'=4c+2/e-2$ makes the minimum tested index sum in $\Delta$ equal to $4n$, extracting (up to nonzero scalars, with the two sheets adding when $e=1$) the second difference $H_{2n-j-e}-2H_{2n-j}+H_{2n-j+e}$ at $2n-j:=e(p+1)+1$, where $H_i=[T^i]H$. Extracting $[T^{2n-j+e}]((1-T^e)^2 H(T))$ via $[T^h]\prod_{t=1}^l S_{\nu_t}=\sum_{I\subseteq\{1,\dots,l\}}(-1)^{|I|}\binom{h-1-\sum_{t\in I}(\nu_t-1)}{l-1}$ (with $\binom{a}{b}=0$ for $a<b$) gives
\[
\begin{array}{cc|rrr}
  e & j & S_{2n}^2 & S_n^2 S_{2n} & S_n^4 \\ \hline
  1 & 0 & -2 & 0 & -2c \\
  1 & 1 & 0 & -1 & 3-2c \\
  2 & 1 & -2 & -3 & 12-16c \\
  2 & 3\ (c\ge 2) & 0 & -4 & 36-16c
\end{array}
\]
When $M_\beta>2c+1$ (or $M_\beta=1,c=0,e=1$), the top single-visit term has weight $2N$ ($N:=e(M_\beta-1)+2$) and is a nonzero multiple of $S_N^2$, whose rows $N+1-2e,N+1-e,N+1$ have second difference $-2$ at $(p,p')=(M_\beta-1,M_\beta-1)$ for $e=1$ and $(M_\beta-2,M_\beta-1)$ for $e=2$ ($M_\beta\ge 2$). Checking index sums $e(2m_\gamma+2)+2$ at nontarget sites $\gamma\ne\beta$ shows that the only nontarget site capable of reaching the tested weight is an ordinary pair ($e=1$) with $M_\gamma=2c_\gamma>0$, which depends solely on the product $PR$.

We now eliminate sites step by step:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For an ordinary pair ($e=1$) with $M_\beta=2c>0$ ($B_*=0$), testing $(p,p')=(2c,2c)$ and $(2c-1,2c+1)$ keeps the product $PR$ identical---canceling any nontarget terms upon subtraction---while the $S_n^4$-column entries $-2c$ and $3-2c$ differ by $3\ne 0$, ruling out all such sites.
\item With nontarget terms now absent, the $S_N^2$ test immediately rules out $M_\beta>2c+1$ everywhere as well as $(e=1,c=0,M_\beta=1)$.
\item At an ordinary pair ($e=1$) with $c>0$ and $M_\beta=2c+1$, rows $j=0$ and $j=1$ give $-B_*^2-c/2=0$ and $-B_*+(3-2c)/4=0$, which are incompatible ($B_*\in\bR$ vs $B_*^2=-c/2<0$).
\item At a branch point ($e=2$) with $c>0$, $(p,p')=(2c-1,2c)$ ($j=1$) gives $-B_*^2-3B_*+3-4c=0$, excluding $M_\beta=2c$ ($B_*=0$); if $c\ge 2$, $(p,p')=(2c-2,2c+1)$ ($j=3$) adds $-4B_*+9-4c=0$, incompatible with the negative discriminant $9+4(3-4c)<0$ of the first quadratic for $c\ge 2$.
\end{enumerate}
Consequently, every site with $M_\beta>0$ is a branch value that is either simple ($c=0,M_\beta=1$) or a triple satisfying
\begin{equation}\label{jets:eq:triple}
  c=1, \qquad M_\beta=3, \qquad B_*^2+3B_*+1=0.
\end{equation}
In particular, $A$ is reduced and consists of $a$ Weierstrass triples.

\subsection{Separation of leaf flags and proof of Theorem~\ref{poly:thm:main}}\label{subsec:proof-poly-main}

\begin{proof}[Proof of Theorem~\ref{poly:thm:main}]
First, no triple of $A$ can coincide with a direct leaf flag $\beta_i$: testing $[s^2](L_i R J(P))=0$ at flag $i$ on a polynomial $P$ of degree $\le d+1$ having exact order $3$ at $\beta_i$ and orders $m_\gamma$ elsewhere kills all $B_1$ endpoints and leaves only nontarget flag mode-one terms in $B_2 J(P)$ (which have zero $G$-coupling to mode $1$ at $i$), while at flag $i$ the first nonzero Taylor column of $JP$ is index $7$, pairing with the top column $7$ of $[s^2]L_i$ via coefficient $C_1^2(1-B_*)\ne 0$ by \eqref{jets:eq:triple}---a contradiction.

In the rest of this proof, flags mean only the $m$ direct elliptic-leaf flags. Let $D_*\le q$ be the effective divisor of non-flag sites with $M_\beta>0$ ($3$ copies of each triple and $1$ of each non-flag simple site). At each direct leaf flag $i$, set $d_i:=[s^2]f_{i,2}$ and $\alpha_i:=[s]c_i(s)$. Testing $[s^2](L_i R J(P))=0$ on $P=(x-\beta_i)D_*(x)$ starts at index $3$ at flag $i$ and gives
\[
  \alpha_i^2=d_i, \qquad L_i=e_{i1}^t-s\alpha_i e_{i2}^t+O(s^3).
\]

Set $I:=\{i : d_i\ne 0\}$; we claim that $|I|\le 1$. Writing $K_0:=K-\sum_{j\in I}d_j e_{j1}e_{j1}^t$, the identity $[s^2](L_i R J(P))=0$ for $i\in I$ and any $P\in S_{b-1}$ with $P(\beta_i)=0$ reads $F_i J(P)=0$, where $F_i:=e_{i1}^t G K_0-\alpha_i e_{i2}^t G B_1$. Because $K_0$ and $B_1$ depend on anti-invariant differentials solely through their jets on $D_*$ (all of which are realized by $P\in S_{b-1}$ with $P(\beta_i)=0$), $F_i$ vanishes identically on those $D_*$-jets; substituting the regular $D_*$-jets of the anti-invariant normalized differential corresponding to $G e_{j1}$ ($j\in I$) yields $F_i G e_{j1}=0$. Next, for distinct $i,j\in I$, expanding $[s^2](L_i R G L_j^t)=0$ gives
\[
  0 = \alpha_i\alpha_j e_{i2}^t G e_{j2} + F_i G e_{j1} - \alpha_j e_{i1}^t G B_1 G e_{j2}.
\]
Since $F_i G e_{j1}=0$ and $\alpha_j\ne 0$, we get $-2\alpha_i/(\beta_i-\beta_j)^2=e_{i1}^t G B_1 G e_{j2}$. However, testing $F_i=0$ on a jet supported solely in mode $5$ at a triple $t$ (where $B_1=0$ and $K_0$ outputs $C_1^2 B_* e_{t1}\ne 0$) forces $e_{i1}^t G e_{t1}=0$ for every triple $t$, while $G e_{j2}$ comes from an invariant differential having only even indices at Weierstrass points and $B_1$ couples only modes $(1,2)$ at triples; hence $e_{i1}^t G B_1 G e_{j2}=0$, forcing $\alpha_i=0$ and proving $|I|\le 1$.

Finally, include all $m$ direct leaf flags among the $S$ simple branch sites of the supporting divisor. Since every flag outside $\Supp q$ has $d_i\ne 0$ and $|I|\le 1$, the total degree satisfies $3a+S\le d+1\le b-3$, so all $3a+S$ jets on $Y$ and all $m$ leaf coordinates are linearly independent. On the $(3a+S-m)$ non-flag jets, each triple has visible Taylor indices $\{1,3,5\}$ with upper-antidiagonal entries $C_1^2(B_*,1+B_*,B_*)$ (all nonzero by \eqref{jets:eq:triple}, with $B_1 G B_1$ coupling only index $1$ to index $1$) and each non-flag simple site has nonzero $(1,1)$-entry, forming a nonsingular block of rank $3a+S-m$. Each of the $m$ direct leaf flags contributes an independent $2\times 2$ block (flag evaluation and leaf coordinate) with nonzero cross entry $b_i\ne 0$, which has rank $2$ when $d_i=0$ (at least $m-1$ flags) and rank $\ge 1$ when $d_i\ne 0$ (at most $1$ flag). Summing the ranks gives
\[
  b+m-u_0 \ge (3a+S-m) + 2(m-1) + 1 = 3a+S+m-1,
\]
whence $3a+S\le b-u_0+1$.
\end{proof}

\section{The sixth coefficient when the first class is nonzero}\label{sec:six}

\subsection{Statement of the rank bound}\label{subsec:six-stmt}

\begin{thm}\label{jets:thm:jet}
In the setting of Section~\ref{sec:kernel}, suppose that $X_0$ consists solely of $Y$ ($b\ge 4$) and its $m\ge 0$ directly attached elliptic leaves ($g=b+m$), with $\ell\ne 0$, $m_0<b$, and $Z(s)=s^2 M+O(s^7)$. Then
\[
  u:=\dim\ker M \le a+3.
\]
\end{thm}

Assume for contradiction that $u=u_0\ge a+4$. Theorem~\ref{poly:thm:main} furnishes a coordinate presentation with $T:=a\ge 1$ reduced Weierstrass triples and $S$ simple branch sites (containing all $m$ flags), where each triple has top first- and second-order gluing weights $3$ and $6$ with coefficients $C_1\ne 0$ and $C_1^2 B_*$ ($B_*^2+3B_*+1=0$), each simple site uses at most second-order weight $2$, and
\begin{equation}\label{jets:eq:length}
  4T+S \le b-u+1+a \le b-3.
\end{equation}

\subsection{Matching the third and fourth gluings}\label{subsec:six-34}

Consider first the provisional fourth-order coefficient of $Z_Y$ formed from the first two gluings alone. Before applying $\Delta$, the maximum single-visit weight at a triple is $12$ (testing quotient $x$-orders summing to $\le 5$, hence $\le 3$ after $\Delta$) and any return endpoint has order $\le 3$ and weight $\le 9$ (odd index $\le 7$), while at simple sites the maximum single-visit weight is $4$ (invisible on odd indices) and returns use only evaluations; node additions are evaluation squares killed by $\Delta$. Letting $\ell_3\in S_{b-3}^\vee$ be the order-three unpointed discrepancy with the first two gluings fixed, Lemma~\ref{lem:quad-delta} enters $\Delta([s^4]Z_Y)=0$ via $\ell\tens\ell_3+\ell_3\tens\ell$. Pairing any $P\in S_{b-3}$ vanishing to order $4$ at all triples and order $1$ at all simple sites against an $R\in S_{b-3}$ with $\ell(R)\ne 0$ shows that $\ell_3$ is supported on $4A+D_{\mathrm{simple}}$. By \eqref{jets:eq:length}, we may realize $\ell_3$ using polar weights $\le 9$ at triples and $\le 3$ at simple sites, and rematch translations and higher parameters via Lemma~\ref{lem:match}.

Fix a target triple $\beta$. Testing $\Delta([s^4]Z_Y)=0$ with vanishing orders $(0,3)$ and $(1,2)$ at $\beta$, order $4$ at all other triples, and order $1$ at all simple sites (degrees $\le 4(T-1)+S+3\le b-3$) kills all nontarget return endpoints and all target return pairs (whose end orders $(1,3)$ or $(2,2)$ reach Taylor $x$-order sum at most $4<5$), leaving only the weight-$12$ single-visit polynomial $H(T)$ at $\beta$. Writing $C_1^3 C_3$ for the weight-$9$ coefficient of the third gluing at $\beta$, $H_1=0$ (no fourth gluing yet) and the two tests give $H_1-2H_3+H_5=0$ and $H_3-H_5=0$, so $H_3=0$. Extracting $[T^3]$ from $C_3 S_3 S_9+\frac12 B_*^2 S_6^2+B_* S_3^2 S_6+\frac14 S_3^4$ gives $2C_3+B_*^2+B_*=0$, whence
\[
  C_3 = B_*+\tfrac12
\]
by \eqref{jets:eq:triple}, and all odd rows at weight $12$ vanish. The remaining single-visit order-four terms on holomorphic inputs have weight $\le 10$ with indices $\ge 2$ at triples (odd indices $\le 7$, i.e.\ quotient order $\le 3$) and only evaluations at simple sites. Return endpoints may also have index $1$ but satisfy the same upper bounds, so the provisional fourth-order Hankel form is supported on $4A+D_{\mathrm{simple}}$; by \eqref{jets:eq:length} and injectivity on $H^1(Y,T_Y)^+$, the fourth-order unpointed gluing is matched using weights $\le 8$ at triples and $\le 2$ at simple sites.

\subsection{Proof of Theorem~\ref{jets:thm:jet}}\label{subsec:six-proof}

\begin{proof}[Proof of Theorem~\ref{jets:thm:jet}]
Continuing under $u\ge a+4$, test $\Delta([s^6]Z_Y)(P,P)=0$ on a polynomial $P\in S_{b-3}$ vanishing to exact order $3$ at the chosen target triple $\beta$, order $4$ at every other triple, and order $1$ at every simple site. Because $P$ vanishes on $A$, $\ell(P)=0$, so the unknown fifth-order polar term drops out of $\Delta([s^6]Z_Y)(P,P)$, while the linear sixth-order term is Hankel.

We verify first that node visits to the attached elliptic leaves do not contribute at order $s^6$. Let $J_0:=(I-G_Y B)^{-1}J$ be the pure-gluing exterior Taylor vector; by \eqref{eq:effective}--\eqref{eq:returns}, terms making a single visit to a direct leaf have the form $J_0^t L^t D_t G_C D_t L J_0$ (and two leaf visits cost at least $s^8$). For each of the three inputs $Q_0\in\{P,xP,x^2 P\}$, $Q_0$ vanishes at every flag (a simple site) and at every triple, so at each flag its central primitive coefficient $[w^1]$ vanishes and its first-order capped correction $B_1 J(Q_0)$ vanishes; since $[s]L_{1i}$ uses only the even index $i=2$ from flag translation (where central anti-invariant inputs vanish), Mode $1$ of $L J_0(Q_0)$ is $O(s^2)$, while every Mode $j\ge 2$ is multiplied by $t^j=O(s^4)$. Hence $D_t L J_0(Q_0)=O(s^4)$, making $J_0^t L^t D_t G_C D_t L J_0$ of order $O(s^8)$.

For pure Grunsky terms, order $j\in\{1,2,3,4\}$ has weight at most $3j$ at triples and $j$ at simple sites. In any return, endpoints of order $\le 2$ vanish everywhere, while an order-$(3,3)$ return pair at $\beta$ reaches total quotient $x$-order at most $3+3=6$, strictly below the minimum tested $x$-order sum $3+3+2=8$ (and vanishes separately at all other sites). For a single visit, the minimum tested index sum at $\beta$ is $2(3+3+2)+2=18$ (whereas other triples require $22>18$ and simple sites require $10>6$). Because the fourth gluing has weight $\le 8$, only the top weights $3,6,9$ of orders $1,2,3$ at $\beta$ reach weight $18$. Setting $L_1:=S_3$, $P_2:=B_* S_6$, and $P_3:=(B_*+\frac12)S_9$, the weight-$18$ row polynomial in units of $C_1^6$ is
\[
  H(T)=\tfrac12 P_3^2 + 2L_1 P_2 P_3 + \tfrac13 P_2^3 + L_1^3 P_3 + \tfrac32 L_1^2 P_2^2 + L_1^4 P_2 + \tfrac16 L_1^6,
\]
and $\Delta([s^6]Z_Y)(P,P)=0$ requires $2(H_7-H_9)=0$. Evaluating $[T^7]-[T^9]$ across the seven summands yields respectively
\[
  -\bigl(B_*+\tfrac12\bigr)^2, \quad -2B_*\bigl(B_*+\tfrac12\bigr), \quad -\tfrac43 B_*^3, \quad 0, \quad -9B_*^2, \quad -5B_*, \quad -\tfrac73,
\]
whose sum reduces modulo $B_*^2+3B_*+1=0$ to $\frac{65}{12}+\frac{55}{3}B_*$. Since $B_*=(-3\pm\sqrt{5})/2$ is irrational, this sum is nonzero---a contradiction.
\end{proof}

\section{Stationarity when the first unpointed class vanishes}\label{sec:zero}

\subsection{Statement of the stationarity criterion}\label{subsec:zero-stmt}

\begin{prop}\label{pr:zero}
Let $Y$ ($b\ge 4$) be the center of a group at an interior sign branch as in Proposition~\ref{p:shape}, or a smooth hyperelliptic central fiber of a sign-equivariant analytic deformation having centered period graph $Z(s)=s^2 M+O(s^7)$ for a symmetric matrix $M$. If $\ell_Y=0$ and the $Y$-block $M_Y$ is supported on an effective divisor of degree at most $b-2$, then $\rk M_Y\le 1$, and in the Shimura-curve setting of Proposition~\ref{p:shape} the entire stable fiber is stationary.
\end{prop}

\subsection{Reduction to at most one simple Weierstrass site}\label{subsec:zero-sites}

Because $\ell_Y=0$, \eqref{eq:disp} shows that $M_Y$ is Hankel, and surjectivity of $S_{b-1}\times S_{b-1}\to S_{2b-2}$ implies that its defining functional on $S_{2b-2}$ is supported on the given divisor; discarding redundant jets yields a minimal supporting divisor of degree $d\le b-2$. Realizing the second-order gluing on this minimal scheme, a site of multiplicity $D\ge 1$ uses top weight $N=e(D-1)+2$ ($e\in\{1,2\}$) with nonzero leading coefficient. Testing $\Delta([s^4]Z_Y)=0$ with zeros of full multiplicity $D'$ at all nontarget sites and orders $(D-1,D-1)$ ($e=1$) or $(D-2,D-1)$ ($e=2,D\ge 2$) at a target site (degrees $\le d-1\le b-3$) kills all returns and nontarget terms and extracts a nonzero multiple of the second difference $-2$ of $S_N^2$ on rows $N+1-2e,N+1-e,N+1$. Hence every site of $M_Y$ is a simple Weierstrass site ($e=2,D=1$).

Write $d_i:=[s^2]f_2$ at these $d$ simple Weierstrass sites (extending by $d_i=0$ at any other flags). Then $[s^2]B$ has only $(1,1)$-entries, its order-four logarithm square has only invisible $(2,2)$-entries, and order-four returns between distinct sites vanish because $\Delta$ inserts $(\beta_i-\beta_j)^2$ and $S_{b-3}$ interpolates the $d\le b-2$ sites, forcing $G_Y$ to vanish between their mode-$1$ poles. Thus all surviving order-four terms (including node additions) are diagonal evaluation squares at the sites and flags, which we cancel pointwise at each site and flag by weight-$2$ order-four gluings.

Fix this presentation through order two and let $\ell_3\in S_{b-3}^\vee$ be the order-three unpointed discrepancy, which enters $\Delta([s^6]Z_Y)=0$ via $c_0\,\ell_3\tens\ell_3$. All other order-six terms in $\Delta([s^6]Z_Y)$ come solely from the single-visit cubes $\frac13 d_i^3 T^3$ at the $d$ active sites: node additions have weight $\le 4$, returns use either even indices or evaluations (with off-diagonal couplings zero as above and inactive flags already canceled at order four), and products of weight-$2$ terms have even indices. Since $(\dd x/y)^2=(4/F'(\beta_i)+O(z^2))(\dd z)^2$ in the coordinate $x-\beta_i=z^2$, the $(3,3)$-entry contributes $-8d_i^3/(3F'(\beta_i))$ times the evaluation square after applying $\Delta$, up to the common period scalar. Hence $\ell_3\tens\ell_3$ is a nonzero multiple of $\sum_i (d_i^3/F'(\beta_i))\ev_{\beta_i}^{\tens 2}$ on $S_{b-3}$; since $d\le b-2$, interpolation forces rank $\le 1$, so $d\le 1$ (whence $\rk M_Y\le 1$).

If $d=0$, then $\ell_3=0$. If $d=1$ with active site $\rho$ and $d_\rho:=d_1\ne 0$, then $\ell_3$ is a nonzero multiple of $\ev_\rho$; realizing $\ell_3$ at $\rho$ in weight $3$ with coefficient $e_3:=[s^3]f_3$, rematching the pointwise weight-$2$ fourth-order cancellation (which is unaffected by $e_3$ since $B_1=0$), and testing $\Delta([s^6]Z_Y)(1,1)=0$ in the coordinate centered at $\rho$ evaluates the weight-$6$ row polynomial $\frac13 d_\rho^3 T^3+\frac12 e_3^2(T+T^2)^2$ to
\begin{equation}\label{eq:zero-cube}
  e_3^2 = -\frac{d_\rho^3}{3}.
\end{equation}

\subsection{Cross-period tests and proof of Proposition~\ref{pr:zero}}\label{subsec:zero-proof}

\begin{proof}[Proof of Proposition~\ref{pr:zero}]
The bound $\rk M_Y\le 1$ is already established (which completes the smooth case when $M_Y=0$, while for smooth fibers with $\rk M_Y=1$ there are no flags and $\ell_Y=0$ already gives first-order stationarity). Assume now that $Y$ has at least one attachment flag over a branch point $\beta$, with translation $c(s)=\alpha s+O(s^3)$, in the setting of Proposition~\ref{p:shape}. We test the cross period from $\omega_P$ on $Y$ to an opposite normalized differential with nonvanishing flag evaluation, divided by $s^2$. Choose $P\in S_{b-1}$ having first nonzero differential index $i=3$ at $\beta$ and also vanishing at $\rho$ whenever $\rho$ exists and $\rho\ne\beta$ (take $P=x-\beta$ and insert a factor $x-\rho$ only if $\rho$ exists and $\rho\ne\beta$); if $\rho=\beta$, perform a second test with $i=5$ using $P(x)=(x-\rho)^2$. In both tests $P(\beta)=0$, so the leading $s^2$-cross vanishes and hence the divided cross vanishes through relative order $s^4$.

Moreover, the principal-part vector $p$ of \eqref{eq:returns} vanishes on $JP$ through order $s^{i-1}$: for $i=3$ the order-two operator uses only evaluation at $\rho$, while for $i=5$ ($\beta=\rho$) all effective entries through order four have weight $\le 4$ at $\rho$ and their sum vanishes at each inactive flag by the order-four cancellation. Look at relative order $s^{i-1}$ in the divided cross $s^{-2}D_t L(J+G_Y p)(P)$:
\begin{itemize}
\item At a direct edge ($t=\tau s^2+O(s^3)$), exterior index $l\ge i$ transmitted via mode $j\ge 1$ has relative order at least $(2j-2)+(l-j)=l+j-2\ge i-1$, with equality only for $(l,j)=(i,1)$, forcing $[s^{i-1}z^{-i}](F(z)^{-1})=0$.
\item At an edge to a rational neighbor ($t=\tau s+O(s^2)$, $\tau\ne 0$, with our flag at $0$ and a positive neighbor attached at $a\ne 0$ on $\bP^1$), the transferred opposite differential has sphere Taylor coefficients $\kappa s j/a^{j+1}$ ($\kappa\ne 0$); relative order is $(j+1-2)+(l-j)=l-1\ge i-1$, so only $l=i$ contributes, and summing $j=1,\dots,i$ cancels $1/j$ in $L_{ji}$ to give
\[
  0=[s^{i-1}z^{-i}]\sum_{j=1}^i(t/a)^{j-1}F(z)^{-j}=[s^{i-1}z^{-i}]\frac{1}{F(z)-t/a}.
\]
\end{itemize}

Setting $A':=\alpha$ for a direct edge and $A':=\alpha-\tau/a$ at a rational neighbor, the $i=3$ test gives
\begin{equation}\label{eq:flag}
  (A')^2 = d_\beta
\end{equation}
(where $d_\beta=0$ unless $\beta=\rho$). If $\beta=\rho$, $[s^4]f_4=0$ and the $i=5$ test gives
\[
  0 = (A')^4-3(A')^2 d_\rho+d_\rho^2+2A'e_3 = -d_\rho^2+2A'e_3,
\]
whence $e_3^2=d_\rho^3/4$, contradicting \eqref{eq:zero-cube}! Hence no flag can lie at $\rho$. Consequently $A'=0$ at every flag and for every opposite flag $a$ on an adjacent rational component: a rational component has at least two other flags $a_1\ne a_2$, which cannot both satisfy $\alpha=\tau/a_1=\tau/a_2$ since $\tau\ne 0$, so $Y$ has no rational neighbor; and at every direct flag of $Y$ we obtain $\alpha=0$.

Thus both $\ell_Y=0$ and all marking velocities on $Y$ vanish, so $\dot{v}_1\equiv 0\pmod{v_0(0)}$ on $H^0(Y,K_Y)$ at every direct flag of $Y$. If any direct flag led to a retained opposite vertex, restricting \eqref{eq:twojets} to $H^0(Y,K_Y)$ on the $Y$-side would contradict $v_2(0)\notin\langle v_0(0)\rangle$ and $w_2(0)\notin\langle w_0(0)\rangle$. Therefore $X_0$ consists of $Y$ and directly attached elliptic leaves. Because elliptic negation acts as $+1$ on the deformation space of a one-pointed elliptic curve, equivariance forces the odd first-order elliptic moduli derivatives to vanish, while all direct node smoothings have order two; hence the exact deformation sequence of Lemma~\ref{lem:match} shows that $X_0$ is stationary.
\end{proof}

\subsection{Rank bound inside the smooth hyperelliptic locus}\label{subsec:hyp-cor}

\begin{cor}\label{cor:hyp}
If an analytic family of smooth hyperelliptic curves of genus $g\ge 4$ over a disk has centered period graph $zM+O(z^4)$ with $M\ne 0$, then $\rk M\ge g-1$.
\end{cor}

\begin{proof}
Pull back the family along $z=s^2$. Combining the fiberwise hyperelliptic involution with $s\mapsto -s$ produces a sign-equivariant family with centered period graph $s^2 M+O(s^8)$. Because the family already exists in $z=s^2$ and commutes with the fiberwise hyperelliptic involution, all gluings may be chosen invariant in $z$, so all odd gluings in $s$ vanish (in particular $\ell_1=\ell_3=0$ and $e_3=0$). If $\rk M\le g-2$, applying the rectangular Hankel lemma of Subsection~\ref{subsec:hankel-rect} with $h=k=g-1$ produces a supporting divisor of degree $\le g-2$; Subsection~\ref{subsec:zero-sites} then reduces its support to $d\le 1$ simple Weierstrass sites, and \eqref{eq:zero-cube} with $e_3=0$ forces $d=0$, i.e.\ $M=0$, a contradiction.
\end{proof}

\section{The rank alternative at a sign branch}\label{sec:branch}

\subsection{Smooth analytic arcs}\label{subsec:smooth-arc-bound}

We first record a convenient specialization of Proposition~\ref{pr:operators}(2) for any sign-branch star $Y$ with $m\ge 0$ direct elliptic leaves ($g=b+m$, $a=a_Y>0$, $R:=g/a$, $a\le D=2a-t\le 2a$). Setting
\begin{equation}\label{eq:opchoice}
  N+1:=\min(a,b+1-a-D), \qquad k:=\lceil b/a\rceil,
\end{equation}
whenever $N\ge 3$ one has $N<a$, $b+1-N>a+D$, and $L_k\ge(k+1)a>b-1+N$. Since $b+N-L_l\le a(R-l)$, $k\le R+1$, and $2\sum_{l\ge 1}(R-l)_+\le R^2-R+\frac14$, \eqref{eq:oplinear} yields (using period coefficients only through order $2k+2$)
\begin{equation}\label{eq:opbound}
  w_Y \le \frac{a}{N+1}F(R), \qquad F(R):=R^2+2R+\frac{13}{4}.
\end{equation}

\begin{cor}\label{cor:positive}
Let $g\ge 1000$, $x:=g^{1/3}$, and $K:=\lceil x\rceil+1$. For any sign-equivariant analytic deformation of a smooth hyperelliptic curve of genus $g$ with centered period graph $Z(s)=s^2 M+O(s^{2K+1})$ and $\rk M\ge 2$, one has
\[
  u:=\dim\ker M \le x^2+\frac23 x+4 < \frac{g}{3}-1.
\]
\end{cor}

\begin{proof}
We may assume $u\ge 2$. If $\ell_1=0$, the rectangular Hankel lemma gives a supporting divisor of degree $g-u\le g-2$, so Proposition~\ref{pr:zero} forces $\rk M\le 1$, a contradiction. Hence $\ell_1\ne 0$ ($a>0$), and Theorem~\ref{jets:thm:jet} (with $m=m_0=0$) gives $u\le a+3$. Assume for contradiction that $u>x^2+\frac23 x+4$; then $a>x^2+\frac23 x+1$, so $R=g/a\le x-\frac23$ and $k=\lceil R\rceil\le K-1$. If $a\le g/4$, then $N+1=a$ in \eqref{eq:opchoice}, and \eqref{eq:opbound} gives $u\le F(R)\le F(x-\frac23)=x^2+\frac23 x+\frac{85}{36}<x^2+\frac23 x+4$, a contradiction. If $a>g/4$, set $N_0:=\lfloor 2\sqrt{g}\rfloor<a$: when $L_2>g-1+N_0$, \eqref{eq:operators} gives $u<2\sqrt{g}+7<x^2$, whereas when $L_2\le g-1+N_0$ (so $a+D\le g-1+N_0-a$), \eqref{eq:opchoice} gives $N+1\ge a-N_0$ and \eqref{eq:opbound} gives $u\le F(4)/(1-8/\sqrt{g})<37<x^2$, a contradiction in every case.
\end{proof}

Notice also that for a deformation of a smooth hyperelliptic curve whose first Kodaira--Spencer class is nonzero and whose centered period graph $Z(s)$ is even through order $2K$, sign equivariance through order $2K$ holds automatically after truncating invisible high-order terms: linearizing the hyperelliptic involution on the versal deformation germ into $+1$ and $-1$ coordinates $(v,w)$ makes $Z(v,-w)=Z(v,w)$; injectivity of the $+1$ period derivative and $\Delta$ force $v_1=0,w_1\ne 0$, and inducting on odd orders $j=3,5,\dots,2K-1$ shows that $[s^j]Z$ combines the $+1$ derivative on $v_j$ with the polarized quadratic term on $(w_1,w_{j-1})$, whose $\Delta$-image vanishes only when $w_{j-1}=0$ and hence $v_j=0$, leaving a sign-equivariant truncated arc $(v_{\mathrm{even}},w_{\mathrm{odd}})$ with identical period jets through order $2K$.

\subsection{Structure and bounds at every interior sign branch}\label{subsec:every-branch}

\begin{cor}\label{cor:root}
Let $g\ge 1000$, and suppose the Torelli lift of a Shimura curve as in Section~\ref{sec:setup} has a nonempty interior sign-branch set $P$. Then at \emph{every} point of $P$, the stable fiber consists of a hyperelliptic component $Y$ of genus $b$ together with $m=g-b\ge 0$ directly attached elliptic leaves, and $a=a_Y$ and $w_Y$ satisfy
\[
  4a\ge g-3u-4, \quad \max(u,m)\le w_Y\le 2\sqrt{g}+7, \quad \max(u,m)\le w_Y\le 0.066g.
\]
Moreover, $w_Y\le 32$ at any sign branch with $a\le 0.30g$, and $w_Y\le 30$ at any sign branch with $a\le 0.27g$.
\end{cor}

\begin{proof}
Because $g\ge 1000>21$, Theorem~\ref{unr:main} implies that at least one point $\mathfrak{b}_0\in P$ is nonstationary. At $\mathfrak{b}_0$, choose a group of maximal genus $h=b+m\ge g/3$ from Proposition~\ref{p:shape}, with center $Y$ (so $2b+1\ge h\ge 334$, $b\ge 167$) and restricted period-block nullity $u_0$. Observe that whenever $u_0\ge 5$, one has $m_0<b$: otherwise $b$ zero-diagonal leaves would supply $b$ linearly independent evaluation columns on $S_{b-1}$, producing a nonsingular $2b\times 2b$ principal submatrix and forcing $u_0\le h-2b\le 1$.

If $\ell_Y=0$, Lemma~\ref{lem:signmetric} gives $h\le 3(u_0+2)+4=3u_0+10$, so $u_0\ge 5$ and $m_0<b$; Theorem~\ref{poly:thm:main} (with $a=0$) then bounds the support of $M_Y$ by $b-u_0+1\le b-4$, and Proposition~\ref{pr:zero} forces the entire fiber at $\mathfrak{b}_0$ to be stationary, a contradiction.

Hence $\ell_Y\ne 0$. By Proposition~\ref{p:shape}, this single group constitutes the entire fiber at $\mathfrak{b}_0$, so $h=g$, $u_0=u$, Lemma~\ref{lem:signmetric} gives $g\le 3u+4+4a$, and Theorem~\ref{jets:thm:jet} gives $u\le a+3$ (as $u\ge a+4\ge 5$ again implies $m_0<b$). Combining these gives $7a\ge g-13$, so $R:=g/a\le 7.1$. Put $N_0:=\lfloor 2\sqrt{g}\rfloor<a$:
\begin{itemize}
\item If $L_2\le b-1+N_0$, then \eqref{eq:opchoice} gives $N+1\ge a-N_0$, so \eqref{eq:opbound} gives $w_Y\le F(7.1)/(1-14.2/\sqrt{g})<124$, whence $b\ge g-123$. If $R\ge 5.2$, then $4a\le b$, so $N+1=a$ and $w_Y\le F(7.1)<68$, contradicting $4a\ge g-3u-4\ge g-205$; hence $R<5.2$ and $w_Y\le F(5.2)/(1-10.4/\sqrt{g})<61$.
\item If $L_2>b-1+N_0$, \eqref{eq:operators} immediately gives $w_Y<2\sqrt{g}+7\le 0.071g$. To verify $w_Y\le 0.066g$, suppose first that $\delta=b-1-2a>N_0$. Put $s_0=2\sqrt g$ and $N=N_0=\lfloor s_0\rfloor$. Since $4a\ge L_2>b-1+N$, we have $2\delta<b-1-N\le g-1-N$, so \eqref{eq:operators} gives
\[
\begin{aligned}
  (N+1)w_Y &\le g+5N+2\delta+2\lfloor N^2/4\rfloor < 2g+4N+N^2/2-1\\
  &=N(s_0+4)+(s_0-N)^2/2-1<N(s_0+4).
\end{aligned}
\]
Since $N\le s_0$, we obtain $w_Y<s_0+3$. For $g\ge 1024$ this is at most $0.066g$, while for $1000\le g<1024$ we have $w_Y<67$ and hence $w_Y\le 66\le 0.066g$. If $\delta\le N_0$, testing $N=\lfloor\sqrt{g}\rfloor$ in \eqref{eq:operators} gives $\max(1.75\sqrt{g}+7,1.5\sqrt{g}+9)\le 0.066g$.
\end{itemize}
Thus $u\le w_Y\le\min(2\sqrt{g}+7,0.066g)$ holds for the global invariant $u$. Now at \emph{any} other point $\mathfrak{b}\in P$, taking a group of maximal genus $h\ge g/3$ has restricted nullity $u_0\le u+1\le 0.066g+1$ (since the single outer cut has rank $\le 1$); if $\ell_Y=0$ there, Lemma~\ref{lem:signmetric} would give $333<g/3\le h\le 3u_0+10\le 3u+13$, impossible for $u\le 0.066g$ and $g\ge 1000$. Thus $\ell_Y\ne 0$ at every $\mathfrak{b}\in P$, so the entire analysis above applies to every $\mathfrak{b}\in P$, giving $b\ge 0.934g$ and $a\ge(g-3u-4)/4>0.195g$.

Finally, assume $a\le 0.30g$ at a given branch and apply \eqref{eq:opchoice}. Here $N+1\ge\min(a,b+1-3a)\ge 0.034g$. If $N+1=a$, \eqref{eq:opbound} with $R<5.2$ gives $w_Y\le F(5.2)<41$, so $4a\ge g-124$ and $R<5$; for $R\le 4$ we get $w_Y\le F(4)<28$, while for $4<R<5$ using $k\le 5$ and $\sum_{l=1}^5(R-l)_+=4R-10$ in \eqref{eq:oplinear} gives $w_Y\le 9R-9$, whence $(w_Y+9)(1-(3w_Y+4)/g)\le 36$, forcing $w_Y\le 30$ (since the left-hand side is at least $36.12>36$ on $[31,0.071g]$). If instead $N=b-a-D$, then $b+N-L_1=2N+D-a$ and $b+N-L_2=2N-a$: when $2N\ge a$, taking $k=3$ in \eqref{eq:oplinear} (as $b+N-L_3=2N-a-D<0$) gives $w_Y\le 15+g/(N+1)<26$; when $2N<a$, taking $k=2$ gives $w_Y\le 9+(g+2a)/(N+1)$ with $N+1\ge b+1-3a\ge 0.1g-w_Y+1$, forcing $w_Y\le 32$ (since $(w_Y-9)(0.1-w_Y/g)>1.6\ge(g+2a)/g$ on $[33,0.071g]$), and when $a\le 0.27g$ we have $N+1\ge 0.124g$ so $w_Y<23$.
\end{proof}

\section{Canonical relations and the middle Koszul differential}\label{sec:carpet}

\subsection{Normalized middle Koszul dimensions}\label{subsec:carpet-stmt}

Assume $g\ge 1000$ and suppose the Torelli lift of a Shimura curve has a nonempty interior sign-branch set $P$. Fix a branch $\mathfrak{b}\in P$, at which Corollary~\ref{cor:root} applies. On a general smooth fiber $X$, write $H:=H^0(X,K_X)$, and for linear subspaces $D_1,D_2\subset H$ denote by
\[
  Z_n(D_1,D_2):=\ker\left[\bigwedge^n D_1\tens D_2\longrightarrow\bigwedge^{n-1}D_1\tens H^0(X,2K_X)\right]
\]
the kernel of the first Koszul differential defined by multiplication of canonical forms, normalized by
\[
  z_n(D_1,D_2):=\frac{\dim Z_n(D_1,D_2)}{\binom{\dim D_1-1}{n}}.
\]
Let $V\subset H$ be the moving Hodge subspace of dimension $r=g-u$, put $t:=\min(u,2)$, and let $W\subset H$ be a general $(r+t)$-dimensional subspace containing $V$. Taking maxima over all integers $n$ in the middle window
\[
  -1\le 2n-(\dim D_1-1)\le 3,
\]
define $Q_W:=\max_n z_n(W,H)$, $Q_H:=\max_n z_n(V,H)$, $Q_V:=\max_n z_n(V,V)$, and $C_*:=\frac12(Q_H+3Q_V)$.

\begin{prop}\label{pr:carpet}
In the setting above, at least one of the following two rows provides simultaneous upper bounds:
\[
\begin{array}{ccc}
  u/g & Q_W/g & C_*/g \\ \hline
  0.030 & 0.092 & 0.205 \\
  0.066 & 0.088 & 0.185
\end{array}
\]
Furthermore, when $t<2$, the third entry of the applicable row also bounds $2\max(Q_W,Q_H)/g$.
\end{prop}

\subsection{First-order canonical quadrics and leaf Laurent constraints}\label{subsec:ribbon-leaves}

At the chosen sign branch $\mathfrak{b}$ with local disk coordinate $z$, let $Y$ be the hyperelliptic center and $n_0\ge 0$ the number of attached elliptic leaves, so $H_{\mathfrak{b}}=H_Y\oplus H_{\mathrm{leaves}}$ and $H_Y=H^0(Y,K_Y)=S_{d_Y}$ ($d_Y:=g-1-n_0$) in a hyperelliptic model $y_Y^2=F(X)$ with differentials $P(X)\,\dd X/y_Y$. Let $\ell=\ell_Y\in S_{d_Y-2}^\vee$ be the nonzero first-order unpointed class, and put
\[
  h_V:=\dim(V_{\mathfrak{b}}\cap H_{\mathrm{leaves}}), \quad V_Y:=\pr_Y(V_{\mathfrak{b}}), \quad \rho:=\codim_{H_Y}V_Y=u-n_0+h_V.
\]
Because $V_{\mathfrak{b}}=(\ker A)^\perp$, transposition identifies $\ker(A|_{H_Y\times H})$ with $V_Y^\perp\subset H_Y$, so the invariant $w_Y$ of Section~\ref{sec:op} satisfies
\begin{equation}\label{eq:weightY}
  w_Y = n_0+\rho = u+h_V.
\end{equation}

Modulo $z^2$, the stable nodes $xy=z^2$ remain unsmoothed, and separating their branches yields smooth marked first-order deformations of $Y$ and of the elliptic leaves over $\bC[z]/(z^2)$, onto which sections of $\omega_f$ restrict regularly (since an elliptic differential cannot have a single simple pole, and node residues are opposite). A quadratic relation in $\Sym^2 H$ lifting modulo $z^2$ projects on $H_Y$ into the canonical ribbon ideal (cf.\ \cite{BE}, \cite[Corollary~2.1.5]{PR})
\begin{equation}\label{eq:ribbonQnew}
  I(\ell) := (X_1-X_2)^2\Sym^2(\ker\ell) \subset \Sym^2 H_Y.
\end{equation}
Indeed, at $z=0$ the projected biform vanishes on the diagonal, hence equals $(X_1-X_2)^2 R(X_1,X_2)$ with $R\in\Sym^2 S_{d_Y-2}$. Representing $\ell$ by opposite Schiffer variations at ordinary conjugate pairs over finite points $v$ away from the flags, the invariant first-order exterior correction to $P(X)\,\dd X/y_Y$ is proportional to
\begin{equation}\label{eq:centralfirst}
  \sum_v\frac{c_v P(v)}{y_Y(v)}\,\frac{\dd X}{(X-v)^2}.
\end{equation}
Modifying the lifts of differentials or the relation's coefficients (including leaf components, which restrict to $0$ on $Y$ at $z=0$, or flag translations) adds only invariant bicanonical forms. In the product derivative, $(X_1-X_2)^2$ cancels $(X-v)^{-2}$, so the anti-invariant first-order obstruction is a nonzero multiple of $\sum_v c_v y_Y(v)^{-1}R(v,X)(\dd X)^2/y_Y$, proportional by residue duality to $(\ell\tens 1)R=0$; symmetry gives \eqref{eq:ribbonQnew}.

Now let $D_1\in\{V,W\}$, put $s:=\dim D_1$ and $N:=\binom{s-1}{n}$, and extend a general subspace $W_{\mathfrak{b}}\supset V_{\mathfrak{b}}$ at $\mathfrak{b}$ locally over the disk $\Spec\mathcal{R}$ ($\mathcal{R}=\bC\{z\}$, fraction field $K_0$). Intersecting the generic Koszul kernel $Z_\eta$ with the free $\mathcal{R}$-module $\mathcal{D}:=\bigwedge^n\mathcal{D}_1\tens\mathcal{D}_2$ yields a saturated submodule $\mathcal{Z}:=Z_\eta\cap\mathcal{D}$ such that $\mathcal{Z}/z\mathcal{Z}\hookrightarrow\mathcal{D}_{\mathfrak{b}}$ has dimension $\dim_{K_0}Z_\eta$. By \eqref{eq:ribbonQnew}, projecting the $\mathcal{D}_2$-slot onto $H_Y$ maps $\mathcal{Z}/z\mathcal{Z}$ into the space of Koszul cycles for $D_{1,\mathfrak{b}}\to H_Y$ with target $\Sym^2 H_Y/I(\ell)$ (and coefficients in $V_Y$ when $D_2=V$). We bound the kernel of this coefficient projection onto $H_Y$:

\begin{lem}\label{lem:leaf-kernel-cost}
The kernel in $\mathcal{Z}/z\mathcal{Z}$ of projecting the coefficient slot to $H_Y$, divided by $N=\binom{s-1}{n}$, has dimension at most
\begin{equation}\label{eq:leafcostV}
  n_0-0.499h_V \quad\text{for }Q_H, \qquad 0.501h_V \quad\text{for }Q_V,
\end{equation}
and, for a general choice of $W_{\mathfrak{b}}\supset V_{\mathfrak{b}}$, at most
\begin{equation}\label{eq:leafcostW}
  n_0\frac{\binom{s-3}{n}}{N} \le n_0\left(\frac14+\frac{1}{4(s-1)}\right) \quad\text{for }Q_W.
\end{equation}
\end{lem}

\begin{proof}
Up to $\det D_1$, a lifted cycle in $\mathcal{Z}$ with central coefficient in $H_{\mathrm{leaves}}$ corresponds to an $\mathcal{R}$-linear map $\Gamma_z:E_z^\vee\to\bigwedge^{s-n}D_{1,z}^\vee$ satisfying $\pi_z(v)\wedge\Gamma_z(v)=0$ on the full evaluation column $v$ and $\Gamma_0|_{H_Y^\vee}=0$, where $\pi_z:E_z^\vee\to D_{1,z}^\vee$ is restriction. At the $i$th stable node $xy=z^2$ ($x$ on $Y$, $y$ on leaf $i$), expand $v$ in the logarithmic dualizing frame $\dd x/x=-\dd y/y$ as
\[
  v=\sum_{j\ge 1}x^j A_j(z)-\sum_{j\ge 1}y^j B_j(z)
\]
(the constant term vanishes by separation), and set $a_i:=\pi_0 A_1(0)$, $b_i:=\pi_0 B_1(0)$. Both $a_i$ and $b_i$ are nonzero already on $V_{\mathfrak{b}}$ by the rank-one cross-period formula. Restricting to leaf $i$ at $z=0$ gives $b_i\wedge\Gamma_0(B_1(0))=0$; dividing the $x^0 y^0$-term of $\pi_z(v)\wedge\Gamma_z(v)=0$ (where $xy=z^2$) by $z^2$, reducing modulo $z$, and using $\Gamma_0(A_1(0))=0$ gives $a_i\wedge\Gamma_0(B_1(0))=0$ as well. Notice that any tensor in $\bigwedge^{s-n}D_{1,\mathfrak{b}}^\vee$ annihilated by $j_0$ linearly independent covectors lies in a subspace of dimension $\binom{s-j_0}{n}$.

For $D_1=V$, choose $h_V$ leaf evaluations spanning $(V_{\mathfrak{b}}\cap H_{\mathrm{leaves}})^\vee$: at each of these $h_V$ nodes, $a_i$ vanishes on $V_{\mathfrak{b}}\cap H_{\mathrm{leaves}}$ while $b_i$ does not, so $a_i,b_i$ are linearly independent on $V_{\mathfrak{b}}$ ($j_0=2$, ratio $\binom{s-2}{n}/N=(s-1-n)/(s-1)\le 0.501$), whereas at the remaining $n_0-h_V$ leaves (relevant only for $D_2=H$) $b_i\ne 0$ gives $j_0=1$ (ratio $1$), yielding \eqref{eq:leafcostV}.

For $D_1=W$, rescale $x,y$ by reciprocal units so that $x^2=X-\alpha_i$ at flag $i$. Then $A_2(0)=0$ and $\dot{A}_2(0)\in H_Y^\vee$, since the first variation on $Y$ of a leaf differential is holomorphic and hence has zero $x\,\dd x$ coefficient. Testing on $P=(X-\alpha_i)^2 R_0$ ($R_0\in S_{d_Y-2}$) annihilates $A_1(0),B_1(0)$ and makes the $x\,\dd x$ coefficient independent of the first-order coordinate choice by the order-four zero, while \eqref{eq:centralfirst} evaluates the $x\,\dd x$ coefficient $\dot{A}_2(0)$ to a nonzero multiple of $\ell(R_0)$, proving linear independence of $A_1(0),B_1(0),\dot{A}_2(0)$ in $E_{\mathfrak{b}}^\vee$. Since their span has rank $\ge 1$ on $V_{\mathfrak{b}}$, a general enlargement $W_{\mathfrak{b}}$ by $t=\min(2,u)$ directions keeps $\pi_0 A_1(0),\pi_0 B_1(0),\pi_0\dot{A}_2(0)$ linearly independent at every leaf ($j_0=3$). Substituting $y=z^2/x$ into $\pi_z(v)\wedge\Gamma_z(v)=0$, dividing the $x^1$-coefficient by $z^2$, and extracting the $z^1$-term of $\pi_z(A_2)\wedge\Gamma_z(B_1)+\pi_z(B_1)\wedge\Gamma_z(A_2)\equiv 0\pmod{z^2}$ via $A_2(0)=0$ and $\Gamma_0(\dot{A}_2(0))=0$ gives $\pi_0\dot{A}_2(0)\wedge\Gamma_0(B_1(0))=0$, proving \eqref{eq:leafcostW}.
\end{proof}

\subsection{The K3 carpet algebra and specialization to monomials}\label{subsec:carpet-alg}

Let $a_*:=a_Y>0$ be the minimal support degree of $\ell$ and $b_*:=d_Y-a_*\ge a_*$. Splitting the extension $0\to\cO(-d_Y)\to E_0\to\cO\to 0$ on $\bP^1$ classified by $\ell\in H^1(\bP^1,\cO(-d_Y))$ gives $E_0\simeq\cO(-a_*)\oplus\cO(-b_*)$, supplying coprime binary forms $A_*\in S_{a_*}$ and $B_*\in S_{b_*}$ generating the homogeneous annihilator of $\ell$, so $\ker\ell=A_* S_{b_*-2}+B_* S_{a_*-2}$. Following \cite[\S5]{RS}, for any $1\le a\le b$ with $a+b=d_Y$, consider inside $\bC[t,\xi,\eta,\epsilon]/(\epsilon^2)$ the standard graded algebra $C(a,b)$ generated in degree one by
\[
  X(P):=\xi(P+\epsilon P'), \qquad Y(Q):=\eta Q \qquad (P\in S_a,\; Q\in S_b).
\]
Its pure degree-two relations are the scroll quadrics in each group, while its mixed degree-two relations are precisely the biforms vanishing with their first derivative along the diagonal (i.e.\ divisible by $(X_1-X_2)^2$). Every linear form in $C(a,b)_1$ with nonzero reduction modulo $\epsilon$ is a nonzerodivisor. Under $(P,Q)\mapsto B_0 P+A_0 Q$ (for coprime $A_0\in S_a,B_0\in S_b$), the kernel is spanned by the regular linear form $l:=X(A_0)-Y(B_0)$, and the quotient $(C(a,b)/(l))_{\le 2}$ has degree-one space $S_{d_Y}=H_Y$ and degree-two relations \eqref{eq:ribbonQnew} with $\ell$ replaced by $\ell_0$ defined up to scalar by
\[
  \ker\ell_0=A_0 S_{b-2}\oplus B_0 S_{a-2}\subset S_{d_Y-2}.
\]
Indeed, coprimality makes this a hyperplane, and dividing by $(X_1-X_2)^2$ gives the symmetric squares of the two summands and their mixed product. Taking $(A_0,B_0)=(A_*,B_*)$ recovers $\ell$. Killing a regular linear form preserves the linear Koszul strand. In a sum of $a$ distinct point-evaluations with nonzero weights, let the last $a-a_0$ weights tend to zero ($1\le a_0\le a$). By interpolation the pairing on $S_{a-1}\times S_{d_Y-a-1}$ drops in rank from $a$ to $a_0$, while $\dim\Sym^2(\ker\ell_0)$ stays constant, giving by upper semicontinuity
\begin{equation}\label{eq:balancenew}
  B_p(a,d_Y-a) \le B_p(a_0,d_Y-a_0)
\end{equation}
for the linear Betti numbers $B_p(a,b)$ of $C(a,b)$.

To lift projected cycles from $H_Y=C_1/\langle l\rangle$ ($C:=C(a_*,b_*)$, $l:=X(A_*)-Y(B_*)$) to $C_1$, split $D_{1,\mathfrak{b}}=D_Y\oplus K_{\mathrm{ext}}$ into its image $D_Y\subset H_Y$ and kernel $K_{\mathrm{ext}}$ (of dimension $h_0$), let $D'_Y\subset C_1$ be the full preimage of $D_Y$, and set $P:=D'_Y\oplus K_{\mathrm{ext}}$ with $K_{\mathrm{ext}}$ acting by zero in the Koszul differential, so $P/\langle l\rangle=D_{1,\mathfrak{b}}$. Choosing a linear section of $P\to D_{1,\mathfrak{b}}$ and lifting the coefficient slot into $C_1$ (into $D'_Y$ when $D_2=V$), any projected cycle lifts to $\alpha\in\bigwedge^n P\tens C_1$ satisfying $\partial\alpha=l\beta$; regularity of $l$ gives $\partial\beta=0$, so $\alpha-l\wedge\beta$ is an upstairs Koszul cycle lifting the given cycle (and lying in $\ker\bigl(\bigwedge^n P\tens C_1\to\bigwedge^n(P/\langle l\rangle)\tens(C_1/D'_Y)\bigr)$ when $D_2=V$). Because the boundaries $\partial(l\wedge\bigwedge^n D_{1,\mathfrak{b}})$ map to zero downstairs and form an $\binom{s}{n}$-dimensional subspace of the kernel upstairs (any residual kernel element $l\wedge\eta$ with $\eta$ in the chosen splitting satisfies $l\eta=0$, hence $\eta=0$), the upstairs cycle space dimension exceeds the downstairs projected cycle dimension by at least
\begin{equation}\label{eq:liftbound}
  \binom{s}{n}.
\end{equation}

Before specializing, record a refined metric bound coupling $a_*$ to the first-group codimension of $V':=(\pr_{C_1\to H_Y})^{-1}(V_Y)\subset C_1$. Placing $\infty$ outside $\Supp A_*$ and the flags, set
\[
  S:=A_* S_{b_*}\oplus H_{\mathrm{leaves}}, \qquad S':=A_* S_{b_*-1}\oplus H_{\mathrm{leaves}}, \qquad i:=\codim_{H_{\mathfrak{b}}}(V_{\mathfrak{b}}+S).
\]
Since $P_0\mapsto B_* P_0\bmod A_* S_{b_*}$ surjects $S_{a_*}$ onto $S_{d_Y}/A_* S_{b_*}$ with kernel $\langle A_*\rangle\subset\pr_1(V')$ (as $l\in V'$), $i$ equals the codimension of $\pr_1(V')$ in $S_{a_*}$. Extending multiplication by $X$ via flag values on the leaves gives $X S'\subset S$ with zero displacement $B_X|_{S'\times S'}=0$ by \eqref{eq:divdiff} (as $A_*(X_1)A_*(X_2)$ factors out). Imposing $v\in S'$, $Xv\in V_{\mathfrak{b}}$, and $J(Xv)\in S'$ inside $V_{\mathfrak{b}}^J$ costs at most $2(a_*+1-i)+2(u-i)+2(a_*+1-i)$ real conditions and forces $v=0$ just as in Lemma~\ref{lem:signmetric}, yielding
\begin{equation}\label{eq:compensate}
  4a_* \ge g-3u-4+6i.
\end{equation}

Now put $a:=\min(a_*,\lfloor 0.30g\rfloor)$ and $b:=d_Y-a$. If $a<a_*$, embedding $\cO(a)\hookrightarrow\cO(a_*)\oplus\cO(b_*)$ by coprime forms with quotient $\cO(b)$ and scaling the extension class degenerates $\cO(a_*)\oplus\cO(b_*)$ flatly to $\cO(a)\oplus\cO(b)$; carrying $(V',\langle l\rangle)$ to the limit in the relative flag variety preserves all intrinsic rank-two bundle carpet quadrics (value in $\Sym^2\mathcal E$ and Wronskian in $\det\mathcal E\tens\Omega^1_{\bP^1}$ for the varying positive bundle $\mathcal E$) and can only increase the dimension of the closed upstairs cycle space. Indeed, on $\sum s_i\odot t_i$ of zero value the Wronskian $\sum(\dd s_i\wedge t_i+\dd t_i\wedge s_i)$ is intrinsic, since the derivatives of a change of frame contribute zero. Next, scaling the second summand $S_b$ to zero degenerates $V'$ to $\pr_1(V')\oplus(V'\cap S_b)$, and centering an affine coordinate at a joint ordinary (non-Wronskian) point of both linear series and scaling $t\to 0$ degenerates the series to initial monomial spaces
\[
  S_A\oplus S_B, \qquad A:=a-i,\quad B:=b-j,\quad i+j=\rho
\]
(where $i$ coincides with \eqref{eq:compensate} whenever $a=a_*$, and $A,B\ge 2$ in all cases since $u\le 0.066g$). For $W$, a general $t$-dimensional enlargement of $V_{\mathfrak{b}}$ projects to a general $\tau$-dimensional enlargement of $V_Y$ ($\tau:=\min(t,\rho)$, leaving kernel dimension $h_0=h_V+t-\tau$); by openness of rank bounds in relative Grassmannians backwards through the degenerations, we may choose these $\tau$ extra directions \emph{at the monomial limit}, namely adjoining $t^{b-1},t^b$ to the second group when $j\ge 2$ (and filling $S_b$ plus the lowest missing powers of $S_a$ when $j<2$). The subtraction in \eqref{eq:liftbound} is made once before specialization.

\subsection{Two cycle projections and Wronskian Koszul modules}\label{subsec:carpet-projections}

We treat $V$ (initially restricting coefficients to $S_A\oplus S_B$) and $W$ (with full coefficients $S_a\oplus S_b$) in parallel. Write the specialized exterior space as
\[
  P=S_L\oplus P_Y\oplus K_{\mathrm{ext}}, \qquad P_Y\subset S_M, \qquad d:=\dim P-2=s-1,
\]
where $(L,M,P_Y,h_0)=(A,B,S_B,h_V)$ for $V$, and $(a-i',b,P_Y,h_V+t-\tau)$ with $i':=\min(i,\rho-\tau)$ for $W$. Letting $\nu$ count the missing monomials of $S_M\setminus P_Y$ ($\nu=0$ for $V$ and $\nu=(j-2)_+$ for $W$), we have $d=L+M-\nu+h_0\ge 0.933g$, $N=\binom{d}{n}$, $v:=2n-d\in[-1,3]$, and $r_0:=(d-n)/d$.

Denote by $u(x),w(x)$ the monomial evaluation rows on $S_L$ and $P_Y$ (zero on $K_{\mathrm{ext}}$). Factoring out double roots on $S_L$ and consecutive exponent-gap binomials on $P_Y$ splits the jet-evaluation kernel bundle $N_1:=\ker(u,u',w)$ on $\bP^1$ as
\begin{equation}\label{eq:splitcarpet14}
  N_1 \simeq \cO(-2)^{L-1}\oplus\cO(-1)^{M-\nu-1}\oplus\cO(-1-\nu)\oplus\cO^{h_0}.
\end{equation}
Any upstairs cycle is a pair $(X(x),Y(x))$ of $\bigwedge^n P$-valued polynomials of degrees at most $(L+\delta,M)$ ($\delta=0$ for $V$, $\delta=i'$ for $W$) satisfying the four contraction equations
\begin{equation}\label{eq:4eq}
  \iota_u X=0, \qquad \iota_w Y=0, \qquad \iota_u Y+\iota_w X=0, \qquad \iota_{u'}Y+\iota_w X'=0.
\end{equation}
Projecting $(X,Y)\mapsto X$ has kernel $\{Y : \iota_w Y=\iota_u Y=\iota_{u'}Y=0\}$ of dimension $h^0(\bP^1,(\bigwedge^n N_1)(M))$. On its image, differentiating $\iota_u X=0$ and combining with \eqref{eq:4eq} shows that $R_X:=\iota_{u'}X'$ is annihilated by $u,u',w$ and has affine degree $\le 2L+\delta-3$ (the degree-$(2L+\delta-2)$ term vanishes by the leading term of $\iota_u X=0$), hence defines a global section of $(\bigwedge^{n-1}N_1)(2L+\delta-3)$---and when $\delta=0$ ($D_1=V$), substituting $x=1/z$ cancels the $z^L$-derivatives via $\iota_u X=\iota_{u'}X+\iota_u X'=0$ and gains an extra vanish at $\infty$, landing in $(\bigwedge^{n-1}N_1)(2L-4)$.

Next we bound $\ker(X\mapsto R_X)$. First consider $\deg X\le L$ satisfying $\iota_u X=\iota_{u'}X'=0$. Fixing an exterior basis monomial of degree $n-h$ in $P_Y\oplus K_{\mathrm{ext}}$ leaves $h$ exterior slots in $S_L$: for $0\le h\le L$, representing the alternating polynomial $X(x,z_1,\dots,z_h)$ via $\iota_u X=0$ as $\Vand(x,z_1,\dots,z_h)R(x,z_1,\dots,z_h)$ (with $R$ symmetric in $z_1,\dots,z_h$ of degree $\le D:=L-h$ in each variable) turns $\iota_{u'}X'=0$ into $(\partial_x-\partial_{z_1})R|_{z_1=x}=0$ for $h\ge1$ (no condition for $h=0$). Fully symmetric polynomials $R$ form a subspace of dimension $\binom{L+1}{h+1}$, while for $D\ge 2$ and $h\ge 1$ the quotient modulo fully symmetric tensors is dual to the degree-$(h-1)$ Wronskian Koszul module $\ker(E_0\tens\Sym^h E_0\to\Sym^{h+1}E_0)/\im(K_0\tens\Sym^{h-1}E_0)$ where $E_0=S_D^\vee$ ($\dim E_0=m_0:=D+1$) and $K_0\subset\bigwedge^2 E_0$ ($\dim K_0=2m_0-3$, no decomposable tensors in $K_0^\perp$) is dual to the surjective Wronskian $(f,g)\mapsto f'g-fg'\in S_{2D-2}$. By \cite[Theorems~1.3--1.4]{AF} (proved directly in Lemma~\ref{lem:flag-koszul} below), the solution dimension for fixed $h\le L$ is
\begin{equation}\label{eq:Tnew14}
  \binom{L+1}{h+1}+\kappa_L(h), \qquad \kappa_L(h):=\binom{L-1}{h-1}\frac{(L-h-1)(L-2h-1)_+}{h+1}.
\end{equation}
Weighting by $\binom{d+1-L}{n-h}$ and summing over $h$, the $\binom{L+1}{h+1}$-terms sum to at most $\binom{d+2}{n+1}$, which after subtracting \eqref{eq:liftbound} leaves at most $\binom{d+1}{n+1}\le 2N$. Since $\kappa_L(h)\le\binom{L-1}{h}(L-1-2h)_+$, the $\kappa_L(h)$-terms divided by $N=\binom{d}{n}$ are bounded by $\mathbb{E}[(L-1-2I)_+]$ for a hypergeometric count $I$ of $n$ draws without replacement from $d$ items with $L-1\le d/3$ marked; here $\mathbb{E}[L-1-2I]=-v(L-1)/d\le 1/3$ and $\operatorname{Var}(L-1-2I)\le 2d^2/(9(d-1))\le 0.224g$, so $\mathbb{E}[Z_+]=\frac12(\mathbb{E}Z+\mathbb{E}|Z|)$ gives
\begin{equation}\label{eq:ks14}
  \frac{1}{N}\sum_{h=0}^L\binom{d+1-L}{n-h}\kappa_L(h) \le \frac{1/3+\sqrt{0.224g+1/9}}{2} \le 0.17+0.238\sqrt{g}.
\end{equation}
When $\delta=i'>0$ (the case $W$), filtering additional solutions with $\deg X=L+h$ ($1\le h\le i'$) shows that the leading tensor $U:=X_{L+h}$ is killed by the four linearly independent rows $u_L,u_{L-1},w_b,w_{b-1}$ (from $\iota_{u_L}U=0$, the $2\times 2$ nonsingular system $\iota_{u_L}X_{L+h-1}+\iota_{u_{L-1}}U=0$ and $L(L+h-1)\iota_{u_L}X_{L+h-1}+(L-1)(L+h)\iota_{u_{L-1}}U=0$, $\iota_{w_b}U=0$, and subtracting $L+h-1$ times the mixed value from $x$ times the mixed derivative at degree $L+b+h-1$), costing at most
\begin{equation}\label{eq:Xextra14}
  i'\frac{\binom{d-2}{n}}{N} \le \left(\frac14+\frac{1}{4d}\right)i'.
\end{equation}

\subsection{Split-bundle section counts, moving coefficients, and proof of Proposition~\ref{pr:carpet}}\label{subsec:carpet-proof}

Set
\[
\begin{gathered}
  D:=\frac{g-1-3a}{2}\ge 0.0495g, \qquad D_Y^0:=D-\frac{n_0}{2}=\frac{b-2a}{2}, \\
  D':=\frac{B-2A}{2}=D_Y^0-\frac{\rho}{2}+\frac{3i}{2},
\end{gathered}
\]
so $D_Y^0,D'\ge D-w_Y/2\ge 0.0165g$. In \eqref{eq:splitcarpet14}, the average negated splitting degree is $M_1:=(2L-2+M)/(d-1)=1+(L-1+\nu-h_0)/(d-1)\in[1,1.4]$ (using \eqref{eq:compensate}). For $W$, the normalized section counts $N^{-1}h^0((\bigwedge^n N_1)(b))$ and $N^{-1}h^0((\bigwedge^{n-1}N_1)(2L+i'-3))$ equal $r_0$ and $1-r_0$ times expected positive parts whose unclipped means are $b+1-nM_1=D_Y^0+i'+2-\frac12(v+1)M_1\le D_Y^0+i'+2$ and $2L+i'-2-(n-1)M_1=-D_Y^0-1-\frac12(v-1)M_1\le -D_Y^0+0.4$ (and for $V$, bounded by $D'+2$ and $-D'$ thanks to the $2L-4$ twist). Bounding the population variance about $-1$ gives sample variances $\le \frac{d-1}{4(d-2)}(L-1+h_0+\nu^2)\le 0.092g+0.251\nu^2$, and applying $\mathbb{E}[(\mu+Z)_+]\le\mu_++\mathbb{E}[Z^2]/(4|\mu|)$ ($\mu\ne 0$, $\mathbb{E}Z=0$) at comparison means $(D_Y^0+i',-D_Y^0)$ (shifting $r_0$ to $1/2$ at cost $\le(D_Y^0+i')/(2d)\le 0.143$) and $(D',-D')$ (shift cost $\le 1/4$) yields:
\begin{equation}\label{eq:QW14}
  Q_W \le \frac{D}{2}+0.75i+0.238\sqrt{g}+3.54+\frac{0.092g+0.251j^2}{4D_Y^0}
\end{equation}
(adding \eqref{eq:leafcostW}, \eqref{eq:ks14}, \eqref{eq:Xextra14}, and $2$ from boundaries, where $+n_0/4$ cancels $-n_0/4$ in $D_Y^0/2$), and for $V$ with coefficients in $S_A\oplus S_B$:
\begin{equation}\label{eq:VE14}
  \frac{D'}{2}+E, \qquad E:=0.238\sqrt{g}+3.43+\frac{0.092g}{4D'}.
\end{equation}

Finally, for $D_1=V$, filtering the $\rho=i+j$ coefficient degrees outside $S_A\oplus S_B$ by $(\deg X\le A+h,\deg Y\le B+h)$ for $h=1,\dots,\max(i,j)$ shows via \eqref{eq:4eq} that each leading pair $(X_*,Y_*)$ satisfies $\iota_{u_*}X_*=\iota_{w_*}Y_*=0$ and $\iota_{u_*}Y_*+\iota_{w_*}X_*=A\iota_{u_*}Y_*+(A+h)\iota_{w_*}X_*=0$, killing both $u_*$ and $w_*$ (cost $\binom{d}{n}$ per extra coefficient for $D_2=H$, and $\binom{d-1}{n-1}$ per extra coefficient for $D_2=V$ by exterior divisibility by the limiting line of $l$); moreover, for $h>j+1$ (where $Y_*=0$, and symmetrically for $h>i+1$ where $X_*=0$), the next mixed level kills $\iota_{w_{B-1}}X_*=0$ as well, dropping the cost for $(|i-j|-1)_+=:P_*$ coefficients to $\binom{d-1}{n}$ (respectively $\binom{d-2}{n-1}$). Using $0.499\le n/d\le 0.502$, $n(n-1)/(d(d-1))\ge 0.249$, and adding \eqref{eq:leafcostV} and \eqref{eq:VE14} gives
\begin{align}
  Q_H &\le \tfrac12 D_Y^0+0.75i+0.750\rho-0.499P_*+E+n_0-0.499h_V, \notag\\
  Q_V &\le \tfrac12 D_Y^0+0.75i+0.252\rho-0.249P_*+E+0.501h_V, \notag\\
  C_* &\le D+1.5i+0.753\rho+0.502h_V-0.623P_*+2E \notag\\
      &\le D+1.63w_Y+0.623+2E.\label{eq:coef14}
\end{align}

\begin{proof}[Proof of Proposition~\ref{pr:carpet}]
We split into the three regimes of Corollary~\ref{cor:root} for $g\ge 1000$ (so $g^{-1/2}\le 0.03163$). Using \eqref{eq:compensate}, namely $\tfrac12 D+0.75i\le\tfrac{1}{16}g+\tfrac{9}{16}u+\tfrac12$, together with $\rho+h_V\le w_Y$ in the penultimate line of \eqref{eq:coef14} gives $C_*\le g/8+9u/8+1+0.753w_Y+2E$ when $a_*\le 0.27g$. Using $0.251j^2/(4D_Y^0)\le 0.252j$ (so $0.75i+0.252j\le 0.75w_Y$) on the remaining two regimes, direct evaluation of \eqref{eq:QW14} and \eqref{eq:coef14} yields:
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{c|c|c|c|c|c}
  \text{Regime} & w_Y/g\le & D/g\ge & \min(D',D_Y^0)/g\ge & Q_W/g\le & C_*/g\le \\ \hline
  a_*\le 0.27g & 0.030 & 0.0945 & 0.0795 & 0.092 & 0.205 \\
  0.27g<a_*\le 0.30g & 0.032 & 0.0495 & 0.0335 & 0.084 & 0.172 \\
  a_*>0.30g & 0.066 & 0.0495 & 0.0165 & 0.088 & 0.184
\end{array}
\]
Both the second and third regimes are dominated by the second row of Proposition~\ref{pr:carpet}, while the first regime gives the first row. Finally, if $t<2$, then $\rho\le u\le 1$, $i\le 1$, and $h_V\ge n_0-1$, so the $Q_H$-inequality in \eqref{eq:coef14} gives $Q_H<0.084g$, making $2\max(Q_W,Q_H)/g$ bounded by $0.184$ in all regimes.
\end{proof}

\subsection{Direct verification of the Wronskian Koszul module dimension}\label{ss:afcheck}

For completeness we include the short characteristic-zero flag-variety proof of the Koszul-module formula from \cite[Theorems~1.3--1.4]{AF} used in \eqref{eq:Tnew14}.

\begin{lem}[{cf.\ \cite[Theorems~1.3--1.4]{AF}}]\label{lem:flag-koszul}
Let $E$ be a complex vector space of dimension $m\ge 3$, and let $K\subset\bigwedge^2 E$ be a $(2m-3)$-dimensional subspace such that $K^\perp\subset\bigwedge^2 E^\vee$ contains no nonzero decomposable two-form. Then the natural map
\begin{equation}\label{eq:flagproof}
  K\tens\Sym^q E \longrightarrow \ker\bigl(E\tens\Sym^{q+1}E\to\Sym^{q+2}E\bigr)
\end{equation}
is injective for $0\le q\le m-3$, an isomorphism at $q=m-3$, and surjective for $q\ge m-3$; hence for all $q\ge 0$ its cokernel has dimension $\binom{m+q-1}{q}\frac{(m-2)(m-q-3)_+}{q+2}$.
\end{lem}

\begin{proof}
On the projective space of lines $\bP(E^\vee)$ with tautological quotient $Q:=E^\vee/\cO(-1)$, consider the flag variety $\bP(Q)\to\bP(E^\vee)$ of two-planes with hyperplane classes $x$ (from $\bP(E^\vee)$) and $y$ (relative). Because $K^\perp$ contains no nonzero decomposable tensor, $K$ base-point-freely generates $\cO_{\bP(Q)}(x+y)$. Twisting the resulting exact Koszul complex on $\bP(Q)$ by $\cO((m-2)x+y)$ gives $j$th term $\bigwedge^j K\tens\cO((m-2-j)x+(1-j)y)$. Along the $\bP^{m-2}$-fibers of $\bP(Q)\to\bP(E^\vee)$, all relative cohomology vanishes for $2\le j\le m-1$, while for $j=m+l$ ($0\le l\le m-3$) relative Serre duality gives the sole higher direct image
\[
  R^{m-2}\pi_*\cO((m-2-j)x+(1-j)y)\simeq\Sym^l Q(-l-1)\tens\det(E^\vee),
\]
which is acyclic on $\bP(E^\vee)$ via $0\to\Sym^{l-1}E^\vee\tens\cO(-l-2)\to\Sym^l E^\vee\tens\cO(-l-1)\to\Sym^l Q(-l-1)\to 0$ (omitting the $\Sym^{l-1}$ term for $l=0$). Hence global sections of the $j=1$ and $j=0$ terms are isomorphic, which via the dual Euler sequence for $Q^\vee(m-2)$ is precisely \eqref{eq:flagproof} at $q=m-3$. Multiplying any putative kernel element in degree $q<m-3$ by linear forms proves injectivity for $q\le m-3$, and degree-zero generation of the Koszul syzygy module proves surjectivity for $q\ge m-3$; subtracting dimensions gives the stated formula.
\end{proof}

\section{The global degree comparison}\label{sec:global}

\subsection{Statement and logarithmic Miyaoka--Yau inequality}\label{subsec:global-bmy}

\begin{prop}\label{pr:high}
For $g\ge 1000$, the Torelli lift of a Shimura curve as in Section~\ref{sec:setup} has no interior sign branches ($P=\varnothing$).
\end{prop}

Assume for contradiction that $P\ne\varnothing$, fix one branch to select a bounding row $(U,Q,C)$ in Proposition~\ref{pr:carpet}, and apply Corollary~\ref{cor:root} at every branch in $P$. Put $K:=K_{S/B}$, $R:=|P|$, let $U_{\mathrm{int}}$ be the set of unramified singular interior fibers, let $\delta_b$ be the node count of $S_b$ on the regular semistable model ($\delta:=\sum_b\delta_b$), and let $n_b+1$ and $e_b$ denote the numbers of positive-genus and elliptic components of $S_b$. For $b\in U_{\mathrm{int}}$ one has $\delta_b=n_b$; for $b\in P$ the rational components $C'$ of $S_b$ are pairwise disjoint and bipartite against the positive components, so their valences $v_{C'}$ satisfy $n_b=\sum_{C'}(v_{C'}-1)$ and $\delta_b=\sum_{C'}v_{C'}\le 2n_b$. Define
\[
  \sigma_b :=
  \begin{cases}
    3n_b-\min(e_b,n_b) & \text{if }b\in U_{\mathrm{int}},\\
    2n_b & \text{if }b\in P.
  \end{cases}
\]

\begin{lem}\label{lem:log-bmy}
On the regular relatively minimal semistable surface $f:S\to B$, one has
\begin{equation}\label{eq:globalbmy}
  12rh-\delta = K^2 \le (2g-2)(2h+R)+\sum_{b\in P\cup U_{\mathrm{int}}}\sigma_b.
\end{equation}
\end{lem}

\begin{proof}
Form the reduced nodal divisor $D_{\log}$ consisting of all full cusp fibers over $\Sigma$, all rational components in fibers over $P$, and all elliptic components in fibers over $U_{\mathrm{int}}$. Since $K$ is nef, $K\cdot f^*K_B>0$, and $g(B)\ge 2$, $K_S=K+f^*K_B$ is nef and big, so $(S,D_{\log})$ is log canonical of log general type. At each node, including a self-node, the multiplicity and number of analytic branches are both two. Applying Langer's logarithmic Miyaoka--Yau inequality \cite[Theorem~0.3]{Lan} gives $(K_S+D_{\log})^2\le 3(c_2(S)-\chi_{\mathrm{top}}(D_{\log}))$. Using $3c_2(S)-K_S^2=(2g-2)\deg K_B+3\delta-K^2$, each connected component $D'$ of $D_{\log}$ subtracts $3\chi_{\mathrm{top}}(D')+2K_S D'+(D')^2$: a full cusp fiber subtracts $3\delta_b-(2g-2)$; a rational component over $P$ of valence $v$ subtracts $3\cdot 2+2(v-2)-v=v+2$, leaving $3\delta_b-\sum(v+2)=2n_b=\sigma_b$; and the elliptic components over $b\in U_{\mathrm{int}}$ subtract the number of tree edges incident to elliptic vertices, which is at least $\min(e_b,n_b)$. Substituting $\deg K_B(\Sigma)=2h+R$ from \eqref{eq:hodgebase} and $K^2=12rh-\delta$ yields \eqref{eq:globalbmy}.
\end{proof}

\subsection{Choice of the enlarged Hodge subsystem}\label{subsec:choose-W}

Put $t:=\min(2,u)$ and $\varepsilon:=g^{-2}$. Passing to a finite cover of $B$ unramified over all singular fibers, all points of $P$, and one chosen general smooth fiber (retaining the pulled-back numerical inequality \eqref{eq:globalbmy} without needing the extra Hurwitz ramification over smooth points, and suppressing primes on scaled invariants), we choose a rank-$t$ subbundle $F\subset\cU$ satisfying
\[
  -\varepsilon h\le\deg F\le 0, \qquad \mu_{\min}(F)\ge -\varepsilon h \quad (t>0),
\]
whose fiber values at those prescribed points meet all open genericity requirements of Proposition~\ref{pr:carpet}, Lemma~\ref{lem:leaf-kernel-cost}, and the nodal evaluations below. Indeed, for $u\le 2$ take $F=\cU$; for $u>2$, on the Grassmann bundle $\pi_{\Gr}:\Gr(t,\cU)\to B$ of fiber dimension $m'=t(u-t)$ with tautological bundle $F_0$, the Pl\"ucker class $\xi:=-c_1(\det F_0)$ is nef (as $\cU$ is unitary flat, so $\xi^{m'+1}=0$) and relatively ample, so intersecting $m'$ general very ample divisors in a high multiple of $\xi+\eta[\text{fiber}]$ ($0<\eta\ll\varepsilon/m'$) produces via Bertini's theorem a smooth irreducible multisection \'etale over the prescribed points, missing all proper bad loci there, and pulling back to a subbundle $F$ with $\deg F/\deg(\text{cover})=-m'\eta\in[-\varepsilon h,0]$ (with $\mu_{\min}(F)\ge\deg F$ since every subbundle of a unitary flat bundle has degree $\le 0$).

Set $W:=V\oplus F\subset E=f_*\omega_f$ of rank $s:=r+t$; by genericity $W$ is base-point-free on the general fiber, giving an exact evaluation sequence on $S$:
\begin{equation}\label{eq:evalnew}
  0 \longrightarrow M \longrightarrow f^*W \longrightarrow \mathcal{I}_Z L \longrightarrow 0, \qquad L:=K-D, \qquad Q:=M^\vee,
\end{equation}
where $D$ is an effective vertical divisor, $Z\subset S$ is finite, and $M$ is locally free of rank $m:=s-1$. Recall that on $V$, every positive-component flag evaluation is nonzero by the rank-one cross-period formula. By our open choice of $F$:
\begin{itemize}
\item At $b\in U_{\mathrm{int}}$, the two flag evaluations at each node are linearly independent on $W_b$ (and on a nonhyperelliptic star, jointly independent with the central first jet at each node), with no base points away from the nodes; in nodal coordinates $xy=s_0$, the two leading terms in $\dd x/x$ generate $(x,y)$, giving $D_b=0$ and $\operatorname{length}(Z_b)=n_b$.
\item At a smooth fiber $b\in P$, a general $F_b$ removes the finitely many base points of $V_b$. At a singular fiber $b\in P$, full evaluation $f^*E\to\omega_f$ already vanishes once along every rational component $C'$. Indeed, in the dualizing frame at $xy=z$ with $C'=\{x=0\}$ the evaluation is $x(h(x)+yG)$, giving value $h(0)$ after division by $x$ and principal part $-h(0)\,\dd y/y^2$ on $C'$ after division by $z$, with zero residue by separation. As the neighboring components supply these values independently, removing the fixed divisor yields on $C'$ the base-point-free series of zero-residue double-pole differentials in $K_{C'}+2\sum\text{flags}$, and on each positive component its canonical series. Our general $F_b$ removes all remaining finite base points after dividing out $D_b=\sum C'$, giving $Z_b=\varnothing$ across $P$.
\end{itemize}

\subsection{Upper bound via Grothendieck--Riemann--Roch}\label{subsec:grr-upper}

Set
\[
\begin{gathered}
  m:=s-1,\qquad k:=\lfloor m/2\rfloor,\qquad p:=m-k,\qquad N:=\binom{m}{k},\\
  c:=\frac{k}{m},\qquad \beta:=\frac{kp}{m(m-1)},\qquad \gamma:=\beta-\frac{c}{2}\ge 0.
\end{gathered}
\]
Put $\cV_j:=\bigwedge^j Q$, and on the generic fiber $X$ write $q_j:=h^0(X,\cV_j|_X)/N$. Exterior duality in \eqref{eq:evalnew} identifies $H^0(X,\cV_j|_X)$ up to $\det W_X$ with $Z_{m-j}(W_X,H_X)$, so Proposition~\ref{pr:carpet}, upper semicontinuity, and Riemann--Roch give
\begin{equation}\label{eq:qsmallnew}
  q_k,\; q_p \le Q_W, \qquad q_p-q_k=(1-2c)(g-1).
\end{equation}
Writing $w:=\deg W\in[(r-\varepsilon)h,rh]$, $W_1:=f^*c_1(W)$, and $T_b:=\operatorname{length}_b\tors(R^1f_*\cV_k)$, we obtain from \eqref{eq:evalnew} that $c_1(Q)=L-W_1$, $c_2(Q)=L^2-L W_1-\operatorname{length}(Z)$, $c_1(\cV_k)/N=c(L-W_1)$, and $\ch_2(\cV_k)/N=-\gamma L^2+(\beta-c)L W_1+\beta\operatorname{length}(Z)$. Applying surface Riemann--Roch $\deg Rf_*G=N rh+\ch_2(G)-\frac12 K c_1(G)$ ($\rk G=N$) with $K^2=12rh-\delta$ gives
\[
  \frac{\deg Rf_*\cV_k}{N} = (1-12\beta)rh+\gamma(2g-2)w+\sum_b J_b,
\]
where $J_b:=\beta(\delta_b+\operatorname{length}Z_b)+\gamma(2K D_b-D_b^2)+\frac{c}{2}K D_b$ satisfies $J_b\ge\beta\delta_b$ at cusps (by nefness of $K$ and $D_b^2\le 0$), $J_b=2\beta n_b$ for $b\in U_{\mathrm{int}}$, and $J_b=(4\beta-c)n_b$ for $b\in P$ (since $D_b^2=-\delta_b$ and $K D_b=2n_b-\delta_b$).

By relative Serre duality, $(R^1f_*\cV_k)/\tors$ is dual to $f_*(\cV_p(D))\tens\det W$. Furthermore, taking determinants in \eqref{eq:evalnew} gives $\cV_j(D)\simeq\bigwedge^{m-j}M\tens\omega_f\tens f^*(\det W)^\vee\hookrightarrow f^*\bigwedge^{j+1}W^\vee\tens\omega_f$, whence for $j\in\{k,p\}$,
\[
  f_*\cV_j \hookrightarrow f_*(\cV_j(D)) \hookrightarrow \bigwedge^{j+1}W^\vee\tens E.
\]
Filtering $\bigwedge^{j+1}W^\vee\simeq\bigwedge^n W\tens(\det W)^\vee$ ($n:=m-j$) by subbundles using at most $l\in\{0,\dots,t\}$ exterior factors from $F$ (i.e.\ $i\ge t-l$ factors from $F^\vee$, with $\bigwedge^iF^\vee\simeq\bigwedge^{t-i}F\tens(\det F)^{-1}\subset\bigwedge^{t-i}\cU\tens(\det F)^{-1}$ of maximal slope $\le\varepsilon h$, while $V^\vee$ has slope $-h$), let $N c_{j,l}$ be the graded ranks of the source sheaf ($\sum_{l=0}^t c_{j,l}=q_j$), and inside each graded piece let $N a_{j,l}\le N c_{j,l}$ be the rank intersecting the $V$-coefficient summand of $E=V\oplus\cU$ (slope $h$, with quotient in $\cU$ of slope $0$). Semistability of unitary bundles bounds the degree of each source ($f_*\cV_k$ or $f_*(\cV_p(D))$) by $Nh\bigl[(-j+\varepsilon)q_j+\sum_{l=0}^t\bigl((t-l-1)c_{j,l}+a_{j,l}\bigr)\bigr]$, while isolating the $\bigwedge^l F$-leading Koszul component on the generic fiber gives
\begin{equation}\label{eq:sharpslope}
  N c_{j,l}\le\binom{t}{l}\dim Z_{n-l}(V,H), \qquad N a_{j,l}\le\binom{t}{l}\dim Z_{n-l}(V,V).
\end{equation}

Setting $\mathcal{T}:=\sum_b(T_b/N+J_b)$ and substituting these degree bounds into $\deg Rf_*\cV_k=\deg f_*\cV_k+\deg f_*(\cV_p(D))+N q_p w-\sum_b T_b$ via \eqref{eq:qsmallnew} and $k(1-2c)-2m\gamma=-2\beta$ yields
\[
  \frac{\mathcal{T}}{h}+q_p \le (12\beta-1)r+\bigl(-2\beta+2\gamma(t-1+\varepsilon)\bigr)(g-1)+\varepsilon(q_k+q_p)+\mathcal{C},
\]
where $\mathcal{C}:=(2-t)q_p+\sum_j\sum_{l=0}^t\bigl((t-l-1)c_{j,l}+a_{j,l}\bigr)$, all sums over $j$ counting $k,p$ with multiplicity, one term for each direct image even when $k=p$. By \eqref{eq:sharpslope} and Proposition~\ref{pr:carpet}, $\mathcal{C}/g$ is bounded by $C$ (the third entry of our chosen row in Proposition~\ref{pr:carpet}): for $t=0$, $\mathcal{C}\le 2q_p\le 2Q_W$; for $t=1$, $\mathcal{C}\le q_p+\sum_j c_{j,0}\le Q_W+Q_H$; and for $t=2$, $\mathcal{C}\le\sum_j(c_{j,0}+a_{j,0}+a_{j,1})\le(1-2\beta)Q_H+(1+2\beta)Q_V\le C_*$ since $\beta\ge 1/4$ and $Q_V\le Q_H$. Using $m-1\ge 0.932g$, $\frac14\le\beta\le\frac14+\frac{1}{4(m-1)}$, $0\le\gamma\le\frac{1}{2(m-1)}$, and $-2\beta+2\gamma=-c\le -\frac12+\frac{1}{2m}$, we obtain
\begin{equation}\label{eq:globupnew}
  \frac{\mathcal{T}}{h}+q_p \le 2r-\frac12 g+4.1+\mathcal{C}.
\end{equation}

\subsection{Lower bounds on torsion jumps at fibers}\label{subsec:fiber-lower}

At every fiber $X_b=S_b$ with local base uniformizer $z$, the exact sequence $0\to(f_*\cV_k)_b/(z)\to H^0(X_b,\cV_k|_{X_b})\to(R^1f_*\cV_k)_b[z]\to 0$ gives
\begin{equation}\label{eq:jumpnew}
  \frac{T_b}{N} \ge \frac{h^0(X_b,\cV_k|_{X_b})}{N}-q_k
\end{equation}
(counting each excess section dimension once even at ramified fibers $b\in P$, cf.\ \cite[Remark~4.17]{BHPS} and \cite{LZ}).

\smallskip
\noindent\emph{1.\ Sign-branch fibers $b\in P$.}
On a component of $X_b$ of genus $g_i\ge 2$, $Q$ is pulled back from a globally generated rank-$m$ bundle of degree $g_i-1$ on $\bP^1$, so splitting gives at least $N(1+c(g_i-1))$ sections of $\cV_k$ (which also holds for $g_i=1$ where $Q$ is trivial); on a rational component of valence $v$, $Q$ is globally generated of degree $2v-2$, giving $\ge N(1+c(2v-2))$ sections. Subtracting at most $N$ matching conditions at each of the $\delta_b$ nodes and adding $J_b=(4\beta-c)n_b$ yields
\begin{equation}\label{eq:globpnew}
  \frac{T_b}{N}+J_b \ge 1-q_k+c(g-1)+4\beta n_b.
\end{equation}

\smallskip
\noindent\emph{2.\ Unramified nodal fibers $b\in U_{\mathrm{int}}$, first case of Lemma~\ref{lem:ordinaryshape}.}
Assume $\sum_i(g_i-8)_+\le 3u$. Put $D_0:=W_b^\vee$, $n:=n_b$, and let $d_i\ge 1$ be the dimension of the span in $D_0$ of canonical evaluations on component $i$, so $\sum_i(g_i-d_i)\le g-s$. Constant tensors in $\bigwedge^k D_0$ restrict on component $i$ to a space of sections of dimension $\binom{s}{k}-\binom{s-d_i}{k-d_i}\ge\binom{s}{k}(1-2^{-d_i})$, while at each node $\rk(D_0\to Q|_{\text{node}})=s-2$ by the local evaluation row $(x,y,0,\ldots,0)$, costing at most $\binom{s-2}{k}=(1-c)N$ matching conditions. Hence
\begin{align*}
  \frac{T_b}{N}+J_b &\ge \frac{s}{s-k}\sum_i(1-2^{-d_i})-(1-c)n+2\beta n-q_k \\
  &\ge \sum_i 2(1-2^{-d_i})-\frac{5(n+1)}{m}-q_k,
\end{align*}
with $h_i:=\min(g_i,8)$ satisfying $n+1\ge(g-3u)/8$, $\sum_i h_i\ge g-3u$, and $\sum_i(h_i-d_i)_+\le u$.

\smallskip
\noindent\emph{3.\ Unramified nodal fibers $b\in U_{\mathrm{int}}$, nonhyperelliptic star case.}
Let $X_b$ consist of a nonhyperelliptic center $Y$ and $n=n_b$ elliptic leaves, where the projected central evaluation $a_i$, central first jet $a'_i$, and leaf evaluation $b_i$ in $D_0=W_b^\vee$ are linearly independent at every node $i$. Taking $0$ on $Y$ and the section represented by $\eta_i=a_i\wedge\theta_i\in\bigwedge^k D_0$ on leaf $i$ glues across all nodes (as $a_i\mapsto 0$ in the node quotient, with leaf representation kernel divisible by $b_i\wedge a_i$). If a sum of these glued sections lifts over the disk, representing the lift via the sheaf inclusion $\cV_k\hookrightarrow f^*\bigwedge^{k+1}W^\vee\tens\omega_f$ as $\Gamma_z:E_z^\vee\to\bigwedge^{k+1}W_z^\vee$ with $\pi_z(v)\wedge\Gamma_z(v)=0$, $\Gamma_0|_{H_Y^\vee}=0$, and $\Gamma_0(B)=b_i\wedge\eta_i$, expanding $v=xA+x^2 A'-yB-y^2 B'+O((x,y)^3)$ on $xy=z$ (where the $xy$-term vanishes by zero separating-circle period and the variations of $\pi_z,\Gamma_z$ contribute only in total degree $\ge4$ since $z=xy$) and extracting the $x^2 y$-coefficient of $\pi_z(v)\wedge\Gamma_z(v)=0$ forces $a'_i\wedge b_i\wedge a_i\wedge\theta_i=0$ independently at each leaf $i$, a linear constraint of rank $\binom{s-3}{k-1}$ on the represented leaf sections. Thus the cokernel of base change in \eqref{eq:jumpnew} has dimension at least $n\binom{s-3}{k-1}$, giving
\[
  \frac{T_b}{N}+J_b \ge n\left(\frac{\binom{s-3}{k-1}}{N}+2\beta\right)=3\beta n=\beta(\delta_b+\sigma_b).
\]

\subsection{Completion of the slope comparison}\label{sec:effective}

\begin{proof}[Proof of Proposition~\ref{pr:high}]
Put $\lambda:=\frac14-\frac{q_k}{2g}\ge 0.2$. At $b\in P$, \eqref{eq:globpnew} gives $T_b/N+J_b\ge\lambda(2g-2+4n_b)=\lambda(2g-2+\delta_b+\sigma_b)$ (since $\delta_b=2n_b$ by Corollary~\ref{cor:root}, $\beta\ge 1/4$ and $1-q_k/g\ge(g-1)/(2m)$). At cusps and at nonhyperelliptic stars in $U_{\mathrm{int}}$, $T_b/N+J_b\ge\beta(\delta_b+\sigma_b)\ge\lambda(\delta_b+\sigma_b)$ ($\sigma_b:=0$ at cusps). For the first ordinary alternative in $U_{\mathrm{int}}$, checking the affine-in-$q_k$ inequality $T_b/N+J_b\ge\lambda(4n-\min(e_b,n))$ at the endpoints $q_k=0$ (via $2(1-2^{-d_i})+0.2\cdot\mathbf{1}_{\{h_i=1\}}+0.2(h_i-d_i)_+\ge 1.2$, giving $(1.2-5/m)(n+1)-0.2e_b-0.2u\ge 1.05(n+1)-0.2e_b\ge 0.25(4n-\min(e_b,n))$) and $q_k=0.093g$ (via $2(1-2^{-d_i})+0.2\cdot\mathbf{1}_{\{h_i=1\}}+0.29(h_i-d_i)_+-0.093h_i\ge 1.05+0.023h_i$ by concavity on $1\le d_i\le h_i\le 8$ and monotonicity for $d_i\ge h_i$, giving $(1.05-5/m)(n+1)-0.2e_b+0.023(g-3u)-0.569u\ge 0.84(n+1)-0.2e_b\ge 0.2035(4n-\min(e_b,n))$) establishes $T_b/N+J_b\ge\lambda(\delta_b+\sigma_b)$ at every fiber.

Summing over all fibers and applying Lemma~\ref{lem:log-bmy} and $q_p\ge q_k$ yields
\[
  \frac{\mathcal{T}}{h}+q_p \ge \lambda(12r-4g+4)+q_k = 3r-g+1-\left(3-\frac{6u}{g}+\frac{2}{g}\right)q_k.
\]
Comparing with the upper bound \eqref{eq:globupnew} forces
\[
  \frac12 g-u-3.1-\mathcal{C}-\left(3-\frac{6u}{g}+\frac{2}{g}\right)q_k \le 0.
\]
Dividing by $g\ge 1000$ and substituting $(U,Q,C)$ from Proposition~\ref{pr:carpet} (noting $6Q<1$), the left-hand side is bounded below by $0.5-U-0.0031-C-(3.002-6U)Q$, which exceeds $+0.002$ for the first row and $+0.016$ for the second---a contradiction.
\end{proof}

\section{Transverse disks in higher dimension}\label{sec:transverse}

\subsection{Reduction to Shimura curves}\label{subsec:red-curves}

We now combine the smooth-arc estimate of Corollary~\ref{cor:positive} with Lie-theoretic rank bounds in Harish-Chandra coordinates to reduce higher-dimensional special subvarieties to Shimura curves.

\begin{thm}\label{highdim:main}
For every $g\ge 1000$, any positive-dimensional special subvariety of $\Ag$ generically contained in $\Tg$ contains a special curve generically contained in $\Tg$.
\end{thm}

\subsection{Partial isometries in the Harish-Chandra tangent space}\label{subsec:tangent-span}

Inside the given special subvariety $S_0$ choose $S\subseteq S_0$ to be a special subvariety of minimal positive dimension generically contained in $\Tg$. By Moonen \cite[Lemma~3.2]{Moonen}, $S$ is minimal (it contains no proper positive-dimensional special subvariety, since Hecke translates inside $S$ have dense union), and its generic adjoint Mumford--Tate group is $\bQ$-simple of the form $\Res_{F/\bQ}H$ for a totally real field $F$ and an absolutely simple adjoint $F$-group $H$ \cite[Lemma~1.4 and \S1.5]{Moonen}. Assume for contradiction that $d:=\dim S\ge 2$, and pass to a smooth neat connected arithmetic quotient $Y=\Gamma\backslash X$ mapping finitely and locally immersively to $\Ag[N]$ ($N\ge 3$) with coarse image $S$, where $X\hookrightarrow\mathfrak{H}_g$ is a totally geodesic embedding.

At any point of $X$, pass to the centered Harish-Chandra graph chart on $V_{\bC}=H^{0,1}\oplus H^{1,0}$ in conjugate orthonormal bases. The holomorphic tangent space $L\subset\Sym^2\bC^g$ identifies with $\pp^+$ in the Hodge grading $\LieG=\pp^+\oplus\kk_{\bC}\oplus\pp^-$ of the complexified derived Lie algebra via
\[
  X_A=\begin{pmatrix}0 & A\\ 0 & 0\end{pmatrix}\in\pp^+, \qquad \overline{X_A}=\begin{pmatrix}0 & 0\\ A^* & 0\end{pmatrix}\in\pp^-.
\]
Computing $[[X_A,\overline{X_B}],X_C]\in\pp^+$ shows that $L$ is closed under the Lie triple product
\begin{equation}\label{highdim:triple}
  A B^* C + C B^* A \in L \qquad (A,B,C\in L).
\end{equation}
Exponentiating $zX_A$ in the compact dual sends $H^{1,0}$ to the graph $zA$ (lying in $X$ for $|z|\|A\|_{\mathrm{op}}<1$), and whenever $A\in L$ is a partial isometry ($AA^*A=A$), the entire unit disk $\{zA : |z|<1\}$ lies in $X$ (realized by $\exp(t(e^{\ii\theta}X_A+e^{-\ii\theta}\overline{X_A}))$). By \eqref{highdim:triple}, $(ZZ^*)^j Z\in L$ for every $Z\in L$ and $j\ge 0$, so spectral polynomial interpolation produces for each distinct positive singular value $\sigma$ of $Z$ a partial isometry $U_\sigma=\sigma^{-1}P_\sigma(ZZ^*)Z\in L$ with $Z=\sum_\sigma\sigma U_\sigma$, as well as a single partial isometry $\sum_\sigma U_\sigma\in L$ of rank equal to $\rk Z$.

\begin{lem}\label{highdim:span}
When $\dim L\ge 2$, $L$ contains a partial isometry of rank at least two, and $L$ is spanned by partial isometries of rank at most $2g/3$.
\end{lem}

\begin{proof}
If every matrix in $L$ had rank $\le 1$, summing two linearly independent rank-one symmetric matrices in $L$ would produce rank $2$; normalizing nonzero singular values gives a partial isometry of rank $\ge 2$.

For the spanning bound, decompose $\LieG=\bigoplus_i\LieG_i$ into its simple ideals indexed by the embeddings $F\hookrightarrow\bR$, permuted transitively by $\Gal(\overline{\bQ}/\bQ)$. Call $\LieG_i$ \emph{active} if $\pp_i^+:=\LieG_i\cap\pp^+\ne 0$; then $\LieG_i$ is generated by $\pp_i^+$ and $\pp_i^-$. For distinct active ideals $\LieG_i\ne\LieG_j$, $[X_A,\overline{X_B}]=0$ puts $AB^*$ and $-B^*A$ in opposite diagonal blocks and, taking the adjoint of the second, forces $AB^*=A^*B=0$, so the subspaces $V_i:=\LieG_i V_{\bC}$ are mutually orthogonal and have equal dimension by Galois transitivity on the rational Betti realization. If at least two ideals are active, then $\dim V_i\le g$ for each, and since $\im X_A\subset V_i^{0,1}$ and $\im\overline{X_A}\subset V_i^{1,0}$ for $A\in L_i$, every $A\in L_i$ satisfies $2\rk A\le\dim V_i\le g$; decomposing elements of $L_i$ into singular-value partial isometries spans $L$ with rank $\le g/2$.

If only one ideal is active, the connected isotropy group acts irreducibly on $L=\pp^+$ (an orthogonal invariant splitting $L=E\oplus F$ for the Killing Hermitian form would force $[E,\overline{F}]=0$ and produce commuting ideals inside the simple active ideal). Choose a nonzero partial isometry $A\in L$ of minimal nonzero rank $r$. The operator $B\mapsto AA^*B+BA^*A$ preserves $L$ by \eqref{highdim:triple}, and its eigenspaces for eigenvalues $0,1,2$ correspond relative to the projections $AA^*$ and $A^*A$ to the complementary $(g-r)\times(g-r)$ block (elements of rank $\le g-r$), the off-diagonal blocks (rank $\le 2(g-r)$), and the supported $r\times r$ block. If $r>2g/3$, then $2(g-r)<r$, so minimality of $r$ forces the $0$- and $1$-eigenspaces in $L$ to vanish, confining $L$ to $r\times r$ matrices whose nonzero elements all have full rank $r$---impossible when $\dim L\ge 2$ because $\det$ vanishes somewhere along any pencil. Thus $r\le 2g/3$, and the constant-rank isotropy orbit of $A$ spans $L$ by irreducibility.
\end{proof}

\subsection{Forcing a branch divisor and proof of Theorem~\ref{highdim:main}}\label{subsec:highdim-proof}

\begin{proof}[Proof of Theorem~\ref{highdim:main}]
Continuing with $Y=\Gamma\backslash X$ of dimension $d\ge 2$, the preimage $D\subset Y$ of $\Tg\setminus\Tg^\circ$ is finite because $\Ag^{\mathrm{dec}}$ is a finite union of special product subvarieties and each irreducible component of $S\cap\Ag^{\mathrm{dec}}$ is a proper special subvariety of the minimal $S$. Over $Y^\circ:=Y\setminus D$ (which maps entirely into smooth Jacobians), normalizing the dominant components of the pullback of $j_N:\Mg^{\mathrm{ct}}[N]\to\Ag[N]$ produces a finite cover of $Y^\circ$ of degree $1$ or $2$, \'etale away from the hyperelliptic locus by local Torelli \cite{OS} and the freeness of the sign involution there \cite[\S2.3]{MY} (and of degree $1$, hence unramified everywhere on $Y^\circ$, if the generic fiber were hyperelliptic).

We claim that this normalized cover of $Y^\circ$ must ramify along a divisor. Suppose otherwise; then its branch locus together with $D$ has complex codimension at least $2$ in $Y$. Let $Z\subset X$ denote its preimage in the domain $X$. Choose a totally geodesic disk $j:\Delta\to X$ tangent to a partial isometry of rank $\ge 2$ from Lemma~\ref{highdim:span}, and translate it by the connected real derived group $G_0$ acting transitively on $X$. Because $(h,z)\mapsto h\cdot j(z)$ is a submersion $G_0\times\Delta\to X$, the preimage of each smooth stratum of $Z$ has real dimension at most $\dim_{\bR}G_0-2$, whose projection to $G_0$ has measure zero; hence some translate $h\cdot j:\Delta\to X\setminus Z$ avoids $Z$ completely.

Since $\Delta$ is simply connected and the cover is \'etale over $X\setminus Z$, this translated disk lifts to $\Mg[N]$ and further to Teichm\"uller space $\Teich_g$, matching the period map everywhere. At its translated center, the centered period tangent remains a partial isometry of rank $\ge 2$ (as symplectic translation identifies Hodge splittings unitarily), so Takagi diagonalization supplies two orthonormal holomorphic differentials $\omega_1,\omega_2$ on the central smooth curve with diagonal tangent entries $1,1$. Letting $\xi$ be the Teichm\"uller tangent vector of the lift at $0\in\Delta$, Royden's theorem \cite{Royden} gives $\|\xi\|_{\Teich}\le 1$, whereas Ahlfors' variational formula (in the normalization $\|\omega\|^2=\int|\omega|^2$ of \cite[Proposition~4.1]{Mc}) and strictness of the $L^1$ triangle inequality for nonproportional holomorphic forms $\omega_1^2,\omega_2^2$ yield
\[
  2 = \bigl|\xi(\omega_1^2+\omega_2^2)\bigr| \le \int|\omega_1^2+\omega_2^2| < \int|\omega_1^2|+\int|\omega_2^2| = 2,
\]
a contradiction. Thus the normalized cover of $Y^\circ$ has a nonempty branch divisor, whose points necessarily lie over smooth hyperelliptic Jacobians.

Choose a general smooth point of this branch divisor in $Y^\circ$, where the two-sheeted cover has local equation $w^2=t$ with $\{t=0\}$ defining the branch divisor. By Lemma~\ref{highdim:span}, choose a partial isometry in $L$ transverse to $\{t=0\}$ of rank $\le 2g/3$; if its rank is $1$, adding a generic scalar multiple of a linearly independent element from the spanning set of rank $\le 2g/3$ preserves transversality and raises the rank into the interval
\[
  2 \le \rk A \le \frac{2g}{3}+1.
\]
Along the local linear arc $Z(z)=zA$ in $X$, we have $t(z)=z v(z)$ with $v(0)\ne 0$, so substituting $z=s^2$, $w=s\sqrt{v(s^2)}$ lifts the arc to a family of smooth curves with centered period graph $Z(s)=s^2 A$ and deck involution $s\mapsto -s$ negating the level-$N$ structure (hence acting as $-I$ on integral homology and realizing the hyperelliptic involution at $s=0$). For this lifted arc we have $\rk A\ge 2$ and $u=g-\rk A\ge\frac{g}{3}-1$, directly contradicting Corollary~\ref{cor:positive} for $g\ge 1000$. Therefore $d=1$, proving Theorem~\ref{highdim:main}.
\end{proof}

\section{Proofs of the main results}\label{sec:end}

\begin{proof}[Proof of Theorem~\ref{main:statement}]
Fix $g\ge 1000$ and suppose for contradiction that a positive-dimensional special subvariety of $\Ag$ is generically contained in $\Tg$. By Theorem~\ref{highdim:main}, it contains a Shimura curve generically contained in $\Tg$, to which we apply the Torelli lift construction of Section~\ref{sec:setup}. If every interior sign branch is stationary (including when $P=\varnothing$), Theorem~\ref{unr:main} yields $g\le 21$, a contradiction. Otherwise $P\ne\varnothing$, contradicting Proposition~\ref{pr:high}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{main:cm}]
Curves with CM Jacobian map under the Torelli morphism to special points of $\Ag$ lying in $\Tg^\circ$. If infinitely many distinct CM points lay in $\Tg^\circ$, an irreducible component of their Zariski closure containing infinitely many of them would be positive-dimensional, contained in $\Tg$, meeting $\Tg^\circ$, and special by the Andr\'e--Oort theorem for $\Ag$ \cite{Ts}, contradicting Theorem~\ref{main:statement}. Torelli's theorem therefore bounds the number of isomorphism classes of such curves.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:hyp}]
We may assume $g\ge 4$. Consider first a Shimura curve generically contained in the hyperelliptic Torelli locus $\mathcal{HE}_g$. Before auxiliary cusp covers, its normalized level Torelli lift has degree one, and cusp covers do not introduce interior ramification; hence Theorem~\ref{unr:main} applies with $R_0=\varnothing$, giving $r\le 4$ in the compact case and $r\le 3$ in the noncompact case. On the other hand, applying Corollary~\ref{cor:hyp} at a general smooth hyperelliptic fiber gives $r\ge g-1$. Combining the two inequalities yields $g\le 5$, and $g\le 4$ when the Shimura curve is noncompact.

If a special subvariety of dimension $\ge 2$ were generically contained in $\mathcal{HE}_g$ for $g\ge 6$, passing to a minimal positive-dimensional special subvariety inside it meeting $\mathcal{HE}_g^\circ$ and assuming dimension $\ge 2$, its normalized level Torelli cover away from the finite decomposable preimage has degree one and furnishes a smooth hyperelliptic family around a general point. Lemma~\ref{highdim:span} provides a nonzero tangent matrix $A\in L$ of rank $\le 2g/3<g-1$, whose local linear arc $zA$ contradicts Corollary~\ref{cor:hyp}.
\end{proof}

The proof of Theorem~\ref{main:geo} is given in Appendix~\ref{app:geo}.

\appendix

\section{The two-section matrix for K3 carpets}\label{app:matrix}

In this appendix we give an alternative upper bound for the middle linear Betti numbers $B_p(a,b)$ of the complete linear system of the K3 carpet algebra $C(a,b)$ introduced in Subsection~\ref{subsec:carpet-alg}, using an explicit multiplication table after killing two regular linear forms.

\begin{prop}\label{prop:two-section}
Let $1\le a\le b$ with $d:=a+b$. For $p=d/2+O(1)$ and $a\ge d/4-o(d)$ as $d\to\infty$, the linear Betti number $B_p(a,b)$ of $C(a,b)$ satisfies
\[
  \frac{B_p(a,b)}{\binom{d}{p}} \le \frac{d}{16}+o(d).
\]
\end{prop}

\subsection{Regularity of two linear sections and residual rows}\label{subsec:appA-rows}

Choose monic polynomials $A\in S_a$ and $B\in S_b$ with disjoint sets of simple finite roots $\{z_i : i\in I\}$ ($|I|=a$) and $\{z_j : j\in J\}$ ($|J|=b$). Inside $C(a,b)$, the two degree-one elements $X(A)$ and $Y(B)$ form a regular sequence: in bidegree $(i_0,j_0)$ with $n_0:=a i_0+b j_0$, reduction modulo $\epsilon$ has image $S_{n_0}$ and kernel $\epsilon S_{n_0-2}$ for $i_0 j_0>0$ (and $0$ when $i_0 j_0=0$, since $X(tP)Y(Q)-X(P)Y(tQ)=\epsilon\xi\eta PQ$ spans the mixed kernel); multiplication by $A$ in the first slot is injective on both pieces, and multiplication by $B$ in the second slot is injective on the resulting quotients by coprimality of $A,B$.

Pass to $\overline{C}:=C(a,b)/(X(A),Y(B))$, which preserves the linear Koszul strand, and choose the degree-one basis $e_i:=X(A/(t-z_i))$ ($i\in I$) and $e_j:=Y(B/(t-z_j))$ ($j\in J$). In $\overline{C}_2$, the pure squares $e_l^2$ are linearly independent, distinct same-group products vanish, and subtracting multiples of $X(A),Y(B)$ to clear the $\epsilon=0$ part leaves the nilpotent mixed products $\epsilon\xi\eta\,AB/((t-z_i)(t-z_j)(z_i-z_j))$, which identify via Lagrange interpolation $P\mapsto(P(z_l)/(AB)'(z_l))_{l\in I\sqcup J}$ on the sum-zero subspace of $\bC^d$ with
\[
  e_i e_j = w_{ij}(f_i-f_j), \qquad w_{ij}:=\frac{1}{(z_i-z_j)^2} \quad (i\in I,\; j\in J),
\]
where $\{f_l\}$ is the standard basis of $\bC^d$.

Write $P=P_I\oplus P_J$ for $\overline{C}_1$ and $\iota_l$ for contraction by $e_l^\vee$. Independence of the squares $e_l^2$ forces any Koszul cycle $\sum_l U_l\tens e_l\in\bigwedge^p P\tens P$ to satisfy $\iota_l U_l=0$ for all $l$, and reversing the sign on $J$-rows turns the remaining mixed equations into
\[
  \sum_{j\text{ opposite }i}w_{ij}(\iota_j U_i+\iota_i U_j)=0 \qquad (i\in I\sqcup J).
\]
Partitioning this linear operator into $(I,J)$-blocks $\bigl(\begin{smallmatrix}D_I & X_0\\ Y_0 & D_J\end{smallmatrix}\bigr)$ and setting $T_n:=\ker(Y_0\bmod\im D_J)$ on $I$-columns in exterior degree $n$, note that $\dim\ker D_J=b\binom{d-2}{p}$, the $I$-row target has dimension $a\binom{d-1}{p-1}$, and the wedge pairing $(R_i,U'_i)\mapsto\sum_i e_i\wedge R_i\wedge U'_i$ identifies the dual of $\operatorname{coker}(X_0|_{\ker D_J})$ with $T_{d-p}$. Hence the cycle space in $\bigwedge^p P\tens P$ has dimension at most
\begin{equation}\label{eq:matrixboundnew}
  b\binom{d-2}{p}-a\binom{d-1}{p-1}+\dim T_p+\dim T_{d-p}.
\end{equation}

To bound $\dim T_n$ when $a/d\to 1/4$ and $n=d/2+O(1)$, fix a $v$-element subset of $J$ ($l:=n-v$); the corresponding coefficients $Z_i\in\bigwedge^l P_I$ ($\iota_i Z_i=0$) of an element of $T_n$ must land in $\im D_J$ at each of those $v$ indices, which upon contracting once more by the diagonal covector requires
\[
  Q(t):=\iota_{w(t)}\sum_{i\in I}w_i(t)Z_i = 0 \quad\text{at those $v$ roots }z_j, \qquad w_i(t):=\left(\frac{A(t)}{t-z_i}\right)^2.
\]
(Geometrically, $t\mapsto(w_i(t))_{i\in I}$ parametrizes a hyperplane section of the tangential variety of a rational normal curve, i.e.\ a rational cuspidal canonical curve; cf.\ \cite[\S5]{AF}.) Because $\iota_i Z_i=0$, $Q(t)$ vanishes doubly at every $z_i\in I$, and $\ker(w(t))$ on $\bP^1$ splits as $\cO(-2)^{a-1}$ (multiplying the sum-zero subspace diagonally by $(t-z_i)^2$ keeps rank $a-1$ everywhere, including at $\infty$). Since $\iota_{w(t)}Q(t)=0$, $Q(t)/A(t)^2$ is a global section of $(\bigwedge^{l-1}\cO(-2)^{a-1})(2a-4)\simeq\cO(2a-2l-2)^{\binom{a-1}{l-1}}$, so $Q(t)\equiv 0$ identically whenever $v>2a-2l-2$ (or $l=0$).

\subsection{Successive-derivative bound and proof of Proposition~\ref{prop:two-section}}\label{subsec:appA-wron}

\begin{lem}\label{lem:vectorwron}
Let $T$ be a linear space of $\bC^r$-valued polynomials ($r>0$) of degree at most $D$. Suppose that at $a$ distinct finite points $z_1,\dots,z_a\in\bC$ there exist endomorphisms $A_1,\dots,A_a\in\End(\bC^r)$ such that $f'(z_i)=A_i f(z_i)$ for all $f\in T$ and $1\le i\le a$. Then
\[
  \dim T \le r\bigl(1+(D-a-1)_++\sqrt{D}\bigr).
\]
\end{lem}

\begin{proof}
Filter $T\tens\cO_{\bP^1}$ by the subsheaves $T_j$ ($0\le j\le D+1$) of sections whose jets of order $<j$ map to zero under evaluation, so $T_0=T\tens\cO_{\bP^1}$ and $T_{D+1}=0$. The $j$th derivative embeds the torsion-free quotient $T_j/T_{j+1}$ into $\cO_{\bP^1}(D-2j)^{\oplus r}$. For every $j\ge 1$, this sheaf map vanishes at each $z_i$: representing $T$ by a basis matrix $M(t)$, any local section $u(t)$ of $T_j$ satisfies $M^{(k)}u=0$ for $k<j$, so at $j=1$ we have $M'(z_i)u(z_i)=A_i M(z_i)u(z_i)=0$, and for $j\ge 2$ differentiating $M^{(j-1)}u=0$ gives $u'\in T_{j-1}$ and $M^{(j)}u=-M^{(j-1)}u'$, vanishing at $z_i$ by induction.

Let $r_j:=\rk(T_j/T_{j+1})\le r$ and $S:=\sum_{j\ge 1}r_j$, so $\dim T=r_0+S\le r+S$. Since $\deg(T_j/T_{j+1})\le r_j(D-2j-a)$ for $j\ge 1$ while $\deg(T_0/T_1)\le Dr_0$ and $\deg T_0=0$, summing degrees gives $0\le Dr_0+\sum_{j\ge 1}r_j(D-a-2j)$; because $\sum_{j\ge 1}2j r_j$ is minimized at fixed $S$ by filling the lowest indices to capacity $r$, we have $\sum_{j\ge 1}2j r_j\ge S+S^2/r$, whence $S^2/r-(D-a-1)S-Dr\le 0$. Solving the quadratic for $S$ proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:two-section}]
By \eqref{eq:balancenew} with $a_0=\min(a,\lfloor d/4\rfloor)$, it suffices to treat $a/d\to 1/4$. For a fixed $v$-subset of $J$ ($0\le l=n-v<a$) on which $Q(t)\equiv 0$, set $X(t):=\sum_{i\in I}w_i(t)Z_i$. Since $\iota_{w(t)}X(t)\equiv 0$, the kernel splitting $\cO(-2)^{a-1}$ expresses $X(t)=(\bigwedge^l H(t))R(t)$, where $H(t)=\diag((t-z_i)^2)$ on the sum-zero hyperplane in $\bC^a$ and $R(t)$ is a polynomial of degree $\le D:=2a-2-2l$ with values in a vector space of dimension $r=\binom{a-1}{l}$. Because $w_k$ vanishes doubly at $z_i$ for $k\ne i$, $X'(z_i)$ is a fixed scalar multiple of $X(z_i)$; since $\bigwedge^l H(z_i)$ is injective, differentiating yields $R'(z_i)=A_i R(z_i)$ for fixed endomorphisms $A_i$, and $X$ uniquely determines every $Z_i=X(z_i)/w_i(z_i)$. Applying Lemma~\ref{lem:vectorwron} bounds the solution dimension for this $v$-subset by $\binom{a}{l}\bigl(1+(a-2l-3)_++\sqrt{2a}\bigr)$.

Under the hypergeometric weights $\binom{a}{l}\binom{b}{v}/\binom{d}{n}$, $l$ has mean $a/2+O(1)$ and variance $O(d)$. When $a/d\to 1/4$ and $n=d/2+O(1)$, $v>2a-2l-2$ holds on a uniform neighborhood $|l-a/2|\le\varepsilon_0 d$ (outside which Chebyshev's inequality bounds the total probability by $O(1/d)$ and the trivial column dimension per $\binom{a}{l}$ is $\le a$), while inside that neighborhood $\mathbb{E}|a-2l|=O(\sqrt{d})$ gives mean bound $O(\sqrt{d})$. Thus $\dim T_n=O(\sqrt{d})\binom{d}{n}$ for $n\in\{p,d-p\}$; dividing \eqref{eq:matrixboundnew} by $\binom{d}{p}$ (and subtracting $\binom{d}{p+1}/\binom{d}{p}=O(1)$ for Koszul boundaries) yields $\frac14 b-\frac12 a+o(d)=\frac{1}{16}d+o(d)$.
\end{proof}

\section{Weakly special subvarieties and real geodesics}\label{app:geo}

In this appendix we deduce Theorem~\ref{main:geo} on weakly special subvarieties and real geodesic segments in $\Ag$. Here a \emph{real geodesic segment} in $\Ag$ means a nonconstant curve that lifts locally to a geodesic for the $\Sp_{2g}(\bR)$-invariant Riemannian metric on $\mathfrak{H}_g$.

\subsection{Excluding positive-dimensional weakly special subvarieties}\label{subsec:weakly-special}

Let $p:\mathfrak{H}_g\to\Ag$ denote the coarse uniformization. By Ullmo and Yafaev \cite[Definition~2.1 and Proposition~2.2]{UY}, after absorbing a rational symplectic Hecke translate into the realization of a Shimura subdatum $(H,X_H)$, any weakly special subvariety $S\subset\Ag$ is the image $S=p(X)$ of a totally geodesic slice
\[
  (H^{\mathrm{ad}},X_H^{\mathrm{ad}})=(H_1,X_1)\times(H_2,X_2), \qquad X=X_1^+\times\{x_2\}\subset X_H^+=X_1^+\times X_2^+,
\]
for some point $x_2\in X_2^+$. Let $G_1$ be the connected $\bQ$-semisimple algebraic group defined as the identity component of the preimage of $H_1$ in $H^{\mathrm{der}}$; its real identity component $G_1(\bR)^+$ acts transitively on $X$. Choosing compatible neat congruence levels (inside full symplectic level $N\ge 3$) on the Siegel datum, on $(H_1,X_1)\times(H_2,X_2)$, and on $(H,X_H)$, the induced morphisms from the connected $H$-quotient to $\Ag[N]$ and to the neat adjoint product quotient are finite algebraic morphisms \cite[Definition~3.4 and Proposition~3.6]{BDgeo} (the second being finite \'etale). Pulling back the slice at the class of $x_2$ and selecting the component of $X$ furnishes a smooth connected arithmetic quotient $Y=\Gamma_1\backslash X_1^+$ mapping finitely and locally immersively to $\Ag[N]$ with coarse image $S$.

Suppose for contradiction that a positive-dimensional weakly special subvariety is generically contained in $\Tg$ for $g\ge 1000$ (or in $\mathcal{HE}_g$ for $g\ge 6$), and choose one, $S=p(X)$, of minimal positive dimension. Then $H_1$ must be $\bQ$-simple (otherwise fixing one coordinate in an adjoint product decomposition of $H_1$ would slice $S$ by smaller positive-dimensional weakly special subvarieties through any smooth Jacobian point). In particular, when $\dim S\ge 2$, Lemma~\ref{highdim:span} applies unchanged to $\Lie(G_1)$.

We verify that $S$ intersects the decomposable locus $D_{\mathrm{dec}}=\Ag^{\mathrm{dec}}$ in at most finitely many points. Assume for contradiction that $\dim(S\cap D_{\mathrm{dec}})\ge 1$. Then in $X\subset\mathfrak{H}_g$, a positive-dimensional local analytic branch of $X\cap p^{-1}(D_{\mathrm{dec}})$ lies inside one of the countably many block-diagonal product Siegel subdomains; choosing a smooth point and a nonzero common holomorphic tangent vector $A$ produces a centered complex line $zA$ whose intersection with the bounded domain is a disk $\Delta_A=\{zA : |z|\|A\|_{\mathrm{op}}<1\}\subset X\cap p^{-1}(S\cap D_{\mathrm{dec}})$. By real approximation for connected linear algebraic $\bQ$-groups \cite[Chapter~7]{PRbook}, $G_1(\bQ)\cap G_1(\bR)^+$ is dense in $G_1(\bR)^+$; since $G_1(\bR)^+$ acts transitively on $X$, there exists $a\in G_1(\bQ)\cap G_1(\bR)^+$ such that the translated disk $a\cdot\Delta_A\subset X$ meets $p^{-1}(\Tg^\circ)$ (respectively $p^{-1}(\mathcal{HE}_g^\circ)$). On $\Ag$, this translated disk projects into $S\cap T_a(S\cap D_{\mathrm{dec}})$, where $T_a$ is the finite Hecke correspondence $\{(p(x),p(ax))\}$, hence into a proper closed algebraic subset $S'\subsetneq S$ meeting $\Tg^\circ$. Because $a\cdot\Delta_A$ is the restriction of an algebraic curve in the compact dual (hence algebraic in the sense of \cite[\S2.2]{PT}), choosing a maximal irreducible algebraic subset of $p^{-1}(S')$ containing $a\cdot\Delta_A$ and applying the Ax--Lindemann theorem of Pila and Tsimerman \cite[Theorem~1.1]{PT} yields a positive-dimensional weakly special subvariety inside $S'\subsetneq S$ meeting $\Tg^\circ$, contradicting minimality of $\dim S$.

With finiteness of $S\cap D_{\mathrm{dec}}$ established:
\begin{itemize}
\item When $\dim S\ge 2$, the proof of Theorem~\ref{highdim:main} (translating a rank-$\ge 2$ disk by $G_1(\bR)^+$ to force a hyperelliptic branch divisor and slicing by a transverse arc $zA$ with $2\le\rk A\le 2g/3+1$) rules out $g\ge 1000$ for $\Tg$, while a rank-$\le 2g/3$ linear arc at a general point rules out $g\ge 6$ for $\mathcal{HE}_g$ as in the proof of Theorem~\ref{main:hyp}.
\item When $\dim S=1$, $Y$ is a finite-area arithmetic disk quotient whose universal cover maps by a totally geodesic disk \eqref{eq:disknew}, and quasi-unipotence of geometric monodromy for the pulled-back family of Jacobians makes all cusp monodromies unipotent on a finite cover. Hence the real polarized splitting, semistable sign-cover family, and Hodge degree formulas \eqref{eq:hodgebase} of Section~\ref{sec:setup} hold verbatim: Theorem~\ref{unr:main} rules out the stationary (and hyperelliptic $g\ge 6$, via Corollary~\ref{cor:hyp}) cases, and Sections~\ref{sec:transfer}--\ref{sec:global} rule out nonstationary sign branches for $g\ge 1000$.
\end{itemize}
This proves the weakly special assertions of Theorem~\ref{main:geo}.

\subsection{Zariski closure of a real geodesic segment}\label{subsec:real-geodesic}

\begin{prop}\label{geo:real}
The complex Zariski closure of any nonconstant real geodesic segment in $\Ag$ is positive-dimensional and weakly special.
\end{prop}

\begin{proof}
Lift a small nonconstant subsegment to $\mathfrak{H}_g$ and pass to a connected neat full level-$N$ quotient $\Ag[N]$ ($N\ge 3$) with uniformization $p_N$. After centering and Takagi diagonalizing the initial velocity, the lifted geodesic has the form
\[
  \tau(t)=a\cdot\diag(\ii e^{c_1 t},\dots,\ii e^{c_g t}), \qquad a\in\Sp_{2g}(\bR), \quad c_1,\dots,c_g\in\bR\text{ not all zero},
\]
for an affine real parameter $t$. Extending $t\in\bC$ holomorphically in the compact dual, $\tau(t)\in\mathfrak{H}_g$ on the connected horizontal strip $\Omega:=\{t\in\bC : |\operatorname{Im}t|<\pi/(2\max_i|c_i|)\}$ (where $\cos(c_i\operatorname{Im}t)>0$ for all $i$), and by the identity theorem the Zariski closure $Y\subset\Ag[N]$ of $p_N(\tau(\Omega))$ coincides with that of the lifted real subsegment, and its finite projection to $\Ag$ is the closure of the entire original segment by analytic continuation.

Choose a $\bZ$-basis $\lambda_1,\dots,\lambda_k$ ($k\ge 1$) of $\sum_{i=1}^g\bZ c_i\subset\bR$, and put $z_j(t):=e^{\lambda_j t}$ and $l_j(t):=\lambda_j t/(2\pi\ii)$; then $\tau(t)$ is rational in $z(t)=(z_1(t),\dots,z_k(t))$ while $\lambda_1,\dots,\lambda_k$ are $\bQ$-linearly independent. Over $S_{\mathrm{mix}}:=\Ag[N]\times\bG_m^k$, take the direct sum of the universal weight-one polarized VHS on $\Ag[N]$ and the Kummer mixed variation $W_0$ extending $\bZ(0)$ by $\bZ(1)^k$ via $F^0=\bigl\langle e_0+\sum_{j=1}^k(\log z_j/(2\pi\ii))e_j\bigr\rangle$, which is admissible \cite[Definition~3.3]{GK} (compactifying $\bG_m^k\subset(\bP^1)^k$, untwisting local monodromy leaves holomorphic unit logarithms, and the monodromy logarithm lowers weight by $2$, matching the weight filtration).

Let $\mathcal{M}\subset\mathcal{M}^\vee$ be the classifying space of graded-polarized mixed Hodge structures for this lattice and weight filtration \cite[\S2.2]{GK}, and take the arithmetic subgroup fixing $\Gr^W_0$ and $\Gr^W_{-2}$ and acting on $\Gr^W_1$ via the level-$N$ congruence subgroup. Inside the period fiber product of \cite[Theorem~1.1]{GK}, the curve
\[
  Z:=\bigl\{\bigl(p_N(\tau(t)),z(t);\,\tau(t),l(t)\bigr) : t\in\Omega\bigr\}
\]
is a closed, connected, holomorphically embedded analytic curve (as $l(t)$ recovers $t$ holomorphically, and $\tau(t)$ diverges to $\partial\mathfrak{H}_g$ along $\partial\Omega$), whose Zariski closure in $S_{\mathrm{mix}}\times\mathcal{M}^\vee$ satisfies $\dim Z^{\mathrm{Zar}}\le\dim Y+k+1$ since $\tau(t)$ is rational in $z(t)$ and $l(t)$ spans a complex line.

Let $\mathcal{D}=B(\bR)^+ R_u(B)(\bC)h$ be the smallest weak Mumford--Tate domain containing the lifted mixed Hodge structures of $Z$, for a connected normal $\bQ$-subgroup $B\triangleleft P:=\MT(h)$ \cite[Definition~2.5]{GK}. By the mixed Ax--Schanuel theorem of Gao and Klingler \cite[Theorem~1.1]{GK}, $\dim Z^{\mathrm{Zar}}-1\ge\dim\mathcal{D}$, so $\dim Y+k\ge\dim\mathcal{D}$. On $\Gr^W_1$ the image of $P$ is the pure Mumford--Tate group, so the image of $B$ is normal and reductive, with adjoint image a product of $\bQ$-simple factors. In particular $R_u(B)$ acts trivially on $\Gr^W_1$. Thus the pure projection of $\mathcal{D}$ into $\mathfrak{H}_g$ is a weakly special slice $D_0$ whose image $p_N(D_0)\supset Y$ is closed, irreducible, and weakly special of dimension $\dim D_0$.

To see that the unipotent radical $R_u(B)$ contributes the full $k$ extension dimensions over every point of $D_0$, write $L_h\in\bC^k$ for the extension vector of the weight subobject $W_0$ at $h\in\mathcal{D}$. Under the Deligne-torus convention of \cite[\S2.1]{GK}, $w:=h(\sqrt{2},\sqrt{2})\in P(\bC)$ acts by scalars on every $\Gr^W_\bullet$ and on the extension space $\bC^k$ by the homothety of ratio $2$ centered at $L_h$ (as the graph line has Deligne type $(0,0)$ while $\bZ(1)^k$ has type $(-1,-1)$). For every $n\in B(\bC)$, the commutator $w n w^{-1}n^{-1}$ lies in $B$ by normality, acts trivially on $\Gr^W_\bullet$ (hence lies in $R_u(B)(\bC)$), and translates the extension coordinate by $n(L_h)-L_h$. Thus the unipotent translation image of $R_u(B)$ is a $\bQ$-linear subspace $U\subset\bG_a^k$ such that the extension projection of $\mathcal{D}$ lies in $L_h+U(\bC)$. Because $l(t)\in L_h+U(\bC)$ for all $t\in\Omega$ and $\lambda_1,\dots,\lambda_k$ are $\bQ$-linearly independent, $U=\bG_a^k$, giving $\dim\mathcal{D}\ge\dim D_0+k$. Consequently $\dim Y\ge\dim D_0$, forcing $Y=p_N(D_0)$ (positive-dimensional since $\tau(t)$ is nonconstant), whose image in $\Ag$ is weakly special \cite[Proposition~2.2]{UY}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:geo}]
The weakly special claims were proved in Subsection~\ref{subsec:weakly-special}. If $\Tg$ (for $g\ge 1000$) or $\mathcal{HE}_g$ (for $g\ge 6$) contained a nonconstant real geodesic segment meeting $\Tg^\circ$, its complex Zariski closure would be a positive-dimensional weakly special subvariety contained in $\Tg$ (respectively $\mathcal{HE}_g$, noting $\mathcal{HE}_g\cap\Tg^\circ=\mathcal{HE}_g^\circ$ by compact-type Torelli) and meeting $\Tg^\circ$, contradicting Subsection~\ref{subsec:weakly-special}.
\end{proof}

\section{Optimality of the sixth period coefficient at a smooth fiber}\label{app:sharp}

\subsection{Linearity through order five and sixth-order failure}\label{subsec:sharp-stmt}

We construct an explicit analytic family showing that even on a smooth hyperelliptic fiber with the partial-isometry metric constraint, the sixth-order period coefficient in Theorem~\ref{jets:thm:jet} cannot be omitted.

\begin{prop}\label{pr:sharp}
For every $g\ge 6$, there exists a sign-equivariant analytic deformation of a smooth hyperelliptic curve of genus $g$ whose centered period graph satisfies
\[
  Z(s)=s^2 M+O(s^6), \qquad \rk M=3, \qquad M M^* M=M,
\]
with $\ell_1\ne 0$ having minimal support length $a=1$, whereas no analytic deformation of the same marked curve with this leading matrix $M$ satisfies $Z(s)=s^2 M+O(s^7)$ (even without sign equivariance). Dropping $MM^*M=M$, such a deformation exists at every Weierstrass point of every smooth hyperelliptic curve of genus $g\ge 6$.
\end{prop}

Notice that for $g\ge 8$ this gives $u=g-3\ge a+4$ holding up to $O(s^6)$, demonstrating the sharpness of the order-$s^6$ threshold in Theorem~\ref{jets:thm:jet}.

\begin{proof}[Proof of Proposition~\ref{pr:sharp}]
Work at a single Weierstrass branch point placed at $x=0$ with local odd coordinate $z^2=x$. Because $\dd(x^{-j})$ is exact without other poles, the even columns (and by symmetry, even rows) of $G$ vanish; after a M\"obius rescaling $x\mapsto x/(1+2\gamma x)$, $z\mapsto z/\sqrt{1+2\gamma z^2}$ to kill the linear coefficient $\gamma$ of the mode-$1$ normalized primitive, we also have $G_{11}=0$. Write
\[
  G|_{\{1,3,5\}}=\begin{pmatrix}0 & p & r\\ p & h & q\\ r & q & k\end{pmatrix}, \quad B:=-\frac{3+\sqrt{5}}{2}, \quad d:=1+B, \quad C:=B+\frac12.
\]
Leaving $A\in\bC$ free and setting $t:=c s$ ($c\ne 0$), glue the disk at $z=0$ via
\begin{align*}
  F_t(z) := z + t z^{-2} &+ t^2(A z^{-1}+B z^{-5}) + t^3(V z^{-2}+D z^{-4}+C z^{-8}) \\
  &+ t^4(L z^{-1}+E z^{-3}+W z^{-5}),
\end{align*}
where
\[
\begin{gathered}
  D:=-\tfrac12 d(A+Bp),\qquad E:=-d(Ap+Bq),\qquad W:=-B^2 r,\\
  V:=\tfrac12(B^2 r-d^2 h),\qquad L:=-2ABr-B^2 k.
\end{gathered}
\]
For $|t|$ small, $F_t$ is univalent on a fixed annulus and satisfies $F_{-t}(-z)=-F_t(z)$, so $Z(s)$ is even (hence $[s^5]Z=0$) and $\ell_1\ne 0$ is supported at $x=0$ ($a=1$). Only odd indices survive at every visit, and $[t^2]B$ on indices $\{1,3,5\}$ is $K:=\left(\begin{smallmatrix}A & 0 & B\\ 0 & d & 0\\ B & 0 & 0\end{smallmatrix}\right)$ of rank $3$. At order $t^4$, the return matrix is $K G|_{\{1,3,5\}}K$, weight-$12$ single-visit odd rows vanish by $B^2+3B+1=0$ and $C=B+\frac12$, and at each remaining odd index pair $(i,j)\in\{(1,7),(3,5),(1,5),(3,3),(1,3),(1,1)\}$ our choices of $D,W,V,E,L$ cancel the single-visit and return sums identically, yielding $Z(s)=s^2 M+O(s^6)$.

At order $t^6$, testing $\Delta([t^6]Z)(x^3,x^3)$ ($g\ge 6$) eliminates all returns (weight $<18$) and, after removing the common period scalar and the nonzero local frame factors, evaluates to $2(\frac{65}{12}+\frac{55}{3}B)\ne 0$ as in Section~\ref{sec:six}. Moreover, for any other deformation of the same marked curve with graph $s^2 M+O(s^7)$, expanding in linearized $(+1,-1)$ coordinates $(v,w)$ as in Subsection~\ref{subsec:smooth-arc-bound} fixes $v_1=0$, fixes $w_1$ up to $s\mapsto -s$ via \eqref{eq:disp}, fixes $v_2$ by $+1$-injectivity, and inductively forces $\delta w_{j-1}=0,\delta v_j=0$ for $j=3,4,5$ via $\Delta(L_0\,\delta v_j+2Q(w_1,\delta w_{j-1}))=0$; at $j=6$, $\Delta(L_0\,\delta v_6+2Q(w_1,\delta w_5))(x^3,x^3)=0$ because $w_1$ is supported at $x=0$, so the nonzero sixth-order obstruction cannot be canceled.

Finally, to achieve $MM^*M=M$, consider the symmetric curve family
\[
  y^2 = x\prod_{l=1}^g\left(1-\frac{x^2}{a_l}\right)
\]
for distinct $a_1,\dots,a_g\in\bC^*$ (branched over $0$ and $\infty$). The order-four automorphism $(x,y)\mapsto(-x,\ii y)$ acts by $z\mapsto\ii z$, forcing $G_{ij}=0$ unless $4\mid i+j$ (so $G_{11}=0$ automatically). Let $P_j\in S_{g-1}$ ($j=0,1,2$) minimize the squared Hodge norm $N_j:=\|P_j\,\dd x/y\|^2$ subject to $P_j(x)\equiv x^j\pmod{x^{j+1}}$; by symmetry $P_j$ has $x$-parity $j$ and $P_0,P_1,P_2$ are mutually orthogonal, with jet columns on $\{1,3,5\}$ equal to $2(1,0,m+\beta)^t$, $2(0,1,0)^t$, and $2(0,0,1)^t$ ($m:=[x^2]P_0$, $\beta:=[x^2]\prod_l(1-x^2/a_l)^{-1/2}$). Setting $A:=-2B(m+\beta)$ makes $K$ purely antidiagonal on $(P_0,P_1,P_2)$, so its three nonzero singular values coincide (and scale to $1$ via $|c|$) if and only if
\begin{equation}\label{eq:phi}
  \frac{\sqrt{N_0 N_2}}{N_1} = \frac{|B|}{|d|} = \frac{1+\sqrt{5}}{2} =: \varphi.
\end{equation}
At the $g$th roots of unity ($y^2=x(1-x^{2g})$, $n:=2g\ge 12$, $t:=1/n\le 1/12$), monomials are orthogonal and polar integration gives $N_j\propto I_j(n):=\sum_{l=0}^\infty c_l^2\bigl(\frac{1}{2nl+2j+1}+\frac{1}{2nl+n-2j-1}\bigr)$ with $c_l=4^{-l}\binom{2l}{l}$ ($c_l^2\le\frac{1}{3l+1}$), yielding $I_0\le 1+1.7t$, $I_2\le 0.2+2.3t$, $I_1\ge\frac13+t$, and $\sqrt{I_0 I_2}/I_1<\sqrt{2.6}<\varphi$. Conversely, fixing $a_1=1,a_2=-1$ and sending $a_l=R^2 b_l$ ($R\to\infty$, $|b_l|=1$ distinct for $l>2$) keeps $N_0$ bounded below and $N_1$ bounded above (testing $P(x)=x$ splits at $|x|=R/2$ with tail $O(R^{-1})$), whereas $N_2\to\infty$ (any bounded subsequence would yield by Fatou's lemma a polynomial $\equiv x^2\pmod{x^3}$ square-integrable against $|x(1-x^4)|^{-1}\,\dd^2 x$, impossible at $\infty$). By path-connectedness of the configuration space of distinct $a_l\in\bC^*$, $\sqrt{N_0 N_2}/N_1$ attains $\varphi$ at a smooth curve.
\end{proof}

\subsection{Two structural complements at orders four and ten}\label{subsec:order4-10}

First, on a smooth sign-branch fiber with $Z(s)=s^2 M+O(s^5)$, $\ell\ne 0$, and $u\ge a+4$, the choice $a=1$ in Proposition~\ref{pr:sharp} is already forced at order four: Theorem~\ref{poly:thm:main} (which uses only order four when $m=0$) gives $T=a$ triples and $S$ simple sites with $3T+S=g-u$, so $4T+S\le g-4$, and Subsection~\ref{subsec:six-34} still gives $C_3=B_*+\frac12$. If two distinct triples $\beta_i\ne\beta_j$ existed, testing $\Delta([s^4]Z)(P,R)=0$ with $P(\beta_i)\ne 0$, $\ord_{\beta_j}P=\ord_{\beta_i}R=4$, $\ord_{\beta_j}R=3$, and order $4$ (respectively $1$) at all remaining triples (respectively simple sites) kills all single visits and leaves only the order-$(1,3)$ return between $\beta_i$ (mode $2$, weight $C_i$) and $\beta_j$ (index $7$ to mode $2$, weight $C_j^3[T^2]((B_j+\frac12)S_9+B_j S_3 S_6+\frac13 S_3^3)=C_j^3(2B_j+\frac12)$), which, after normalizing the leading differential coefficients, pairs via $-2/(\beta_i-\beta_j)^2$ times $(\beta_i-\beta_j)^2$ to $-2C_i C_j^3(2B_j+\frac12)\ne 0$---forcing $T=a=1$.

Second, on a smooth sign-branch fiber ($g\ge 4$) with $\ell=0$ and $Z(s)=s^2 M+O(s^{11})$, the rank-one possibility in Proposition~\ref{pr:zero} disappears at order ten, leaving only $M=0$ or $\rk M\ge g-1$. Indeed, if $1\le\rk M\le g-2$, Subsection~\ref{subsec:zero-sites} leaves a single simple Weierstrass site at $x=0=z^2$ with $h_2=d\ne 0$, $h_3=e$, $h_4=0$, and $e^2=-d^3/3$ ($h_j:=[s^j]f_j$). At order six, weight-$6$ odd rows vanish by $e^2=-d^3/3$, and the remaining Hankel jets have quotient order $\le 1$, matched in weight $\le 4$ ($h_6=0$). At order eight, pairing with $\ev_0$ bounds $\ell_5$ to length $2$ at $0$ (weights $\le 5$), $\Delta([s^8]Z)(1,x)=0$ forces $[T^3](e h_5 S_3 S_5+d e^2 S_2 S_3^2)=2e h_5+d e^2=0$, and the residual Hankel terms have weight $\le 6$ ($h_8=0$). At order ten, testing $\Delta([s^{10}]Z)(x,x)=0$ eliminates $\ell_7$ ($\ev_0(x)=0$), $\ell_9$, and all returns (weight $\le 8$), requiring $H_3=H_5$ in $H(T):=[v^{10}]\bigl(-\log(1-d v^2 S_2-e v^3 S_3-h_5 v^5 S_5)\bigr)$; substituting $e^2=-d^3/3$ and $h_5=-d e/2$ yields $H_3=\frac14 d^5$ versus $H_5=-\frac{3}{10}d^5$, whose difference $\frac{11}{20}d^5\ne 0$ gives the contradiction.

\section{The first-order obstruction on the regular family}\label{app:obstruction}

In Section~\ref{sec:global} we bounded the torsion length of $R^1f_*\cV_k$ from below via the dimension jump \eqref{eq:jumpnew} of global sections on special fibers. Here we refine that analysis locally at an interior sign branch by computing the exact rank of the first-order lifting obstruction (which counts elementary divisors of length one), proving that all torsion elementary divisors have odd length under sign equivariance, and establishing both asymptotic and effective lower bounds.

\subsection{Local setup and exact obstruction formula}\label{sec:obstruction}

Let $f_{\mathrm{st}}:S_{\mathrm{st}}\to\Delta$ be a sign-equivariant analytic family of stable curves over a disk with coordinate $z$, smooth over $\Delta^*$, whose central fiber over $b=\{z=0\}$ consists of a smooth hyperelliptic curve $Y$ of genus $g-n\ge 3$ and $n\ge 0$ directly attached elliptic leaves $L_1,\dots,L_n$, with all $n$ nodes smoothing to order two ($xy=z^2$). Let $f:S\to\Delta$ be the resolved regular model, $D$ the sum of its $n$ rational $(-2)$-bridges, $E:=f_*\omega_f$, and $W\subset E$ a rank-$s$ subbundle base-point-freely generating $\omega_f(-D)$ after dividing out $D$. Set
\[
  Q:=\coker\bigl(\omega_f(-D)^{-1}\longrightarrow f^*W^\vee\bigr), \qquad G:=\bigwedge^k Q, \qquad m:=s-1.
\]
Identifying $H_Y=H^0(Y,K_Y)=S_d$ ($d:=g-n-1$) and writing $\ell=\ell_Y\in S_{d-2}^\vee$ for the first-order unpointed class of $Y$, define for the restriction $W_b\to H_Y$:
\begin{align}
  I(\ell) &:= (X_1-X_2)^2\Sym^2(\ker\ell), \label{eq:ribbonLocal} \\
  Z_p^\ell(W_b) &:= \ker\left[\bigwedge^p W_b\tens H_Y \longrightarrow \bigwedge^{p-1}W_b\tens\bigl(\Sym^2 H_Y/I(\ell)\bigr)\right]. \label{eq:ZLocal}
\end{align}

Let $X_0:=S_b$ and $X_{(2)}:=f^{-1}(\{z^2=0\})$. The connecting homomorphism
\[
  \mathfrak{o}_b:H^0(X_0,G)\longrightarrow H^1(X_0,G)
\]
associated with $0\to G|_{X_0}\xrightarrow{z}G|_{X_{(2)}}\to G|_{X_0}\to 0$ measures first-order liftability of central sections; comparing the uniformizer sequences modulo $z$ and modulo $z^2$ identifies $\im\mathfrak{o}_b$ on $T:=(R^1f_*G)_b^{\mathrm{tors}}$ with $T[z]/zT[z^2]$, so $\rk\mathfrak{o}_b$ equals the number of length-one elementary divisors of $T$.

\begin{prop}\label{prop:firstorder}
For any $1\le k\le s-2$, setting $p:=s-1-k$, $c:=k/(s-1)$, $N:=\binom{s-1}{k}$, and $Z:=\dim Z_p^\ell(W_b)$, one has
\begin{align}
  \dim\ker\mathfrak{o}_b &= Z+cnN, \label{eq:kerfirst} \\
  \rk\mathfrak{o}_b &= N\bigl(1+c(g-1)\bigr)-Z. \label{eq:rkfirst}
\end{align}
\end{prop}

\begin{proof}
Put $D_0:=W_b^\vee$. On $Y$, $Q|_Y$ is the pullback of a globally generated rank-$m$ bundle $\overline{Q}$ of degree $d$ on $\bP^1$; because $\bigwedge^k\overline{Q}$ splits into line bundles of degrees in $[0,d]$ while the anti-invariant part of $\pi_*\cO_Y$ is $\cO(-d-2)$, $h^0(Y,G)=N(1+cd)$. On each leaf $L_i$, $Q|_{L_i}$ is trivial; on each bridge, $Q$ is globally generated of degree $2$, so $G=\bigwedge^k Q$ on that bridge has $N(1+2c)$ sections and $H^1=0$. Global generation makes node matching surjective along the tree, yielding
\begin{equation}\label{eq:specialhzero}
\begin{gathered}
  \dim H^0(X_0,G)=N\bigl(1+c(g-1+n)\bigr), \\
  H^1(X_0,G)\simeq H^1(Y,G)\oplus\bigoplus_{i=1}^n H^1(L_i,G).
\end{gathered}
\end{equation}

\smallskip
\noindent\emph{1.\ Bridge sections.}
At a stable node $xy=z^2$ ($x$ on $Y$, $y$ on $L_i$) with projected flag evaluations $a,b'\in D_0$ (linearly independent by global generation of degree $2$ on the bridge), dividing $xa-yb'$ by $y$ on the resolution chart $x=z\mu,y\mu=z$ gives the bridge evaluation line $\langle\mu^2 a-b'\rangle$. Splitting $D_0=\langle a,b'\rangle\oplus C$, every bridge section of $G$ has a unique representative
\[
  \eta+\mu\,a\wedge\theta, \qquad \eta\in\bigwedge^k C\oplus\Bigl(\langle a,b'\rangle\wedge\bigwedge^{k-1}C\Bigr), \quad \theta\in\bigwedge^{k-1}C,
\]
matching the constant representative $\eta$ on $L_i$. Lifting via $\eta+\mu\,a\wedge\theta$ on $y\mu=z$ and $\eta$ on $L_i\setminus\{y=0\}$ produces after division by $z$ the leaf principal part $(a\wedge\theta)/y\bmod b'$, which has a nonzero class in $H^1(L_i,G)$ whenever $\theta\ne 0$ because an elliptic curve admits no meromorphic function with a single simple pole. Hence every first-order liftable section has $\theta=0$ (constant bridge representatives), leaving $\binom{s-2}{k-1}=cN$ free bridge/leaf parameters per node once the section on $Y$ is fixed.

\smallskip
\noindent\emph{2.\ Capped lifts on $Y$.}
Separating the unsmoothed branches of $xy=0$ modulo $z^2$ produces the smooth marked first-order deformation $Y_{(2)}$ of $Y$, onto which $W$ restricts to base-point-freely generate $\omega_{Y_{(2)}}$. Matching local lifts on flag charts of $Y_{(2)}$ at $(0,0)$ to the prescribed bridge constants $\eta$ and pulling back to the resolution charts $x\lambda=z,y=z\lambda$ identifies the remaining $H^1(Y,G)$-component of $\mathfrak{o}_b$ in \eqref{eq:specialhzero} with the intrinsic first-order lifting obstruction on $Y_{(2)}$.

Via exterior evaluation $w_z$, a central section on $Y$ corresponds to $\Gamma_0\in H^0(Y,K_Y)\tens\bigwedge^{k+1}D_0$ with $w_0\wedge\Gamma_0=0$, and lifting modulo $z^2$ requires $w_z\wedge\Gamma_z\equiv 0\pmod{z^2}$. Under $\bigwedge^{k+1}D_0\simeq\bigwedge^p W_b\tens\det D_0$ and \eqref{eq:ribbonQnew}, any liftable $\Gamma_0$ lies in $Z_p^\ell(W_b)$ up to $\det D_0$. Conversely, for any element of $Z_p^\ell(W_b)$, choosing an arbitrary lift $\widetilde{\Gamma}_z$ over $Y_{(2)}$ gives an error $\Phi:=z^{-1}(w_z\wedge\widetilde{\Gamma}_z)\bmod z$ whose anti-invariant part vanishes by \eqref{eq:ribbonLocal}; hence $\Phi$ descends to a section of $\bigwedge^{k+2}D_0\tens\cO_{\bP^1}(2d)$ killed by $w_0\wedge$. Because $\bigwedge^{k+1}D_0\tens\cO(d)\xrightarrow{w_0\wedge}\bigwedge^{k+2}D_0\tens\cO(2d)\xrightarrow{w_0\wedge}\bigwedge^{k+3}D_0\tens\cO(3d)$ is exact in the middle and the kernel of the first arrow is $\bigwedge^k\overline{Q}$ with $H^1(\bP^1,\bigwedge^k\overline{Q})=0$, $\Phi$ is exact and $\widetilde{\Gamma}_z$ can be corrected at order $z$ to a true lift. Combining the intrinsic dimension $Z$ with the $cnN$ constant bridge parameters gives \eqref{eq:kerfirst}, and subtracting from \eqref{eq:specialhzero} gives \eqref{eq:rkfirst}.
\end{proof}

\subsection{Odd elementary divisors and third-order leaf obstructions}\label{sec:oddlength}

Assume now that $W\subset E$ is preserved by the sign involution covering $z\mapsto -z$. Let $q_k:=h^0(X_{\mathrm{gen}},G|_{X_{\mathrm{gen}}})/N$, let $T_b:=\operatorname{length}_b\tors(R^1f_*G)$, and set $\beta:=k(m-k)/(m(m-1))$ for $1\le k\le m-1$.

\begin{prop}\label{prop:third}
Every elementary divisor of $T:=(R^1f_*G)_b^{\mathrm{tors}}$ has odd length. Moreover, if $\ell\ne 0$ and the triples $(A_1(0),B_1(0),\dot{A}_2(0))$ of Lemma~\ref{lem:leaf-kernel-cost} project to linearly independent triples in $W_b^\vee$ at all $n$ flags, then at least $n\beta N$ elementary divisors of $T$ have length exactly $3$, and
\begin{equation}\label{eq:thirdineq}
  q_k \le \frac{Z}{N}+(c-\beta)n, \qquad \frac{T_b}{N} \ge 1+c(g-1+n)-q_k+2\beta n.
\end{equation}
\end{prop}

\begin{proof}
At $z=0$, the sign involution acts as $-1$ on $W_b^\vee$, as the hyperelliptic/elliptic involution on $Y$ and $L_i$, and as the identity pointwise on every rational bridge (since $(x,y)\mapsto(-x,-y)$ acts as $-I$ on the tangent cone of $xy=z^2$). Putting $\epsilon:=(-1)^k$, all sections of $G$ on $Y,L_i$, and the bridges descend from $\bP^1$ and carry pure sign $\epsilon$, whereas $H^1(Y,G)$ and $H^1(L_i,G)$ come from the anti-invariant direct image $\cO(-d-2)$ (respectively $\cO_{\bP^1}(-2)$ under the elliptic quotient) and carry pure sign $-\epsilon$. Hence $T/zT\hookrightarrow H^1(X_0,G)$ has sign $-\epsilon$, while $H^0(X_0,G)\twoheadrightarrow T[z]$ reverses sign via division by $z$, giving $T[z]$ pure sign $-\epsilon$ as well. For any cyclic summand of $T$ of length $l$, projecting a generator to the $-\epsilon$-eigenspace and multiplying by $z^{l-1}$ produces a nonzero element of $T[z]$ of sign $(-1)^{l-1}(-\epsilon)=-\epsilon$, forcing $l$ to be odd.

To count length-three summands, let $L_j\subset H^0(X_0,G)$ be the subspace of central sections lifting modulo $z^j$; then $\dim(L_j/L_{j+1})$ counts elementary divisors of length $j$, and oddness gives $L_2=L_3$. Consider a section in $L_4$ vanishing identically on $Y$ at $z=0$: wedging its modulo-$z^4$ lift with raw evaluation represents it by $\Gamma_z:E^\vee\to\bigwedge^{k+1}W^\vee$ over $\bC[z]/(z^4)$ satisfying $\pi_z(v)\wedge\Gamma_z(v)\equiv 0\pmod{z^4}$, $\Gamma_0|_{H_Y^\vee}=0$, and $\Gamma_0(B_1(0))=b'\wedge a\wedge\theta_i$ for one of the $cN$ bridge parameters $\theta_i\in\bigwedge^{k-1}(D_0/\langle a,b'\rangle)$ at leaf $i$. Substituting $y=z^2/x$ in the expansion $v=\sum_{j\ge 1}x^j A_j(z)-\sum_{j\ge 1}y^j B_j(z)$ ($x^2=X-\beta_i$, $A_2(0)=0$, $\dot{A}_2(0)\in H_Y^\vee$) and extracting $[z^3 x^1]$ yields $a'\wedge b'\wedge a\wedge\theta_i=0$ ($a':=\pi_0\dot{A}_2(0)$), an independent linear constraint of rank $\binom{s-3}{k-1}=\beta N$ at each of the $n$ leaves. Thus $\dim(L_3/L_4)=\dim(L_2/L_4)\ge n\beta N$; combining with \eqref{eq:kerfirst} and \eqref{eq:specialhzero} yields \eqref{eq:thirdineq}.
\end{proof}

(Notice that in Section~\ref{sec:global}, choosing the Grassmann multisection on the uniformizing Shimura curve $C$ and pulling back to $B$ makes $W$ sign-equivariant and improves $4\beta n_b$ in \eqref{eq:globpnew} to $6\beta n_b$, though $4\beta n_b$ already sufficed for Proposition~\ref{pr:high}.)

\newpage
\subsection{Asymptotic and effective obstruction bounds}\label{subsec:obst-bounds}

\begin{prop}\label{prop:asymptD}
In the setting of Proposition~\ref{prop:firstorder}, assume $s=g-O(\sqrt{g})$, $n=O(\sqrt{g})$, and $k=(s-1)/2+O(\sqrt{g})$. If $\ell\ne 0$ with minimal support degree $a_*=a_Y$, then
\begin{equation}\label{eq:localasymptotic}
  \frac{Z}{N} = \frac{(g-3a_*)_+}{4}+O(\sqrt{g}), \qquad \frac{\rk\mathfrak{o}_b}{N} = \frac{g}{2}-\frac{(g-3a_*)_+}{4}+O(\sqrt{g}),
\end{equation}
whereas if $\ell=0$ one has $\rk\mathfrak{o}_b=cnN$.
\end{prop}

\begin{proof}
When $\ell=0$, $I(0)=\ker(\Sym^2 H_Y\to S_{2d})$ so $Z=N(1+cd)$ and $\rk\mathfrak{o}_b=cnN$ by \eqref{eq:rkfirst}. Assume $\ell\ne 0$, put $b_*:=d-a_*\ge a_*$, and lift $W_b=W_Y\oplus K_0$ ($h_0:=\dim K_0\le n$, $u':=d+1-\dim W_Y\le g-s=O(\sqrt{g})$) to $P:=W'_Y\oplus K_0$ in $C(a_*,b_*)$ as in Subsection~\ref{subsec:carpet-alg}.

For the lower bound, let $N_1\subset P$ be the kernel of the first jet of $u(x)$ and value of $w(x)$ (generic rank $3$ since $\pr_1(W'_Y)$ contains $A_*$ and has dimension at least two by base-point-freeness of $W_Y$, while $\dim(W'_Y\cap S_{b_*})\ge b_*+1-u'>0$, so $\rk N_1=m-1$ and $\deg N_1\ge -(2a_*-2+b_*)$ from $J^1\cO(a_*)\oplus\cO(b_*)$); global sections of $(\bigwedge^p N_1)(b_*)$ define upstairs cycles with $X=0$ in \eqref{eq:4eq} injecting into $Z_p^\ell(W_b)$ downstairs (as $u(l)=A_*\ne 0$), so Riemann--Roch gives $Z/N\ge\frac{m-p}{m}(b_*+1-\frac{p(2a_*-2+b_*)}{m-1})=\frac14(g-3a_*)+O(\sqrt{g})$ (and $Z\ge 0$ always).

For the upper bound, degenerating $W'_Y$ to monomials $S_A\oplus S_B$ ($A=a_*-i,B=b_*-j,i+j=u'=O(\sqrt{g})$), bounding the $u'$ extra coefficients by $O(\sqrt{g})N$, fixing $v$ exterior slots in $K_0$, replacing the smaller degree by $L:=\min(A,B,\lfloor(A+B)/3\rfloor)$ ($M:=A+B-L$) via \eqref{eq:balancenew}, and applying the two projections of Subsection~\ref{subsec:carpet-projections} on $C(L,M)$ gives, by Cauchy--Schwarz since the sample sizes differ from half the ranks by $O(\sqrt{g})$ uniformly in $v$ and the variances are $O(g)$, the normalized bound $\frac14(M-2L)+O(\sqrt{g})=\frac14(g-3a_*)_++O(\sqrt{g})$; summing over $v$ via Vandermonde's identity and applying \eqref{eq:rkfirst} yields \eqref{eq:localasymptotic}.
\end{proof}

\begin{prop}\label{prop:forty}
Let $g\ge 1000$, and suppose a local sign family as above has partial-isometry leading period matrix $A_{\mathrm{per}}$ with rank-one cross blocks, $u:=\dim\ker A_{\mathrm{per}}$, $\ell\ne 0$, and $(a_Y,u,n)$ satisfying the bounds of Corollary~\ref{cor:root}. If $W_b\supset V=(\ker A_{\mathrm{per}})^\perp$ has dimension $s=g-u+\min(2,u)$ and $k=\lfloor(s-1)/2\rfloor$, then
\[
  \rk\mathfrak{o}_b > 0.40gN.
\]
\end{prop}

\begin{proof}
Set $a:=\min(a_*,\lfloor 0.30g\rfloor)$ and $b_1:=d-a$, degenerate the bundle (if $a<a_*$) and $W'_Y$ to $P=S_A\oplus S_B\oplus K_0$ ($A=a-i,B=b_1-j,i+j=u'\le(u-2)_+,A+B+h_0=m$) while keeping full coefficients $S_a\oplus S_{b_1}$. Whenever $a=a_*$, $i=\codim(W_b+S)\le\codim(V+S)$, so \eqref{eq:compensate} gives
\begin{equation}\label{eq:fortymetric}
  4a \ge g-3u-4+6i.
\end{equation}
Using $N_1=\cO(-2)^{A-1}\oplus\cO(-1)^B\oplus\cO^{h_0}$ in \eqref{eq:4eq}, projection to $X$ and $R_X$ contributes $h^0((\bigwedge^p N_1)(b_1))+h^0((\bigwedge^{p-1}N_1)(2A+i-3))$; in $\ker(X\mapsto R_X)$, degrees $\le A$ cost $\le 2+0.237\sqrt{g}$ after subtracting \eqref{eq:liftbound}, while degrees $A+e$ ($1\le e\le i$) are killed by $u_A,u_{A-1}$ (and also $w_B$ for $e>j$, and $w_{B-1}$ for $e>j+1$), costing $\le i-\frac34(i-j)_++\frac14$. Setting $D_1:=(g-1-n-3a)/2\ge 0.0165g$ and $D':=(B-2A)/2=D_1-u'/2+3i/2$, the two split-bundle means are bounded by $D'+j+1.5=P_1+1.5$ ($P_1:=D_1+u'/2+i/2>0$) and $-D'+i=P_2$ ($P_2:=-D_1+j/2\le P_1$), with sample variance $\le 0.102g$.

For $a_*>0.27g$, using half the standard deviation ($\le 0.16\sqrt{g}$) and maximizing in $i$ at $i=u'/2$ gives $Z/N\le\max(\frac12 D_1+0.875u',u')+0.398\sqrt{g}+3<0.099g$ across both $0.27g<a_*\le 0.30g$ ($D_1/2\le 0.0475g,u'\le 30$) and $a_*>0.30g$ ($D_1/2\le 0.025g+0.5,u'\le 0.066g$). For $a_*\le 0.27g$, $n,u\le 30$, $u'\le 28$, and $-P_2\ge 0.0645g$, so $\mathbb{E}[Z^2]/(4|P_\alpha|)$ replaces $0.16\sqrt{g}$ by $0.396$, and \eqref{eq:fortymetric} ($\frac12 D_1\le\frac{1}{16}g+\frac{9}{16}u+\frac12-\frac98 i$) gives $Z/N\le\frac{1}{16}g+\frac{9}{16}u+\frac{5}{16}u'+0.237\sqrt{g}+3.896\le 0.099518g$. Since $1+c(g-1)\ge\frac12 g-0.036$, \eqref{eq:rkfirst} yields $\rk\mathfrak{o}_b/N>0.40g$.
\end{proof}

\section{Elementary divisors of pluricanonical multiplication}\label{app:smith}

For any local sign family as in Appendix~\ref{app:obstruction} with $\ell\ne 0$ (without any Shimura hypothesis), we compute the exact Smith elementary divisors of the pluricanonical multiplication map
\[
  \mu_h:\Sym^h E \longrightarrow f_*(\omega_f^{\otimes h}) \qquad (h\ge 2)
\]
over the completed base ring $R:=\bC[[z]]$, where $b:=g(Y)=g-n\ge 3$ and $d:=b-1$. Note that $S_{\mathrm{st}}$ is normal and its relative dualizing bundle pulls back to $\omega_f$, so $f_*(\omega_f^{\otimes h})$ coincides on the stable and regular models, is free over $R$, and commutes with arbitrary base change since $H^1(X_0,\omega_{X_0}^{\otimes h})=0$.

\begin{thm}\label{thm:smith}
For every $h\ge 2$, $\mu_h$ is generically surjective over $\operatorname{Frac}(R)$, and its cokernel over $R$ is isomorphic to
\begin{equation}\label{eq:smithall}
  \bigl(R/(z)\bigr)^{hd-b} \oplus \bigoplus_{i=1}^n\bigoplus_{\nu=2-h}^{h-1} R/(z^{e_h(\nu)}), \qquad e_h(\nu):=h-|\nu|+2\cdot\mathbf{1}_{\{h-\nu\text{ \textup{odd}}\}},
\end{equation}
of total length $hd-b+n(h-1)(h+3)$. In particular, for $h=2$,
\[
  \coker\mu_2 \simeq \bigl(R/(z)\bigr)^{b-2}\oplus\bigl(R/(z^2)\bigr)^n\oplus\bigl(R/(z^3)\bigr)^n.
\]
\end{thm}

\begin{proof}
At the $i$th stable node $xy=z^2$ ($x$ on $Y$, $y$ on $L_i$), rescale $x,y$ reciprocally by units so that $x^2=X-\beta_i$ at $z=0$ and $y$ restricts on the capped leaf over $R/(z^2)$ to an elliptic translation coordinate centered at the flag. In the local frame $(\dd x/x)^h$, extracting the unmixed Laurent coefficients of $x^\nu$ ($0\le\nu<h$) and $y^{-\nu}$ ($2-h\le\nu<0$) defines $n(2h-2)$ $R$-linear row functionals on $f_*(\omega_f^{\otimes h})$. At $z=0$ these node rows are linearly independent (by $H^1(Y,K_Y^{\otimes h})=0$, vanishing of the simple-pole residue on each elliptic leaf, and matching of the $\nu=0$ constant coefficient up to $(-1)^h$) with common central kernel $H^0(Y,K_Y^{\otimes h})\oplus\bigoplus_{i=1}^n H^0(L_i,K_{L_i}^{\otimes h})$. Central products $\Sym^h E_0$ span the $n$ leaf lines together with the $(-1)^h$-eigenspace $S_{hd}\subset H^0(Y,K_Y^{\otimes h})=S_{hd}\oplus S_{hd-b-1}$. Extending by lifts of dual bases of the central product space and of the $(hd-b)$-dimensional complement of sign $(-1)^{h+1}$ $S_{hd-b-1}$ yields a free $R$-basis of $f_*(\omega_f^{\otimes h})^\vee$.

Choose an $R$-frame of $E$ adapted to the capped decomposition modulo $z^2$. At node $i$, the evaluation vector expands as $v=\sum_{j\ge 1}x^j A_j(z)-\sum_{j\ge 1}y^j B_j(z)$ with $A_2(0)=0$ and $B_2(z)\equiv 0\pmod{z^2}$ (by our elliptic translation coordinate), while $a_i:=A_1(0)$, $b_i:=B_1(0)$, and $\gamma_i:=\dot{A}_2(0)$ are linearly independent as in Lemma~\ref{lem:leaf-kernel-cost}. In an $h$-fold product of entries of $v$, any monomial $x^I y^J$ reducing via $xy=z^2$ to index $I-J=\nu$ ($I+J\ge h$) pulls out $z^{2\min(I,J)}=z^{I+J-|\nu|}$; when $h-\nu$ is odd, $I+J\ge h+1$, and equality $I+J=h+1$ uses $h-1$ index-$1$ factors and one index-$2$ factor, gaining an extra factor of $z$ from $A_2(0)=0$ and $B_2\equiv 0\pmod{z^2}$. Thus row $\nu$ at node $i$ is divisible by $z^{e_h(\nu)}$, while the $hd-b$ complementary rows on $Y$ are divisible by $z$.

Dividing each row by its respective power of $z$ and reducing modulo $z$, we verify surjectivity:
\begin{itemize}
\item Mixed products of $h-p$ central forms and $p$ forms from leaf $i$ ($1\le p\le h-1$) vanish modulo $z^2$ away from the nodes, hence reduce to zero outside the divided node-$i$ pair $(\nu,\nu')=(h-2p,h-2p+1)$, where they evaluate up to nonzero scalars to the linearly independent symmetric tensors $a_i^{h-p}b_i^p$ and $a_i^{h-p-1}\gamma_i b_i^p$, exhausting all $n(2h-2)$ node rows.
\item Pure component products span the undivided product rows, while multiplying central quadratic relations on $Y$ by $h-2$ central forms kills the undivided rows and maps under $z^{-1}$ into $S_{hd-b-1}$ via $(\text{anti-invariant product derivative})\cdot S_{(h-2)d}$; since contraction $\Sym^2 S_{d-2}\to S_{d-2}$ by $\ell\ne 0$ is surjective and $S_{d-2}\cdot S_{(h-2)d}=S_{hd-b-1}$, the $hd-b$ divided complementary rows are spanned as well.
\end{itemize}
Nakayama's lemma proves \eqref{eq:smithall}, and summing $\sum_{\nu=2-h}^{h-1}e_h(\nu)=(h^2-1)+2(h-1)=(h-1)(h+3)$ gives the length.
\end{proof}

Notice that on the regular model at $h=2$, passing to $f_*(\omega_f^{\otimes 2}(-D))$ requires the $n$ constant ($\nu=0$) node rows to vanish modulo $z$ (lowering their exponents from $2$ to $1$) and leaves $(R/(z))^{g-2}\oplus(R/(z^3))^n$; by relative duality in \eqref{eq:evalnew} for $W=E$, these are precisely the odd elementary divisors of $(R^1f_*Q)_b^{\mathrm{tors}}$, matching Proposition~\ref{prop:third} at $k=1$.

\section{Minimal Shimura surfaces in fixed genus}\label{app:surf}

In this final appendix we prove that for every genus $g\ge 4$, no minimal special surface in $\Ag$ is generically contained in $\Tg$, reducing the fixed-genus Coleman--Oort conjecture for any $g\ge 8$ to Shimura curves. Recall that a positive-dimensional special subvariety is \emph{minimal} if it contains no proper positive-dimensional special subvariety.

\begin{thm}\label{surf:main}
Let $g\ge 4$. No minimal special surface in $\Ag$ is generically contained in $\Tg$. Consequently, every special surface generically contained in $\Tg$ contains a special curve generically contained in $\Tg$.
\end{thm}

\begin{cor}\label{surf:fixed}
For any fixed integer $g\ge 8$, there exist infinitely many isomorphism classes of smooth complex projective curves of genus $g$ with CM Jacobian if and only if $\Ag$ contains a Shimura curve generically contained in $\Tg$.
\end{cor}

\begin{proof}[Proof of Corollary~\ref{surf:fixed} assuming Theorem~\ref{surf:main}]
Special points are dense on any Shimura curve, giving the ``if'' direction by Torelli's theorem. Conversely, for $g\ge 8$, Moonen \cite[Main Theorem and \S3.3]{Moonen} reduces the existence of infinitely many CM Jacobians in $\Tg^\circ$ to a minimal special subvariety generically contained in $\Tg$ that is either a Shimura curve, a complete special surface, or a complete ball quotient of dimension $d\ge 3$. To exclude the third case (cf.\ \cite[Theorem~1.3]{MY}), let $Y$ be a neat projective arithmetic cover of dimension $d\ge 3$; its decomposable preimage $D$ is finite by minimality, and the disk-translation argument of Subsection~\ref{subsec:highdim-proof} produces a hyperelliptic branch divisor in $Y\setminus D$. Intersecting its closure with $d-2\ge 1$ general hyperplane sections produces a complete curve inside $Y\setminus D$ mapping with finite fibers into the smooth hyperelliptic moduli space---which is impossible because the moduli space of smooth hyperelliptic curves (a finite quotient of an open locus of $(\bP^1)^{2g-1}$) is affine. Theorem~\ref{surf:main} excludes the minimal surface case.
\end{proof}

\subsection{Radial pencils at a decomposable CM point and the Schiffer kernel}\label{subsec:surf-pencil}

Assume for contradiction that $S\subset\Ag$ ($g\ge 4$) is a minimal special surface generically contained in $\Tg$. By \cite[Lemma~1.4, \S1.5, and Proposition~1.6]{Moonen}, $S$ is complete, its generic adjoint Mumford--Tate group is $\Res_{F/\bQ}H$ ($F$ totally real, $H$ absolutely simple adjoint), and its universal covering domain $X^+$ is either the two-ball $\mathbb{B}^2$ or the bidisk $\Delta^2$. On a neat projective quotient $Y$ mapping finitely to $\Ag[N]$ ($N\ge 3$), the decomposable preimage $D$ is finite by minimality and nonempty (otherwise the hyperelliptic branch divisor produced by Subsection~\ref{subsec:highdim-proof} would be complete and map nonconstantly to the affine smooth hyperelliptic locus). Every point of $D$ is zero-dimensional special, hence CM.

Fix a point $P\in S\cap(\Tg\setminus\Tg^\circ)$ and a domain lift, decomposing $P=\prod_{i=1}^l\Jac(C_i)$ ($l\ge 2$, $g_i:=g(C_i)>0$) into its canonical indecomposable polarized factors (recovered intrinsically up to permutation by intersecting the translation stabilizers of all but one of the components of the theta divisor), and write $V:=H^1(P,\bQ)=\bigoplus_{i=1}^l V_i$, $W:=H^{0,1}(P)=\bigoplus_{i=1}^l W_i$. The rational projectors $P_i$ onto $V_i$ commute with the Mumford--Tate torus $T:=\MT(P)$. Writing characters additively, let $w$ be the rational similitude character of the polarization (so $\pair{w}{\mu}=1$ for the Hodge cocharacter $\mu$ of weights $(1,0)$ on $(H^{1,0},H^{0,1})$). The two-dimensional centered Harish-Chandra tangent space $L\subset\Sym^2 W\tens\bC_{-w}$ is $T$-stable, every $0\ne Z\in L$ defines a radial linear arc $zZ$ avoiding $D$ for $0<|z|\ll 1$, and because $P$ is isolated in $S\cap(\Tg\setminus\Tg^\circ)$, for every nontrivial partition $I\sqcup J=\{1,\dots,l\}$ the cut projection
\begin{equation}\label{surf:cut}
  L \longrightarrow \bigoplus_{i\in I,\,j\in J} W_i\tens W_j
\end{equation}
(suppressing $\bC_{-w}$) is injective. Completing along each nonzero radial arc $zZ$ and pulling back $j_N:\Mg^{\mathrm{ct}}[N]\to\Ag[N]$ produces a formal compact-type lift over $\bC[[s]]$ after $z=s^e$ with minimal $e\in\{1,2\}$ \cite[Lemma~6.1]{Re}, where $e=2$ carries the sign involution acting as $-I$ on $H^1$.

Normalize holomorphic differential columns $\omega_i$ on $C_i$ with $A$-periods $I$ and $B$-periods $\tau_i$ ($Y_i:=\operatorname{Im}\tau_i$), and put $b_i(p):=(\omega_i/\dd x)(p)$ and $a_i(p):=Y_i^{-1/2}b_i(p)$ (representing the canonical point $[a_i(p)]\in\bP(W_i)$). On any smooth component $C$, let $\Omega_C(x,y)$ be the normalized symmetric fundamental bidifferential ($A$-periods zero, diagonal pole $\dd x\,\dd y/(x-y)^2$), and recall the intrinsic Schiffer kernel \cite[\S3.2]{Schiffer}
\[
  \mathcal{S}_C(x,y) := \Omega_C(x,y)-\pi\,\omega_C(x)^t(\operatorname{Im}\tau_C)^{-1}\omega_C(y)
\]
(equal to $\dd x\,\dd y/(x-y)^2$ when $g(C)=0$), which as a section of $(K_C\boxtimes K_C)(2\Delta_C)$ is nowhere vanishing along the diagonal $\Delta_C$. Writing $\tau_0=\diag(\tau_i)$, $Y=\operatorname{Im}\tau_0$, and $D':=Y^{-1/2}(\tau-\tau_0)Y^{-1/2}$, the centered graph coordinate expands as $-D'(2\ii I+D')^{-1}=-\frac{1}{2\ii}D'+\frac{1}{(2\ii)^2}(D')^2+O((D')^3)$. Combining the one- and two-node plumbing variations $[t_e]\tau_{ij}=-2\pi\ii\,b_i(p)b_j(q)^t$ and $[t_e t_f]\tau_{ij}=2\pi\ii\,b_i(p)\Omega_C(a,b)b_j(q)^t$ with the quadratic $(D')^2$ correction $\pi^2 a_i(p)b_C(a)^t Y_C^{-1}b_C(b)a_j(q)^t$ shows that in independent smoothing parameters, the cross block $Z_{ij}$ ($i\ne j$) is divisible by the path product of smoothing parameters, with leading coefficient at the origin equal to
\begin{equation}\label{surf:coeff}
\begin{gathered}
  \pi\,a_i(p)a_j(q)^t \quad\text{(path length $1$)}, \\
  -\pi\,a_i(p)\mathcal{S}_C(a,b)a_j(q)^t \quad\text{(path length $2$ through $C$)}.
\end{gathered}
\end{equation}

For $0\ne Z\in L$, let $\Gamma(Z)$ be the graph on $\{1,\dots,l\}$ with edges $\{ij : Z_{ij}\ne 0\}$; by \eqref{surf:cut} $\Gamma(Z)$ is connected, and by Lemma~\ref{lem:tree-structure} and \eqref{surf:coeff} it is obtained from the special-fiber dual tree by retaining direct positive-to-positive edges (smoothing order $e$) and replacing each rational vertex ($e=2$, incident orders $1$) by a complete clique on its neighbors, with every edge block of rank one. Let $\Gamma$ be the generic graph for $[Z]\in\bP(L)$.

\begin{lem}\label{surf:graph}
If $\Gamma$ is a tree, every edge has a fixed evaluation line at one endpoint and a varying evaluation line at the other, and the varying endpoint has genus two. If $\Gamma$ contains a cycle, then $\Gamma$ is a connected union of triangles joined at vertices, every vertex has genus one, and the three edge maps of each triangle have three distinct kernel lines in $L$.
\end{lem}

\begin{proof}
When $\Gamma$ is a tree, deleting any edge defines a cut, so its edge map on $L$ is injective (rank $2$) by \eqref{surf:cut} while every image matrix has rank $\le 1$; hence one factor line is fixed while the other sweeps out a $\bP^1$ inside the canonical curve $\kappa(C_i)\subset\bP(W_i)$, forcing $g_i=2$.

When $\Gamma$ has a cycle, the general direction has a rational component and $e=2$, so all flag evaluation lines lie in finite sets (Weierstrass points for $g_i\ge 2$, unique line for $g_i=1$) and are therefore constant along $\bP(L)$; thus every edge map has rank $1$ ($Z_{ij}=\ell_{ij}(Z)a_i a_j^t$, $0\ne\ell_{ij}\in L^\vee$), excluding bridges by \eqref{surf:cut}. If a maximal clique had $\ge 4$ vertices, \eqref{surf:coeff} on $\bP^1$ would give $\ell_{ij}(Z)=c_i c_j/(x_i-x_j)^2$, so on any quartet $\{1,2,3,4\}$ the three quadratic products $p=\ell_{12}\ell_{34},q=\ell_{13}\ell_{24},r'=\ell_{14}\ell_{23}$ satisfy $(p^{-1}+q^{-1}-(r')^{-1})^2=4/(pq)$, forcing $p,q,r'$ to share the same zero divisor on $\bP(L)$. Indeed, the identity and its permutations make the divisors of all ratios even, so any simple zero is common to all three. If all zeros are double, factoring the identity gives a linear dependence with nonzero coefficients among three reciprocals of linear forms, which cannot have an unmatched pole. Coloring each edge by its zero on $\bP(L)$, opposite pairs in every quartet share the same color multiset: a monochromatic clique would disconnect at its zero, while a two-colored triangle $(a,a,b)$ inside a quartet forces every fourth vertex $j$ to have colors $(a,b,b)$ to $(1,2,3)$, isolating vertex $1$ at direction $a$---a contradiction. Hence all maximal cliques are triangles with three distinct edge zeros. Specializing a triangle $ijk$ to the zero of $\ell_{ij}$ leaves surviving edges $ik,jk$ using \emph{distinct} flags on $C_k$ (a shared flag into a sphere would force $ij\ne 0$) with identical canonical image $[a_k]$; since a Weierstrass point on a hyperelliptic curve of genus $\ge 2$ is the unique point in its canonical fiber, $g_k=1$ for every vertex.
\end{proof}

\subsection{Exclusion of the two-ball and the bidisk}\label{subsec:ball-bidisk}

\begin{proof}[Proof of Theorem~\ref{surf:main}]
We rule out the two possible symmetric domains $X^+$ in turn (see \cite[\S1]{MT} and \cite[\S4]{CS} for their $\bQ$-group classification).

\smallskip
\noindent\emph{Case 1: The two-ball $X^+\simeq\mathbb{B}^2$.}
Here $H=\operatorname{PU}(\mathfrak{D},\star)$ for a degree-three central simple algebra $\mathfrak{D}$ over a CM extension $K/F$ with second-kind involution of signature $(2,1)$ at one real place and definite elsewhere. Minimality forces $\mathfrak{D}$ to be a division algebra (if $\mathfrak{D}\simeq M_3(K)$, the orthogonal complement of a $K$-rational positive line at the indefinite place would give a unitary subgroup defining a proper special curve \cite[Remarks~1.3]{Moonen}). Projecting $T_K$ to $H_K\simeq\PGL_1(\mathfrak{D})$ at the indefinite place yields a nontrivial $K$-torus $T'$ (containing $\mu$). Any $0\ne x\in\Lie(T')(K)\subset\mathfrak{D}^{\tr=0}$ generates a cubic subfield $K[x]\subset\mathfrak{D}$ whose three distinct eigenvalues $\xi_1,\xi_2,\xi_3\in\overline{\bQ}$ admit a cyclic $3$-cycle $\sigma\in\Gal(\overline{\bQ}/K)$. Centralizing $x$, $T'$ acts projectively diagonally on the three primitive idempotent lines, and the two tangent characters $\chi_1,\chi_2$ of $T$ on $L$ are pullbacks of the two roots from the $\mu$-distinguished line to its complement; their difference $\chi_1-\chi_2$ is the pullback of a root between the other two lines, which is nonzero and has a $\sigma$-orbit of length $3$ (whose three differentials $\xi_i-\xi_j$ sum to zero).

In particular $\chi_1\ne\chi_2$, so $L$ has only two $T$-invariant lines, ruling out triangles in Lemma~\ref{surf:graph}. Hence $\Gamma$ is a tree; on any edge with moving genus-two endpoint $i$ and fixed $T$-character $\eta$, $L\simeq W_i\tens\bC_{\eta-w}$, making $\chi_1-\chi_2$ a difference of weights of the four-dimensional rational representation $V_i$. Because the polarization pairs weights via $\lambda\mapsto w-\lambda$ without fixed points ($\pair{2\lambda-w}{\mu}=\pm 1$), $\Gal(\overline{\bQ}/\bQ)$ acts on the four weights through a subgroup of the order-$8$ group of signed permutations of two pairs, which contains no element of order $3$---contradicting the length-$3$ orbit of $\chi_1-\chi_2$.

\smallskip
\noindent\emph{Case 2: The bidisk $X^+\simeq\Delta^2$.}
Here $H=\PGL_1(D_{\mathrm{quat}})$ for a division quaternion algebra $D_{\mathrm{quat}}$ over $F$ ($n:=[F:\bQ]\ge 2$) split at exactly two real places, with rational derived Lie algebra $\LieG_{\bQ}=D_{\mathrm{quat}}^{\tr=0}$. Letting $A,B\in L$ span the holomorphic root lines of the two active ideals, Subsection~\ref{subsec:tangent-span} gives
\begin{equation}\label{surf:orth}
  A B^* = B A^* = 0.
\end{equation}
If $\Gamma$ had a cycle (triangles of elliptic curves by Lemma~\ref{surf:graph}), $g\ge 4$ would force two triangles to meet at a vertex $k$, supplying nonadjacent neighbors $i,j$ of $k$ in the two triangles with $A_{ik}\ne 0,B_{jk}\ne 0$, whence $(AB^*)_{ij}=A_{ik}B_{jk}^*\ne 0$, contradicting \eqref{surf:orth}. Thus $\Gamma$ is a tree.

At an edge $e$ moving at $C$ ($g(C)=2$) and fixed at $H_e$, write
\begin{equation}\label{surf:uv}
  A_{C H_e}=u_e a_e^t, \qquad B_{C H_e}=v_e a_e^t, \qquad \|a_e\|=1, \qquad W_C=\bC u_e\oplus\bC v_e.
\end{equation}
Evaluating \eqref{surf:orth} at distance two shows that no vertex can be moving on one edge and fixed on another, fixed lines of distinct edges at a fixed vertex are mutually orthogonal, and at a moving vertex $C$,
\begin{equation}\label{surf:two}
  u_e\perp v_f, \qquad v_e\perp u_f \qquad (e\ne f).
\end{equation}
Evaluating the $CH_e$- and $a_e^*(AB^*)_{H_e H_e}a_e$-entries of \eqref{surf:orth} gives scalars $\alpha_e,\beta_e$ satisfying
\begin{equation}\label{surf:diag}
\begin{gathered}
  A_{H_e H_e}\overline{a_e}=\alpha_e a_e, \qquad B_{H_e H_e}\overline{a_e}=\beta_e a_e, \\
  A_{CC}\overline{v_e}=-\overline{\beta_e}u_e, \qquad B_{CC}\overline{u_e}=-\overline{\alpha_e}v_e, \qquad \alpha_e\overline{\beta_e}+v_e^* u_e=0.
\end{gathered}
\end{equation}
Moreover, $\alpha_e=0\iff\beta_e=0$: in rational Betti coordinates the root lines $(\bC X_A,\bC\overline{X_A})$ and $(\bC X_B,\bC\overline{X_B})$ of the two active ideals are defined over $\overline{\bQ}$ and transposed (up to conjugation) by an element of $\Gal(\overline{\bQ}/\bQ)$, transporting the rational projector identity $P_{H_e}X_A P_{H_e}\overline{X_A}P_C=0$ ($\iff\alpha_e=0$) to $\beta_e=0$.

We check next that every moving vertex $C$ is a leaf. If $C$ had two distinct edges $e\ne f$ with attaching points $p_e,p_f\in C$, vanishing of the $H_e H_f$ block along every arc and \eqref{surf:coeff} give $\mathcal{S}_C(p_e,p_f)=0$ and $\kappa(p_f)=b_f b_e^{-1}\kappa(p_e)$ ($b_e([\lambda A+\mu'B])=[\lambda u_e+\mu'v_e]$). As $b_e$ is a projective isomorphism, these relations hold for infinitely many distinct $p_e$. Hence a component of the degree-$(2,2)$ correspondence $\{\kappa(q)=b_f b_e^{-1}\kappa(p)\}\subset C\times C$ lies in $\{\mathcal{S}_C=0\}$. This component misses $\Delta_C$, whereas the correspondence meets $\Delta_C$ over a fixed point of $b_f b_e^{-1}$. Both projections are finite, so the two components have bidegree $(1,1)$ and are graphs of automorphisms of $C$ by normality. The graph in $\{\mathcal{S}_C=0\}$ gives a fixed-point-free automorphism $\varphi$. The other graph accounts for only finitely many directions, so on infinitely many common directions we may use the fixed-point-free graphs simultaneously for every pair of edges. By the holomorphic Lefschetz formula \cite{AB}, $\tr(\varphi^*|H^1(C,\cO_C))=1$, so the dual unitary action $U$ on $W_C$ has eigenvalues $e^{\pm\pi\ii/3}$ and $u_f=c U u_e,v_f=c U v_e$ ($c\ne 0$). Combining \eqref{surf:two} with $U+U^*=I_2$ forces $u_e\perp v_e$ to be an eigenbasis of $U$: a third edge would force two transitions diagonal in the same basis whose quotient, being the transition between their targets by agreement on infinitely many points of $C$, has trace $2$ or $-1\ne 1$, while for valence two $u_e^* v_e=0$ together with \eqref{surf:diag} and the Galois equivalence gives $\alpha_e=\beta_e=0$, $A_{CC}B_{CC}^*=0$, and $0=(AB^*)_{CC}=(1+|c|^2 e^{\pm 2\pi\ii/3})u_e v_e^*\ne 0$---a contradiction.

Finally, choose a moving leaf $C$ with neighbor $H$, so \eqref{surf:orth} gives
\begin{equation}\label{surf:leaf}
  A_{CC}B_{CC}^* = -u v^*.
\end{equation}
If $n=[F:\bQ]>2$, sending each active embedding of $F$ to a compact embedding maps the root $T$-characters $\chi_A,\chi_B$ to Hodge weight $0$, whereas every diagonal weight $2\ell-w$ of $\Sym^2 W_C\tens\bC_{-w}$ satisfies $\pair{\sigma(2\ell-w)}{\mu}=2\pair{\sigma\ell}{\mu}-1\in\{\pm 1\}$ for all $\sigma\in\Gal(\overline{\bQ}/\bQ)$; hence in an orthonormal $T$-weight basis of $W_C$, $A_{CC}$ and $B_{CC}$ have zero diagonal, making $A_{CC}B_{CC}^*$ a scalar multiple of $I_2$, contradicting rank one in \eqref{surf:leaf}. If $n=2$, $X_A,\overline{X_A},X_B,\overline{X_B}$ generate $\LieG_{\bC}$ and stabilize $E:=(W_C\oplus\bC a)\oplus(\overline{W_C}\oplus\bC\overline{a})$ ($\dim_{\bC}E=6$), so the rational submodule $M:=\sum_{k\ge 0}\LieG_{\bQ}^k V_C$ has $M_{\bC}=E$ ($\dim_{\bQ}M=6$) and $M':=\LieG_{\bQ}M\ne 0$. Because $X_A^2=X_B^2=X_A X_B=0$, $M'_{\bC}$ decomposes into single-factor standard $\mathfrak{sl}_2$-modules, so the associative action of $T_{\bQ}(\LieG_{\bQ})$ on $M'$ factors through the surjection $T_{\bQ}(D_{\mathrm{quat}}^{\tr=0})\twoheadrightarrow D_{\mathrm{quat}}$, making $M'$ a nonzero module over the division algebra $D_{\mathrm{quat}}$ of $\bQ$-dimension $4[F:\bQ]=8>6$---a contradiction.

This proves the first assertion of Theorem~\ref{surf:main}; the second follows immediately by taking a minimal positive-dimensional special subvariety meeting $\Tg^\circ$ inside any given special surface \cite[Lemma~3.2]{Moonen}.
\end{proof}


\end{document}